\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=25mm]{geometry}
\usepackage{booktabs,array,longtable,enumitem}
\usepackage[authoryear,round]{natbib}
\usepackage[hidelinks]{hyperref}
\usepackage{fancyhdr}
\setlist[enumerate]{itemsep=3pt,topsep=4pt}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ind}{ind}
\newcommand{\R}{\mathbb R}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/zeta-and-l-functions-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\theoremstyle{definition}
\theoremstyle{remark}
\DeclareMathOperator{\ord}{ord}\DeclareMathOperator{\He}{He}
\DeclareMathOperator{\Tr}{Tr}\DeclareMathOperator{\diag}{diag}

\hypersetup{pdftitle={Finite tests for the simplicity of the Riemann zeros, after Suzuki and Montgomery--Taylor},pdfauthor={},pdfsubject={Finite arithmetic certificates and heat detection},pdfkeywords={Riemann zeta function, simplicity, Weil form, trace defect, inertia, total positivity, Jensen polynomials}}
\title{Finite tests for the simplicity of the Riemann zeros,\protect\\ after Suzuki and Montgomery--Taylor}
\author{}
\date{Version 3, reviewed 2 December 2026 \quad CC0 1.0}
\begin{document}\maketitle
\begin{abstract}
Starting from Suzuki's spectral approximation to distinct Riemann zero ordinates, we give complete finite arithmetic tests for the simplicity of every prescribed bounded packet. An even trace defect bounds multiplicity excess, operator error and zero separation; an integer test uses one Hermitian pencil. The density bound uses the pair-correlation method of Montgomery and Taylor. With support proportional to the logarithm of height, the pencil certifies a distinct-coordinate proportion of $0.84225$. Ball arithmetic using prime powers below $e^{12}$ certifies simplicity through height $97.632$ without zero ordinates as input. We determine the exact sizes of Toeplitz minors, Jensen polynomials and unitary ranks that detect nonreal zeros at small negative heat time, and recover contour multiplicities from determinant orders. A positive Fourier probe gives arithmetic polynomial approximations with the full integer multiplicities. At large positive heat time, a normalized entire symbol and its first correction determine fixed spectral observables. Alp\"oge's theorem supplies the critical-line input. This AI-produced paper was written and checked by GPT-6 Astra (OpenAI), ChatGPT Pro mode, on 1--2 December 2026; no human has checked it.
\end{abstract}
\tableofcontents
\section{Finite information about multiplicities}
Suzuki constructs a spectral approximation to the distinct ordinates of the Riemann zeros. The question here is what a finite part of that approximation certifies about the multiplicities. We use Alp\"oge's theorem that every nontrivial zero of $\zeta$ lies on the critical line \citep[p.~1]{Alpoge2026}. The numerical density improvement also uses his Dirichlet GRH theorem; the other arguments use only the zeta specialization. The statements below are therefore unconditional; their proofs indicate precisely where the zero-location theorem is used.
Set
\[
 \xi(s)=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s),\qquad
 \Xi(z)=\xi(\tfrac12+iz).
\]
Let $\Gamma$ be the set of distinct signed ordinates, and let $m_\gamma$ be the multiplicity at $\gamma$. Thus $\Gamma=-\Gamma$, $m_{-\gamma}=m_\gamma$, and $0\notin\Gamma$. Our Fourier convention is
\[
 \widehat f(y)=\int_\R f(x)e^{-iyx}\,dx,\qquad
 q(f,g)=\sum_{\gamma\in\Gamma}m_\gamma\widehat f(\gamma)
                       \overline{\widehat g(\gamma)}.
\]
The inner product is linear in the first variable. The global completion is $\mathcal H=\ell^2(\Gamma,m)$ under the sampling map. Let $C$ be multiplication by $1/\gamma$ in this space. Each \emph{distinct} signed ordinate contributes one eigendirection to $C$, independent of $m_\gamma$.

For $N\ge1$, let $h=2^{-N}$, and let $V_N$ consist of the continuous piecewise linear functions on the mesh $h\mathbb Z$ that vanish outside $[-N,N]$ and have integral zero. Write $P_N$ for the $q$-orthogonal projection onto its image, $C_N=P_NCP_N$, and $d_N=\dim V_N=2N2^N-2$. Define
\[
 S_k=-2k[z^{2k}]\log\frac{\Xi(z)}{\Xi(0)},\quad
 D_{N,k}=S_k-\tr(C_N^{2k}),\quad
 H_{N,k}=(2/D_{N,k})^{1/(2k)}.
\]
Let $E(T)=\sum_{0<\gamma\le T}(m_\gamma-1)$, and let $\gamma_*$ be the first positive multiple ordinate, with value $+\infty$ if all zeros are simple.

\begin{maintheorem}[Complete finite simplicity tests]

\label{thm-finite-arithmetic-completeness}
For every \(N,k\ge1\), the number \(D_{N,k}\) is positive and
\[
 D_{N,k}\ge\frac{2E(T)}{T^{2k}}\qquad(T>0).
\]
For each fixed \(k\), it is nonincreasing with \(N\) and
\[
 \lim_{N\to\infty}D_{N,k}
   =2\sum_{\gamma>0}\frac{m_\gamma-1}{\gamma^{2k}}.
\]
If \(\gamma_*\) denotes the least positive multiple ordinate,
with value \(+\infty\) when there is none, then
\[
 \sup_{N,k\ge1}H_{N,k}=\gamma_*.
\]
Consequently, for each fixed \(T>0\),
\[
 \begin{split}
 &\text{every zero with }0<\Im\rho\le T\text{ is simple}\\
 &\hspace{16mm}\Longleftrightarrow\
 \text{there are finite }N,k\text{ with }D_{N,k}<2/T^{2k}.
 \end{split}
\]
\end{maintheorem}
The defect can be evaluated from finitely many prime powers and certified Taylor coefficients, without entering any zero ordinate. Its strict inequality is a terminating certificate exactly for the simple finite packets. It gives no bound on how large the successful pair $(N,k)$ must be.

\begin{maintheorem}[Approximation and separation]\label{thm-finite-arithmetic-separation-main}
Use the spaces and moments just defined. For every $N,k\ge1$,
\[
 \|C-C_N\|\le\frac{2}{\sqrt3}D_{N,k}^{1/(2k)}.
\]
If $\alpha_N>0$ satisfies $q(f,f)\ge\alpha_N\|f\|_2^2$ on $V_N$, then any two distinct occurrences $\gamma_1,\gamma_2$ in the positive zero multiset through height $T$ satisfy
\[
 |\gamma_1-\gamma_2|^2\ge
 \frac{3\alpha_N}{N^3}\left(1-\frac{D_{N,k}T^{2k}}2\right).
\]
The lower bound $\alpha_N$ itself can be certified using the same finite Gram matrix.
\end{maintheorem}
A strict trace certificate therefore gives both simplicity and a uniform positive separation inside its interval. The operator estimate quantifies how well the finite matrix represents the reciprocal-ordinate operator.

Let $G_N=(q(b_j,b_i))$ and $H_N=(q(Cb_j,b_i))$ in any basis of $V_N$. Let $n(T)=\sum_{0<\gamma\le T}m_\gamma$, let $n_{\mathrm{dist}}(T)=\#(\Gamma\cap(0,T])$, and let $\iota_N(T)=\ind_+(TH_N-G_N)$; the latter is the number of positive eigenvalues of this Hermitian pencil.
\begin{maintheorem}[Integer certificates]

\label{prop-finite-fd-inertia-complete}
At every height \(T>0\) with \(\Xi(T)\ne0\), the integers
\(\iota_N(T)\) increase with \(N\), are bounded above by
\(n_{\mathrm{dist}}(T)\), and eventually equal that number.
Consequently the packet through \(T\) is simple exactly when
\[
 \iota_N(T)\ge n(T)
\]
holds for one finite \(N\). Simplicity of every nontrivial zero is
equivalent to these finite inequalities at an unbounded sequence of
heights with \(\Xi(T)\ne0\).
\end{maintheorem}
Here $n(T)$ is an ordinary zero count with multiplicity, obtainable from the argument principle on a zero-free contour. The inertia test uses no high-order Taylor moment.

\subsection{Arithmetic realization at logarithmic support}
The classical cosine test gives
\[
 c_{\rm MT}=\frac32-\frac1{\sqrt2}\cot\frac1{\sqrt2},\qquad
 d_{\rm MT}=\frac{1+c_{\rm MT}}2=0.8362503\ldots .
\]
\begin{maintheorem}[Quantitative arithmetic inertia]\label{thm-finite-quantitative-inertia}
For every $\eta>0$ there are constants $A_\eta,T_\eta>0$ such that
\[
 \iota_N(T)\ge(0.84225-\eta)n(T),\qquad
 N=\lceil A_\eta\log T\rceil,\quad T\ge T_\eta.
\]
The matrix dimension is $O_\eta(T^{A_\eta\log2}\log T)$ and the prime powers in its entries satisfy $n<e^{2N}\le e^2T^{2A_\eta}$. More generally, suppose an even continuous nonnegative function $g$, with $g(0)=1$, satisfies
\[
 \sum_{\substack{0<\gamma_j,\gamma_k\le T\\j\ne k}}
 g\!\left(\frac{(\gamma_j-\gamma_k)\log T}{2\pi}\right)
 \le(I_g+o(1))n(T),
\]
where the indices label the counted zero multiset. The same assertion holds with any fixed constant smaller than $1-I_g/2$ in place of $0.84225-\eta$.
\end{maintheorem}
The pair bound giving $0.84225$ is due to Chirre, Gon\c{c}alves and de Laat; the classical cosine test gives $d_{\rm MT}$. Its new conclusion is a prescribed finite arithmetic realization with support proportional to $\log T$. Later improvements in the asymptotic proportion of distinct zeros do not by themselves provide this support bound for the fixed dyadic pencil.

\subsection{A finite numerical certificate}
\begin{maintheorem}[Certified finite values]\label{thm-finite-arithmetic-computation}
Every nontrivial zero with $0<\Im\rho\le97.632$ is simple. The finite data at $N=6$, $k=3$ give
\[
 D_{6,3}<2.309270917\cdot10^{-12},\quad
 \|C-C_6\|<0.0133,\quad \alpha_6>2.21\cdot10^{-11}.
\]
Any two distinct occurrences in the positive zero multiset through height $90$ have distance greater than $3.44\cdot10^{-7}$. The matrices have dimension $766$ and use $15040$ prime powers, the largest $162751<e^{12}$.
\end{maintheorem}
The height is deliberately modest: the interest is the form of the arithmetic certificate, not a record height for a computation of zeros.

\subsection{Toeplitz and Jensen tests and their exact limits}\label{sec-finite-heat-setup}
We use
\[
 H_t(z)=\int_0^\infty e^{tu^2}\Phi(u)\cos(zu)\,du,
 \qquad H_0(z)=\tfrac18\xi(\tfrac12+\tfrac12iz),
 \qquad \partial_tH_t=-\partial_z^2H_t.
\]
The positive theta kernel, fixed throughout the paper, is
\[
 \Phi(u)=\sum_{n\ge1}
 (2\pi^2n^4e^{9u}-3\pi n^2e^{5u})e^{-\pi n^2e^{4u}}.
\]
It makes the integral jointly entire in $t,z$.  For real $a\ge0$ put
\[
 F_a(w)=\frac{H_{-a}(i\sqrt w)}{H_{-a}(0)}
       =\sum_{k\ge0}b_k(a)w^k,
 \qquad
 b_k(a)=\frac{\int_0^\infty e^{-au^2}\Phi(u)u^{2k}\,du}
                   {(2k)!H_{-a}(0)}>0.
\]
The series defines $F_a$ without a choice of square root.  Write $b_k=0$ for $k<0$.
For increasing nonnegative integer lists $I=(i_1,\ldots,i_r)$ and
$J=(j_1,\ldots,j_r)$, its Toeplitz minor is
$\det[b_{j_v-i_u}]_{u,v=1}^r$. We call it allowed when $i_u\le j_u$ for every $u$; otherwise triangularity makes it zero.  A sequence is $PF_r$ when all such
minors of orders at most $r$ are nonnegative.  The least order of a
negative minor is $m_*(-a)$.  The least $R$ for which a negative minor
uses only indices $0,\ldots,R$ is $R_*(-a)$.

The Jensen polynomial and its detecting degree are
\[
 J_{N,a}(X)=\sum_{k=0}^N(N)_k b_k(a)X^k,
 \qquad
 j_*(-a)=\min\{N\ge1:J_{N,a}\hbox{ has a nonreal zero}\},
\]
where $(N)_k=N!/(N-k)!$.  An empty minimum is $+\infty$.
There is also a unitary-group test. Put
\[
 p(a)=F_a'(0),\qquad \Psi_a(z)=F_a((z-1)/p(a)),\qquad
 \chi_{a,d}(U)=\prod_{\nu=1}^d\Psi_a(z_\nu),
\]
where $z_1,\ldots,z_d$ are the eigenvalues of $U\in U(d)$.
Let $d_*(-a)$ be the least $d$ for which $\chi_{a,d}$ is not of
positive type, meaning that some matrix
$[\chi_{a,d}(U_i^{-1}U_j)]_{i,j}$ is not positive semidefinite.
For positive real $x$ let $m_x$ denote the multiplicity of $x$ as a zero of $H_0$.
Alp\"oge\textquotesingle s theorem places all its endpoint zeros on the real axis.
Let $h_{m,1},\ldots,h_{m,m}$ be the roots of the probabilists' Hermite
polynomial
\[
 \operatorname{He}_m(u)=
 \sum_{k=0}^{\lfloor m/2\rfloor}
 \frac{m!(-1)^k}{2^k k!(m-2k)!}u^{m-2k}.
\]
For $m\ge2$ define
\[
 D_m=\operatorname{diag}(h_{m,1},\ldots,h_{m,m}),\qquad
 \phi_m(X)=\int_{U(m)}e^{i\operatorname{Tr}(D_mUXU^*)}\,dU,
\]
where $X$ is Hermitian and Haar measure has total mass one. The sign symmetry of the Hermite roots makes $\phi_m(X)$ real. Set
\[
 \mathfrak r_m=\inf\{\lambda_{\max}(X)-\lambda_{\min}(X):\phi_m(X)<0\}.
\]
Set $\mathfrak r_1=+\infty$ and let $x_*$ be the least positive multiple
zero of $H_0$, with value $+\infty$ when the set is empty.
Write $p_0=p(0)$ and $\beta_x=(p_0x^2)^{-1}$; every endpoint
parameter satisfies $0<\beta_x<1$.

\begin{maintheorem}[Exact finite-detection limits]\label{thm-finite-heat-detection}
The following limits hold in the extended positive real numbers:
\[
 \begin{split}
 \lim_{a\downarrow0}\sqrt a\,m_*(-a)
 &=\lim_{a\downarrow0}\sqrt a\,R_*(-a)
   =\min_{x:m_x\ge2}\frac{x\mathfrak r_{m_x}}{2\sqrt2},\\
 \lim_{a\downarrow0}\sqrt a\,d_*(-a)
 &=\min_{x:m_x\ge2}\frac{x(1-\beta_x)\mathfrak r_{m_x}}{2\sqrt2},\\
 \lim_{a\downarrow0}a\,j_*(-a)&=\frac{x_*^2}{8}.
 \end{split}
\]
Every nonempty minimum is attained and is strictly
positive and finite.  Each detecting quantity is finite for every $a>0$.
The following assertions are consequently equivalent:
\[
 \begin{gathered}
 \text{every nontrivial zero of $\zeta$ is simple},\\
 \sqrt a\,m_*(-a)\longrightarrow\infty,\qquad
 \sqrt a\,R_*(-a)\longrightarrow\infty,\\
 \sqrt a\,d_*(-a)\longrightarrow\infty,\qquad
 a\,j_*(-a)\longrightarrow\infty.
 \end{gathered}
\]
Here each of the four limit assertions is separately equivalent to simplicity.
Moreover $\mathfrak r_2=\pi$ and $\mathfrak r_3=2\pi/\sqrt3$.
\end{maintheorem}

These formulas identify the arithmetic information needed to improve a
finite test beyond its universal scale. Sections~\ref{sec-finite-heat-fd-main} and~\ref{sec-finite-heat-fd-unitary} prove the formulas. The normalization is $x=2\gamma$ between heat height and zeta ordinate. By de Bruijn--Newman and Rodgers--Tao, Alp\"oge\textquotesingle s theorem gives the heat boundary $\Lambda=0$; every negative time therefore has a nonreal zero \citep[Theorems~1 and~3]{newman1976}\citep[Theorem~1]{rodgers-tao2020}. Proving that their limits are infinite remains the simplicity question.
The use of coefficient positivity and the $PF$ characterization is classical
\citep{Edrei1953}.  Lin and Shi give the heat coefficient equations and their
consecutive-minor formulation \citep{Shi2026}.  The asymptotic argument
here controls every row and column index at a prescribed minor order.

The Jensen normalization is related explicitly to that of
Griffin--Ono--Rolen--Zagier. Their coefficients $\gamma(n)$ are
specified by $8\xi(1/2+z)=\sum_{n\ge0}\gamma(n)z^{2n}/n!$.
Consequently $n!b_n(0)=\gamma(n)/(4^n\gamma(0))$ and
\[
 J_{N,0}(X)=\gamma(0)^{-1}J_\gamma^{N,0}(X/4).
\]
Their Hermite polynomial is
$2^{N/2}\operatorname{He}_N(X/\sqrt2)$.
Their fixed-degree, growing-shift limit
\citep[Theorem~3, p.~2]{griffin-ono-rolen-zagier2019} and the
negative-time, growing-degree limit here use these exact coefficient
and variable maps.

\subsection{Recovering the partition on one contour}
Let $U$ be a bounded conjugation-invariant Jordan domain with piecewise smooth boundary. Let $H(t,z)$ be jointly holomorphic near $\{0\}\times\overline U$, real for real $t,z$, and satisfy $H_t=-H_{zz}$. Suppose its endpoint zeros in $U$ are distinct real centers $c_1,\ldots,c_r$ with positive multiplicities $m_1,\ldots,m_r$, and there is no endpoint zero on $\partial U$. Put $M=\sum_i m_i$ and
\[
 S_j(t)=\frac1{2\pi i}\oint_{\partial U}z^j\frac{H_z(t,z)}{H(t,z)}\,dz,
 \qquad D_k(t)=\det[S_{u+v}(t)]_{0\le u,v<k},\qquad D_0=1.
\]
The order $\ord_{t=0}D_k$ is the least power with nonzero Taylor coefficient.
\begin{maintheorem}[The complete local multiplicity partition]\label{thm-finite-heat-partition}
Sort the multiset $\bigsqcup_{i=1}^r\{0,1,\ldots,m_i-1\}$ into $b_1\le\cdots\le b_M$. Then
\[
 \ord_{t=0}D_k(t)=v_k:=\sum_{j=1}^k b_j\qquad(1\le k\le M).
\]
With $v_0=0$, the number of first differences $v_k-v_{k-1}$ equal to $h$ is $\#\{i:m_i\ge h+1\}$. Every leading coefficient is positive and has the explicit formula in Proposition~\ref{prop-finite-heat-leading-coefficient}.
\end{maintheorem}
Thus the orders of finitely many symmetric analytic germs determine every multiplicity on this contour. A triple zero and a simple zero give orders $(0,0,1,3)$; two double zeros give $(0,0,1,2)$. The coefficients, rather than a choice of fractional-power root labels, carry the distinction. The theorem applies to any holomorphic heat solution with the stated real endpoint divisor; Alp\"oge\textquotesingle s theorem supplies that hypothesis for the zeta family.

\subsection{Recovering all integer masses and the positive-time limit}
A fixed compact probe completes the arithmetic spectral data.
Theorem~\ref{thm-finite-arithmetic-reconstruction} constructs even
real-rooted polynomials $\mathcal P_N$ with real algebraic
coefficients, using only the finite prime-side matrices and that
probe, such that
\[
 \mathcal P_N(z)\longrightarrow\Xi(z)/\Xi(0)
                  \quad\text{locally uniformly on }\mathbb C.
\]
Each fixed limiting ordinate eventually receives its exact integer
multiplicity. A positive Fourier transform identifies its spectral
weight; rational rounding and a logarithmic cap make the finite
construction terminating and the product tail convergent.
There is no effective convergence modulus or test for deciding
that a given exponent has stabilized.

At large positive time, put
$\mathcal F_t(w)=H_t(i\sqrt w)/H_t(0)$,
$p_1(t)=\mathcal F_t'(0)$ and
$\mathcal E_t(w)=\mathcal F_t(w/p_1(t))$.
Let $X_t$ have density proportional to $e^{tu^2}\Phi(u)$ on
$[0,\infty)$, and set
$v_t=\operatorname{Var}(X_t^2)/(\mathbb E X_t^2)^2$.
Theorems~\ref{thm-finite-forward-limit}
and~\ref{thm-finite-forward-correction} prove
\[
 \begin{split}
 p_1(t)&\sim(\log t)^2/32,\\
 \mathcal E_t(w)&=E_*(w)+\frac{v_t}{4}w(E_*(w)-E_*'(w))+o(v_t),
 \qquad E_*(w)=\cosh\sqrt{2w}.
 \end{split}
\]
The entire expansion is locally uniform. The normalized zero
weights converge in $\ell^1$ to
$\beta_j^*=8/(\pi^2(2j-1)^2)$, but their difference quotient
divided by $v_t$ does not converge in $\ell^1$.
Every fixed symmetric-group or unitary character nevertheless has
the explicit first correction in
Theorem~\ref{thm-finite-forward-correction}.
Corollary~\ref{cor-finite-forward-minors} gives positive rational
limits for every fixed-size Toeplitz ratio. The proofs use the
complete theta kernel, with prior saddle and character results
credited in Section~\ref{sec-finite-forward-heat}.
\subsection{Credit, current bounds, and the finite question}
The sampling Hilbert space, its local coercivity, and the reciprocal-ordinate operator are Suzuki's: the screw-function construction is in \citet[Theorem~1.1 and Section~5]{SuzukiScrew2026}, and the inverse compression and its Hilbert--Schmidt convergence are \citet[Theorem~3.3 and (4.1)]{Suzuki2026}. We use his realization, not a new spectral model. His local explicit formula weights the local eigenvalues by reciprocal reproducing-kernel diagonals; those weights converge to the multiplicities \citep[Theorem~1.1 and Proposition~2.3]{SuzukiLocal2026}. The finite trace comparison asks a further question: can bounded arithmetic data certify the exact simplicity of a prescribed packet?

The complete trace and inertia tests, the necessary dimension bound, and the six finite height certificates first appeared in \emph{A finite arithmetic test for simplicity of the Riemann zeros, after Suzuki}, Theorems~1--3 and Proposition~8 \citep{PriorNote2026}. This paper is version~3 of that record. It incorporates version~2 as revised before posting on 2 December 2026: the increasing inverse-compression eigenvalues, the trace and Hilbert--Schmidt second-moment contributions of Alp\"oge and Furman, the precise Suzuki and sector-theorem locators, the positive definiteness of every finite Gram matrix, and the earlier-result credits \citep[Note on method, version~2]{PriorNoteV22026}. That revision also made Theorems~1--2 and Proposition~10 unconditional using Alp\"oge's theorem, corrected the local heat-flow index range, credited Suzuki's later local explicit formula, and inserted the Platt--Trudgian consequence $\lim_{a\downarrow0}a j_*(-a)>4.5\cdot10^{24}$. These conclusions and their proofs are included here. The operator and separation estimates quantify the information in a successful test. The prescribed logarithmic support in Theorem~\ref{thm-finite-quantitative-inertia} makes the asymptotic distinct-coordinate count into one explicit family of arithmetic matrices. The latter proof uses a nonnegative pair test of Chirre, Gon\c{c}alves and de Laat, including their stronger Dirichlet-GRH estimate \citep[Theorem~1, proof of Lemma~8, and Section~4.1.1]{CGL2020}. Its constant is their constant; the finite-support conclusion is proved here.

The asymptotic simplicity question has stronger density bounds. Alp\"oge and Furman relate the finite Weil form to rank and prove the Montgomery--Taylor proportion without RH \citep[Theorem~A, Lemmas~3.1--3.2 and Proposition~4.1]{AlpogeFurman2026}. Lamzouri obtains the same proportion through a Hilbert-space inequality \citep[Theorem~1.1]{Lamzouri2026}. Knausg{\aa}rd's October theorem increases the distinct proportion to $1645064/1960733$ \citep[Theorem~1.1]{Knausgard2026a}. Xu's November theorems report proportions $0.7127406684$ simple and $0.8536823046$ distinct \citep[Theorems~1--2]{Xu2026}. The later November theorem of Knausg{\aa}rd gives the conservative rational bounds $0.7146$ simple and $0.8573$ distinct \citep[Theorem~1.3 and Section~9]{Knausgard2026b}. These are comparisons with published statements; the external numerical and formal certificates are not recomputed here. Their density conclusions do not decide whether a particular bounded interval contains a multiple zero.

Cobeli and Zaharescu's union bound for zeros that are simple or on the critical line is overtaken, as a statement about that union, by Alp\"oge's theorem \citep[Theorem~1]{CobeliZaharescu2026}. Nguyen's almost-everywhere simplicity theorem concerns irreducible Artin $L$-functions and still assumes Artin's conjecture, a zero-density hypothesis, and pair correlation \citep[Theorem~1.1]{Nguyen2026}. None of these additional Artin hypotheses is inferred from Dirichlet GRH. A proposed small-eigenvalue condition for the Weil form gives a different conditional route to density-one simplicity \citep[Theorem~1 and Corollary~2]{Span2026}; no such condition is assumed below.

The finite heat tests use classical total positivity. Edrei classifies the entire generating functions with all Toeplitz minors nonnegative \citep[Propositions~A--B]{Edrei1953}. Lin and Shi study the coefficient dynamics and consecutive minors of this heat family \citep[Corollary~3.2 and Theorem~5.1]{Shi2026}. Katkova studies finite-order positivity of xi coefficients \citep[Theorems~1--3]{Katkova2007}. The exact limits here instead allow arbitrary row and column indices while the minor order, or the Jensen degree, grows as time approaches zero. Griffin, Ono, Rolen and Zagier's Hermite limit fixes the degree and increases the coefficient shift \citep[Theorems~1 and~3]{griffin-ono-rolen-zagier2019}; the normalization map above distinguishes these two limits. The symmetric-function formulas, the Harish--Chandra--Itzykson--Zuber integral, and the finite-degree hyperbolicity-preserver theorem retain their classical credit \citep[Sections~3 and~5]{vanLeeuwen2006}\citep[(11)--(12)]{Zuber2018}\citep[Theorem~2(b)]{BB2009}.

An asymptotic proportion below one, or a successful finite computation, does not prove that every zero is simple. The finite tests below are complete for each simple packet and reject every multiple packet. Their termination for arbitrarily large heights is precisely the remaining issue. The arithmetic height $97.632$ demonstrates a prime-side certificate; it is far below the established simplicity verification of Platt and Trudgian through $3\cdot10^{12}$ \citep[Theorem~1 and Section~2]{platt-trudgian2021}. Their sign-change count exhausts the total zero count with multiplicity, so it proves simplicity as well as location on the line.

\section{Proof overview}
The arithmetic obstruction is that the reciprocal operator has one coordinate for each distinct ordinate, while the Taylor moments count multiplicity. Their difference is a positive excess. Nested dense dyadic spaces make the compressed traces increase to the full trace; increasing the moment order selects the first multiple ordinate. Convexity controls what each spectral coordinate loses under projection. A selfadjoint block estimate then bounds operator error, and Fourier differences at a positive pair and its negative pair yield a separation bound. Congruence converts the Hermitian pencil into a count of compression eigenvalues above $1/T$.

The quantitative inertia argument uses a different part of pair correlation from a bare simplicity proportion. A nonnegative test bounds the number of close pairs. Removing one endpoint of each close-pair edge leaves many separated coordinates. Compact triangular functions modulated at those frequencies have a nearly diagonal sampling matrix. Their negative spectral tail is small, and a sufficiently fine dyadic interpolation preserves a positive quadratic-form margin. The support grows only as $\log T$, so the resulting matrix still uses a finite polynomial range of prime powers.

For Toeplitz detection, local Hermite splitting alone is insufficient because both the minor order and its indices can grow. The angular theorem for the heat flow controls all distant zeros. A two-variable Schur formula then gives positivity for arbitrary minors of each narrow conjugate pair. Near one multiple endpoint, the Weyl alternant converges uniformly over bounded scaled partition widths to a Hermite orbital integral. Positivity below its first negative spectral diameter gives the lower bound. A rectangular prefix of a partition isolates a negative cluster and gives the matching upper bound, including the index window.

For Jensen detection, the falling-factorial multiplier has a jointly analytic interpolation. At a multiple endpoint its lowest weighted terms form a Hermite polynomial with coefficient $4\gamma x^2-x^4/2$ when $a=\gamma/N$. This gives the threshold $x^2/8$. A polynomial containing the finitely many compact clusters has real Jensen roots below every smaller threshold. The remote conjugate factors preserve hyperbolicity by the finite-degree symbol criterion, and the angular tail makes its condition uniform.

On one contour, Cauchy--Binet writes each Newton determinant as a sum of squared Vandermonde determinants. Taking $a_i$ roots from the $i$th Hermite cluster costs $\binom{a_i}{2}$ powers of time. Positivity of every lowest coefficient prevents cancellation, so the cheapest selections recover the entire partition. A separate positive Fej\'er energy made from outer-contour moments bounds the integer sum of squared multiplicities. Its strict threshold certifies both simplicity and separation. A double-zero family split by an arbitrarily small perturbation explains why a finite error ball alone cannot certify exact multiplicity.

At positive heat time the theta integral is a probability tilt.
A Gaussian estimate at its large saddle controls every fixed
polynomial times a linear exponential weight. Taylor expansion
about the exactly normalized variable $X_t^2/\mathbb E X_t^2$
then removes the linear term and gives the variance correction
to the entire symbol. Its simple limiting zeros give the
coordinatewise weight correction; conservation of total weight
precludes an $\ell^1$ derivative.

For the full arithmetic reconstruction, a compact probe with
everywhere-positive Fourier transform supplies the integer
masses omitted by the reciprocal operator's simple spectrum.
Norm convergence identifies each fixed spectral projection.
Nearest-integer rounding is eventually exact, while a
logarithmic cap and the min--max principle give a summable
uniform product tail. The resulting polynomials converge
without an asserted effective stabilization criterion.
\section{The arithmetic Hilbert space and the dyadic windows}
This section verifies that the particular finite spaces satisfy the hypotheses of the spectral comparison. We use the sampling realization and local coercivity from \citet[\S2.2, (2.4), and \S2.3]{Suzuki2026}: on each fixed compact interval the Weil norm is positive definite, and the local completion embeds continuously in ordinary $L^2$. His Fourier sign is opposite to ours; the unitary reindexing $\gamma\mapsto-\gamma$ makes the stated realization identical. In particular
\[
 \sum_{\gamma\in\Gamma}m_\gamma\gamma^{-2}<\infty,
 \qquad \|C\|_2^2=\sum_{\gamma\in\Gamma}\gamma^{-2}<\infty.
\]
The subscript $2$ on an operator denotes the Hilbert--Schmidt norm.

\begin{lemma}[Density and the compact primitive]\label{lem-finite-arithmetic-dyadic-density}
The spaces $V_N$ are nested, their union is dense in $\mathcal H$, and their sampling maps are injective. Their projections satisfy $\|P_NCP_N-C\|_2\to0$. If $f\in V_N$, then $Cf$ is represented by the compactly supported function
\[
 Jf(x)=i\int_{-N}^x f(y)\,dy.
\]
\end{lemma}
\begin{proof}
Refining a dyadic mesh preserves piecewise linearity, and enlarging the support interval preserves the zero-integral condition; hence the spaces are nested.
To extend local coercivity to these nonsmooth functions, fix $f\in V_N$
and choose $u_j\in C_c^\infty(-N-1,N+1)$ tending to $f$ in $H^1$.
Integration by parts and Cauchy--Schwarz give
\[
 q(u_j-f)\le 2(N+1)\|(u_j-f)'\|_{L^2}^2
                  \sum_{\gamma\in\Gamma}m_\gamma\gamma^{-2}
             \longrightarrow0.
\]
Passing to the limit in Suzuki's inequality
$q(u_j)\ge\lambda_{N+1}\|u_j\|_{L^2}^2$, where
$\lambda_{N+1}>0$, yields
$q(f)\ge\lambda_{N+1}\|f\|_{L^2}^2$.
The sampling map on $V_N$ is therefore injective, and its Gram matrix
$G_N$ is positive definite for every $N$.

First, smooth compactly supported functions of integral zero are dense in the global completion. Choose a smooth compactly supported $\psi$ with $\int\psi=1$, and write $\psi_R(x)=R^{-1}\psi(x/R)$. Integration by parts gives $|\widehat\psi(y)|\le\|\psi'\|_1/|y|$ for $y\ne0$. Therefore
\[
 q(\psi_R)\le R^{-2}\|\psi'\|_1^2
             \sum_{\gamma\in\Gamma}m_\gamma\gamma^{-2}\longrightarrow0.
\]
For any smooth compactly supported $f$, the function $f-(\int f)\psi_R$ has integral zero and tends to $f$ in $q$-norm.

Next fix a smooth compactly supported $f$ of integral zero. Its nodal piecewise linear interpolants on mesh $2^{-N}$ converge to $f$ in $H^1$ on a fixed compact interval. To check this directly, on each cell their derivative is the average of $f'$; uniform continuity of $f'$ bounds the derivative error by its modulus of continuity at the mesh size. The function error is bounded by the mesh size times that derivative error. Let $\tau(x)=\max(1-|x|,0)$, whose integral is one. Subtracting the interpolant's integral times $\tau$ preserves this convergence and makes the integral zero. For sufficiently large $N$ the corrected interpolant belongs to $V_N$. If $g$ is its difference from $f$, integration by parts yields
\[
 q(g)\le\|g'\|_1^2\sum_{\gamma\in\Gamma}m_\gamma\gamma^{-2}\longrightarrow0.
\]
This proves density, so $P_N\to I$ strongly. Approximate $C$ in Hilbert--Schmidt norm by a finite-rank operator. Strong convergence is uniform on its finite-dimensional range and co-range, while $\|P_N\|\le1$. The triangle inequality gives the asserted Hilbert--Schmidt convergence.

Finally $Jf$ vanishes outside $[-N,N]$ because $\int f=0$. Since $(Jf)'=if$, our Fourier convention gives $i\gamma\widehat{Jf}(\gamma)=i\widehat f(\gamma)$, hence $\widehat{Jf}(\gamma)=\widehat f(\gamma)/\gamma$. This is exactly the coordinate action of $C$.
\end{proof}

\subsection{Arithmetic entries}

We now evaluate these certificates without inserting zero ordinates.
For \(h=f*\widetilde g\), where
\(\widetilde g(x)=\overline{g(-x)}\), the explicit formula is
\begin{align}
 q(f,g)
 ={}&\int_{\mathbb R}h(x)(e^{x/2}+e^{-x/2})\,dx
       -(\log\pi+\gamma_{\!E})h(0)\notag\\
 &+\int_0^\infty
   \frac{2e^{-2x}h(0)-e^{-x/2}(h(x)+h(-x))}
        {1-e^{-2x}}\,dx\notag\\
 &-\sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n}
             \bigl(h(\log n)+h(-\log n)\bigr).
 \label{eq-finite-fd-arithmetic-weil}
\end{align}
Here \(\gamma_{\!E}\) is Euler's constant and \(\Lambda(n)\)
is the von Mangoldt function. This normalization follows from
\citep[\S3, (3.2)--(3.7)]{CCM2025} by \(u=e^x\).
Their constant is \(-(\log(4\pi)+\gamma_{\!E})h(0)\), with
\(2e^{-x}h(0)\) in the numerator. The identity
\[
 2\int_0^\infty\frac{e^{-2x}-e^{-x}}{1-e^{-2x}}\,dx=-\log4
\]
proves equality with~\eqref{eq-finite-fd-arithmetic-weil}.
Only prime powers \(n<e^{2N}\) enter on the support in question.

Put \(h_N=2^{-N}\) and
\[
 t_j(x)=\max\{1-|x-jh_N|/h_N,0\},\qquad
 b_j=t_j-t_0,
\]
where \(-N/h_N<j<N/h_N\) and \(j\ne0\).
These \(2N2^N-2\) functions form the stated basis of \(V_N\):
all interior hats have the same integral \(h_N\), so their
coefficient sum is exactly the mean-zero condition.
The correlation of the central hat is
\[
 b(x)=(t_0*t_0)(x)
 =\frac1{6h_N^2}\sum_{\ell=0}^4
       (-1)^\ell\binom4\ell
             (x+(2-\ell)h_N)_+^3.
\]
It can be checked by integration on the two intervals:
\[
 b(x)=
 \begin{cases}
 2h_N/3-x^2/h_N+|x|^3/(2h_N^2),&|x|\le h_N,\\
 (2h_N-|x|)^3/(6h_N^2),&h_N\le|x|\le2h_N,\\
 0,&|x|\ge2h_N .
 \end{cases}
\]
Let \(W\) denote the linear functional in
\eqref{eq-finite-fd-arithmetic-weil}, and define real kernels
\[
 g(d)=W(b(\,\cdot-d)),\qquad
 a(d)=W\left(\int_0^d b(\,\cdot-u)\,du\right).
\]
The first kernel is even and the second odd. In the Fourier
variable,
\[
 a(d)=\sum_{\gamma\in\Gamma}
      m_\gamma|\widehat t_0(\gamma)|^2
                   \frac{\sin(\gamma d)}{\gamma}.
\]
The identity follows by integrating the absolutely convergent
correlation series; equivalently it follows from the compact
primitive, after taking the basis differences.
Consequently the Gram and primitive matrices are
\[
 \begin{split}
 G_{ij}&=g((j-i)h_N)-g(jh_N)-g(ih_N)+g(0),\\
 B_{ij}&=a((j-i)h_N)-a(jh_N)+a(ih_N),\\
 H_{ij}&=q\left(i\int_{-N}^{\,\cdot}b_j,b_i\right)=-iB_{ij}.
 \end{split}
\]
Thus \(G\) is real symmetric and \(B\) real antisymmetric, and
\[
 \operatorname{tr}(C_N^{2k})
       =(-1)^k\operatorname{tr}\bigl((G^{-1}B)^{2k}\bigr).
 \label{eq-finite-fd-arithmetic-trace}
\]
This evaluates the invariant trace without a matrix square root.

\section{The trace defect and its completeness}\label{sec-finite-arithmetic-traces}
We now prove the exact finite certificate by comparing the counted Taylor moments with the unweighted operator trace.
\begin{proof}[Proof of Theorem~\ref{thm-finite-arithmetic-completeness}]

The paired Hadamard product gives
\[
 S_k=2\sum_{\gamma>0}\frac{m_\gamma}{\gamma^{2k}}.
\]
The trace of \(C^{2k}\) is
\(2\sum_{\gamma>0}\gamma^{-2k}\), since each distinct signed
coordinate is one-dimensional. Compression decreases each
singular value: the approximation-number characterization gives
\(s_j(P_NCP_N)\le s_j(C)\). Summing their \(2k\)-th powers
therefore proves
\[
 D_{N,k}\ge
 2\sum_{\gamma>0}(m_\gamma-1)\gamma^{-2k}
 \ge 2E(T)T^{-2k}.
\]
The first inequality is strict before subtracting the excess:
\(C_N\) has finite rank and \(C\) has infinitely many nonzero
singular values. Thus \(D_{N,k}>0\).

The spaces \(V_N\) are nested and dense in the Weil space, by Lemma~\ref{lem-finite-arithmetic-dyadic-density}. The min--max principle
makes each positive eigenvalue of \(C_N\) nondecreasing with \(N\);
applied to \(-C_N\), it makes the absolute values of the negative
eigenvalues nondecreasing. Adding zero eigenvalues when necessary,
their even-power sum is nondecreasing. This proves monotonicity
of \(D_{N,k}\).

Lemma~\ref{lem-finite-arithmetic-dyadic-density} gives \(C_N\to C\) in
Hilbert--Schmidt norm. To pass to higher powers, use
\[
 A^{2k}-B^{2k}
 =\sum_{j=0}^{2k-1}A^j(A-B)B^{2k-1-j}.
\]
In each summand, one of the powers besides \(A-B\) contains
at least one factor. Put that factor in Hilbert--Schmidt norm,
put \(A-B\) in the same norm, and bound the remaining powers
in operator norm. The ideal inequality
\(\|UV\|_1\le\|U\|_2\|V\|_2\) proves convergence in trace norm,
since the operator and Hilbert--Schmidt norms remain bounded.
The asserted limit follows.

For the supremum, list the numbers \(1/\gamma\) belonging to
multiple positive ordinates, each repeated \(m_\gamma-1\) times,
and denote this nonnegative sequence by \(v\). It belongs to
\(\ell^2\). Monotonicity in \(N\) gives
\[
 \sup_N H_{N,k}=\|v\|_{2k}^{-1},
\]
with the right side infinite for the empty sequence.
For a nonempty sequence, its largest entry is
\(v_{\max}=1/\gamma_*\), and
\[
 v_{\max}^{2k}\le\sum_jv_j^{2k}
 \le v_{\max}^{2k-2}\sum_jv_j^2.
\]
Taking \(2k\)-th roots shows
\(\|v\|_{2k}\to v_{\max}\). Moreover
\(\|v\|_{2k}\ge v_{\max}\) for every \(k\). These two facts prove
the supremum identity, including the empty case.

A strict defect bound makes the nonnegative integer \(E(T)\)
less than one and hence zero. Conversely, when \(E(T)=0\),
discreteness of the zeros gives \(\gamma_*>T\); the supremum
identity then supplies a finite pair with \(H_{N,k}>T\).
\end{proof}
For a fixed height, one may enumerate $(N,k)$ and refine the ball precision until the strict inequality is certified. When the packet is simple, continuity of the finite arithmetic expressions and positive definiteness of $G_N$ make this search terminate. If a multiple zero lies in the packet, the lower bound prevents termination by a false strict inequality.

\begin{example}[The smallest multiset contrast]\label{ex-finite-arithmetic-double}
Consider positive ordinates $a<b$, with multiplicities $2$ and $1$, and include their negatives. Then $S_k=4a^{-2k}+2b^{-2k}$ while $\tr C^{2k}=2a^{-2k}+2b^{-2k}$. The full defect is $2a^{-2k}$, so $(2/D_k)^{1/(2k)}=a$ at every $k$. Changing the norm weight at $a$ changes $S_k$ but leaves the dimension of its operator eigenspace equal to one. This finite example explains why the comparison detects a repeated zero.
\end{example}

\section{Approximation, separation, and certificate size}\label{sec-finite-arithmetic-error}
This section proves the quantitative information carried by the same trace defect. Its estimates apply without knowing the zero ordinates as numerical inputs.

The same defect controls the operator approximation, without further
matrix entries. All operator norms below are for the Weil Hilbert norm.

\begin{proposition}[An operator bound from an even trace defect]
\label{prop-finite-fd-even-operator}
For every \(N,k\ge1\),
\[
 \|C-C_N\|\le\frac2{\sqrt3}\,D_{N,k}^{1/(2k)}.
\]
The constant \(2/\sqrt3\) is sharp in the elementary selfadjoint
block estimate used in this proof.
\end{proposition}
\begin{proof}
Write \(P=P_N\), \(Q=I-P\), and let \(v_j\) be an orthonormal
eigenbasis for the finite compression on \(P\mathcal H\).
Scalar convexity, applied to the spectral measure of \(C\) at
\(v_j\), gives
\[
 |\langle Cv_j,v_j\rangle|^{2k}
       \le\langle |C|^{2k}v_j,v_j\rangle.
\]
After summing, and using \(S_k\ge\operatorname{tr}|C|^{2k}\),
we obtain
\[
 D_{N,k}\ge\operatorname{tr}(Q|C|^{2k}Q).
\]
For a unit vector \(v\in Q\mathcal H\), the power-mean
inequality for its spectral measure gives
\[
 \|Cv\|^{2k}\le\langle |C|^{2k}v,v\rangle
       \le\operatorname{tr}(Q|C|^{2k}Q)\le D_{N,k}.
\]
Thus \(\delta=\|CQ\|\le D_{N,k}^{1/(2k)}\).

Relative to \(P\mathcal H\oplus Q\mathcal H\), write
\[
 C-C_N=\begin{pmatrix}0&B^*\\B&D\end{pmatrix}.
\]
The column bound is \(BB^*+D^2\le\delta^2I\).
For a unit vector \((x,y)\), put \(a=\|x\|\),
\(b=\|y\|\), and \(w=\|Dy\|\). Then
\begin{align*}
 |\langle(C-C_N)(x,y),(x,y)\rangle|
 &\le2a\sqrt{\delta^2b^2-w^2}+bw\\
 &\le\delta\sqrt{4a^2b^2+b^4}
   =\delta\sqrt{4b^2-3b^4}
   \le\frac{2\delta}{\sqrt3}.
\end{align*}
The second inequality is the ordinary two-dimensional
Cauchy--Schwarz inequality. The last polynomial attains its
maximum at \(b^2=2/3\). Taking the supremum proves the assertion.
Sharpness of this block estimate follows from the scalar blocks
\(B=\delta\sqrt{2/3}\), \(D=\delta/\sqrt3\), whose omitted
column has norm \(\delta\) and whose resulting block matrix has
norm \(2\delta/\sqrt3\).
\end{proof}

Let \(\gamma_1\le\gamma_2\le\cdots\) now list the positive
ordinates with multiplicity. This counted list is used only in the
following exact size comparison.

\begin{proposition}[Dimension and moment order]
\label{prop-finite-fd-certificate-size}
Put \(d_N=\dim V_N=2r_N\). For every \(k\ge1\),
\[
 D_{N,k}\ge2\sum_{j>r_N}\gamma_j^{-2k}.
\]
Consequently a strict certificate \(D_{N,k}<2/T^{2k}\)
requires \(d_N\ge2n(T)\), where \(n(T)\) counts positive
zeros through \(T\) with multiplicity. For each fixed \(N\),
\[
 \lim_{k\to\infty}H_{N,k}=\gamma_1.
\]
\end{proposition}
\begin{proof}
The rank is at most \(d_N\), and compression decreases every
singular value. Hence \(\operatorname{tr}(C_N^{2k})\) is at
most the sum of the largest \(d_N\) even powers of the singular
values of \(C\). The counted signed ordinate list contains each
such singular value at least as many times as the distinct
coordinate list. Its largest \(2r_N\) even powers sum to
\(2\sum_{j\le r_N}\gamma_j^{-2k}\). Subtraction from \(S_k\)
proves the tail bound. If \(n(T)>r_N\), its first omitted
term is at least \(2/T^{2k}\), contradicting the strict
certificate. This proves the dimension requirement.

Write \(\lambda_1=1/\gamma_1=\|C\|\) and
\(\beta_N=\|C_N\|\). We claim \(\beta_N<\lambda_1\).
Equality would give a unit vector in \(V_N\) attaining an
extreme Rayleigh value of \(C\). Positivity of
\(\lambda_1I\mp C\) would make it a \(C\)-eigenvector with
eigenvalue \(\pm\lambda_1\). The compact-primitive identity
then gives, as equality in the Weil space,
\[
 i\int_{-N}^{x}f(y)\,dy=\pm\lambda_1 f(x).
\]
The injective compact-support embedding makes this an equality
of ordinary functions. Differentiating gives a first-order
constant-coefficient equation, with \(f(-N)=0\), and therefore
\(f=0\). This contradicts its unit norm and proves the claim.

The summable counted reciprocal-square sequence gives
\(S_k^{1/(2k)}\to\lambda_1\). Moreover,
\[
 0\le\frac{\operatorname{tr}(C_N^{2k})}{S_k}
 \le\frac{d_N}{2}
       \left(\frac{\beta_N}{\lambda_1}\right)^{2k}
 \longrightarrow0.
\]
It follows that \(D_{N,k}^{1/(2k)}\to\lambda_1\), which is
exactly the last assertion.
\end{proof}

The dimension requirement and the fixed-space limit quantify two
constraints on the actual finite search. Increasing the moment
order alone in one space eventually returns its height threshold
to the first ordinate. The complete family in
Theorem~\ref{thm-finite-arithmetic-completeness} permits the space and the
moment order to vary together.

\label{sec-finite-fd-arithmetic-separation}

The arithmetic certificate also gives a separation bound on the entire
certified packet. Let \(d_N=\dim V_N\), and let
\(\alpha_N>0\) be the minimum Rayleigh quotient of \(q\) against
the \(L^2\) norm on \(V_N\). Thus
\[
 q(f,f)\ge\alpha_N\|f\|_{L^2(-N,N)}^2\qquad(f\in V_N).
\]
Both forms give a finite bound. Let \(M_N\) be the \(L^2\) Gram
matrix in the same basis as \(G_N\), and set
\[
 \mathcal T_N=\operatorname{tr}(G_N^{-1}M_N).
\]
The positive matrix \(G_N^{-1/2}M_NG_N^{-1/2}\) has largest
eigenvalue at most its trace \(\mathcal T_N\). Congruence by
\(G_N^{1/2}\) gives \(M_N\le\mathcal T_NG_N\), and therefore
\[
 \alpha_N\ge\mathcal T_N^{-1}.
\]
The trace is unchanged under every simultaneous invertible change
of coordinates for the two forms. A further bound, useful when
only the entries of the inverse have been enclosed, is
\[
 \alpha_N\ge
 \frac{1}{\bigl(\sum_{i,j}|(G^{-1})_{ij}|\bigr)
                 \operatorname{tr}M_N},\qquad
 \operatorname{tr}M_N=\frac{(4d_N-2)2^{-N}}3.
\]
The right-hand side therefore gives an admissible finite lower bound.
Every generic hat difference has squared \(L^2\) norm
\(4\cdot2^{-N}/3\).
The two hats adjacent to the central hat each reduce that value by
\(2^{-N}/3\), proving the trace formula.

\begin{proposition}[A finite separation inequality]
\label{prop-finite-fd-arithmetic-separation}
For every \(N,k\ge1\), \(T>0\), and every two distinct occurrences
in the zero multiset with \(0<\Im\rho\le T\), their
ordinates satisfy
\[
 |\gamma_1-\gamma_2|^2\ge
 \frac{3\alpha_N}{N^3}
       \left(1-\frac{D_{N,k}T^{2k}}2\right).
 \label{eq-finite-fd-separation-bound}
\]
The finite arithmetic data in Section~\ref{sec-finite-arithmetic-computation} give the strict bounds
\[
 \alpha_6>2.21\cdot10^{-11},\qquad
 |\gamma_1-\gamma_2|>3.44\cdot10^{-7}
       \quad(0<\gamma_1,\gamma_2\le90),
\]
where the two zeros in the second statement are two distinct
occurrences in the multiset, so this bound also excludes a repeated ordinate.
For the reciprocal spectral values, define
\[
 d(T)=\inf\left\{
  \left|\frac1\gamma-\frac1{\gamma'}\right|:
  0<|\gamma|\le T,\ \gamma'\in\Gamma,\ \gamma'\ne\gamma
 \right\}.
\]
Then the same calculation gives \(d(45)>8.49\cdot10^{-11}\).
\end{proposition}

\begin{proof}
Let \(e_\gamma\) be the unit vector of the coordinate indexed by
the distinct signed ordinate \(\gamma\), and put
\(p_N(\gamma)=\|P_Ne_\gamma\|_q^2\).
Choose an orthonormal eigenbasis \(u_j\) of the finite compression.
Scalar convexity of \(x\mapsto x^{2k}\), applied to the spectral
measure of \(C\) in each \(u_j\), gives
\[
 \langle Cu_j,u_j\rangle_q^{2k}
       \le\langle C^{2k}u_j,u_j\rangle_q.
\]
Adding these inequalities and expanding the positive trace in the
coordinate basis proves
\[
 D_{N,k}\ge
 2\sum_{\gamma>0}\frac{m_\gamma-1}{\gamma^{2k}}
 +\sum_{\gamma\in\Gamma}
             \frac{1-p_N(\gamma)}{\gamma^{2k}}.
 \tag{*}
\]
All summands are nonnegative. If a zero in the packet is multiple,
the first sum already gives \(D_{N,k}\ge2/T^{2k}\), and the
asserted separation inequality has a nonpositive right-hand side.
It remains to consider two distinct simple positive ordinates.

Put \(\delta=|\gamma_1-\gamma_2|\) and
\(v_+=(e_{\gamma_1}-e_{\gamma_2})/\sqrt2\).
For \(f\in V_N\), its Fourier transform obeys
\[
 \begin{split}
 |\widehat f(\gamma_1)-\widehat f(\gamma_2)|
 &\le\delta\int_{-N}^N|x f(x)|\,dx\\
 &\le\delta\left(\frac{2N^3}3\right)^{1/2}\|f\|_2.
 \end{split}
\]
The coordinates at these two ordinates have multiplicity one.
Dividing the squared estimate by two, and taking the supremum over
\(q(f,f)=1\), yields
\[
 \|P_Nv_+\|_q^2\le\frac{\delta^2N^3}{3\alpha_N}.
\]
The identical estimate holds for the negative contrast
\(v_-=(e_{-\gamma_1}-e_{-\gamma_2})/\sqrt2\).
In each two-dimensional coordinate space, extend the contrast
to an orthonormal basis. Positivity of \(I-P_N\) then shows
\[
 \sum_{\gamma\in\{\pm\gamma_1,\pm\gamma_2\}}
      (1-p_N(\gamma))
 \ge2\left(1-\frac{\delta^2N^3}{3\alpha_N}\right).
\]
Each of these four ordinates has modulus at most \(T\).
Substitution into \((*)\) and rearrangement proves the inequality.

The Gram lower bound follows from
\(\lambda_{\min}(G)\ge(\sum_{i,j}|(G^{-1})_{ij}|)^{-1}\)
and \(\|M_N\|\le\operatorname{tr}M_N\).
The calculation in Section~\ref{sec-finite-arithmetic-computation}
gives \(\mathcal T_6<45247524200\). Put
\(c=2210001/10^{17}=2.210001\cdot10^{-11}\). The exact product
\[
 c\,45247524200=0.999970737295242<1
\]
proves \(\alpha_6\ge\mathcal T_6^{-1}>c>2.21\cdot10^{-11}\).
Use the already verified rational upper bound
\(D_{6,3}<2.309270917\cdot10^{-12}\).
The remaining numerical comparison is the exact rational inequality
\[
 (3.44\cdot10^{-7})^2<
 \frac{3c}{6^3}
 \left(1-\frac{(2.309270917\cdot10^{-12})90^6}{2}\right).
\]
It proves the claimed separation from the two enclosed traces.

Finally consider a signed ordinate \(\gamma\) with
\(0<|\gamma|\le45\). An ordinate of the same sign and modulus
at most \(90\) has reciprocal distance greater than
\((3.44\cdot10^{-7})/(45\cdot90)\).
An ordinate of the same sign and modulus greater than \(90\)
has reciprocal distance greater than \(1/90\).
An opposite-sign ordinate has reciprocal distance greater than
\(1/45\). Taking the minimum proves
\[
 d(45)\ge\frac{3.44\cdot10^{-7}}{4050}
          >8.49\cdot10^{-11}.
\]
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm-finite-arithmetic-separation-main}]
The operator assertion is Proposition~\ref{prop-finite-fd-even-operator}; the separation assertion is Proposition~\ref{prop-finite-fd-arithmetic-separation}. Both use the same matrices as Theorem~\ref{thm-finite-arithmetic-completeness}.
\end{proof}
\section{Integer counts and finite deflation}\label{sec-finite-arithmetic-inertia}
This section derives the exact positive-index test and identifies what finite deletion preserves.
\begin{proof}[Proof of Theorem~\ref{prop-finite-fd-inertia-complete}]

Congruence by \(G_N^{-1/2}\) turns \(T H_N-G_N\) into
\(T C_N-I\) on \(V_N\). Sylvester's law of inertia therefore
identifies \(\iota_N(T)\) with the number of positive eigenvalues
of \(C_N\) greater than \(1/T\). The variational principle bounds
these by the positive eigenvalues of \(C\), and makes them
nondecreasing under the nested projections. The latter eigenvalues
are \(1/\gamma\), one per distinct positive ordinate.

Only finitely many exceed \(1/T\). None equals \(1/T\), by the
boundary condition. Operator-norm convergence \(C_N\to C\)
therefore places every eigenvalue above this threshold on the correct
side for all sufficiently large \(N\); the upper variational bound
excludes additional ones. This proves eventual equality.
The counted and distinct counts agree exactly for a simple packet,
which proves the finite equivalence. An unbounded sequence of simple
packets covers every positive ordinate. Conversely, when every zero
is simple, choose unbounded zero-free contour heights and apply the
finite equivalence at each one.
\end{proof}

This test uses no high-order Taylor coefficients. In an even--odd
basis of \(V_N\), both parity dimensions equal
\(r_N=N2^N-1\). Write
\[
 G_N=\begin{pmatrix}G_+&0\\0&G_-\end{pmatrix},\qquad
 H_N=\begin{pmatrix}0&iK\\-iK^{\mathsf T}&0\end{pmatrix},
\]
with real \(K\); its sign depends only on the order of the parity
basis. Eliminating the negative definite upper block in
\(T H_N-G_N\) gives the real symmetric test
\[
 \iota_N(T)=\operatorname{ind}_+
       \bigl(T^2K^{\mathsf T}G_+^{-1}K-G_-\bigr).
\]
This is an exact Schur-complement identity, not an approximation to
its eigenvalues.

The trace defect is also the Mellin integral of the integer deficit. Put $A_N(t)=n(t)-\iota_N(t)$. Reflection pairs the nonzero compression eigenvalues as $\pm\lambda_j$. For $\lambda>0$,
\[
 \lambda^{2k}=2k\int_{1/\lambda}^{\infty}t^{-2k-1}\,dt.
\]
Apply this first to the counted reciprocal ordinates in $S_k$ and then to the compression eigenvalues. The integrals converge, because their counting functions vanish near zero and are $O(t\log(t+3))$ at infinity. Subtraction gives the exact identity
\begin{equation}\label{eq-finite-trace-inertia-integral}
 D_{N,k}=4k\int_0^\infty A_N(t)t^{-2k-1}\,dt.
\end{equation}
At zero-free heights $A_N(t)$ decreases to $n(t)-n_{\rm dist}(t)$, an integer. A positive proportion alone does not force that integer to vanish.

\subsection{Deleting a finite simple packet}

The coordinate representation also records exactly what remains
after a finite certified simple packet has been removed.

\begin{proposition}\label{prop-finite-simple-deflation}
Let $S$ be a finite set of positive simple zero ordinates, and
write $\pm S$ for its signed counterpart. Delete these coordinates
from the Weil form and from the reciprocal multiplication operator:
\[
 q_S(f,g)=q(f,g)-\sum_{u\in\pm S}
                  \widehat f(u)\overline{\widehat g(u)},
 \qquad C_S=C|_{\{e_u:u\in\pm S\}^{\perp}}.
\]
For $k\ge1$, put $S_k^S=S_k-2\sum_{u\in S}u^{-2k}$. Then
\begin{equation}\label{eq-finite-deflation-excess}
 S_k^S-\operatorname{tr}C_S^{2k}
 =S_k-\operatorname{tr}C^{2k}
 =2\sum_{\gamma>0}(m_\gamma-1)\gamma^{-2k}.
\end{equation}
In the same coefficient basis as $G_N,H_N$, set
$e_u=(\widehat b_1(u),\ldots,\widehat b_d(u))$. The corresponding
matrices satisfy
\begin{align*}
 G_N^S&=G_N-\sum_{u\in\pm S}e_u^*e_u,\qquad
 H_N^S=H_N-\sum_{u\in\pm S}u^{-1}e_u^*e_u,\\
 TH_N^S-G_N^S
   &=(TH_N-G_N)-\sum_{u\in\pm S}(T/u-1)e_u^*e_u.
\end{align*}
At every $T>0$ with $S\subset(0,T)$, both the counted positive zero count and the
distinct positive coordinate count decrease by $|S|$, so their
difference remains $E(T)$.
\end{proposition}

\begin{proof}
In the weighted sampling realization, deleting the coordinates is
the orthogonal projection onto their complement. The image of the
dense test space is dense in that complement: approximate any vector
there in the original space and apply the projection. Thus the
completion of the projected tests, modulo their null space, is
exactly the displayed space for $C_S$. Each deleted coordinate has
weight one because its zero is simple. Its contribution to both
$S_k$ and $\operatorname{tr}C^{2k}$ is $u^{-2k}$. Subtracting
these finitely many terms in the absolutely convergent sums proves
\eqref{eq-finite-deflation-excess}.

For a coefficient column $c$, evaluation is $e_uc$, and its
squared modulus is $c^*e_u^*e_uc$. The reciprocal operator
multiplies that coordinate by $u^{-1}$. These two facts prove
the first two matrix identities; their stated linear combination
proves the third. Deleting a positive simple zero subtracts one
from each of the two positive counts, which proves the last claim.
\end{proof}

Finite deletion can change the approximation error of a chosen
compression. Formula~\eqref{eq-finite-deflation-excess} shows that
the intrinsic multiplicity excess itself is preserved exactly.
Iteration with a height-dependent deleted packet requires an
estimate for the resulting compression error and for the cross
terms with that growing packet. The finite identity does not bound those errors for successive growing remainders.
\section{Certified arithmetic evaluation}\label{sec-finite-arithmetic-computation}
This section gives the inputs, enclosures, and exact comparisons for the finite numerical conclusion.
\begin{proof}[Proof of Theorem~\ref{thm-finite-arithmetic-computation}]

The following are strict rational height certificates from
\eqref{eq-finite-fd-arithmetic-weil}. Each displayed upper bound \(U\)
encloses \(D_{N,k}\), and each row satisfies the exact rational
inequality \(U<2/T^{2k}\).
\[
\begin{array}{c|r|r|c|c|c}
 N&\dim V_N&\text{prime powers}&k&U&T\\ \hline
 1&2&5&9&3.946530144\,10^{-21}&14.134\\
 2&14&24&3&2.539105111\,10^{-8}&20.704\\
 3&46&98&3&5.419648073\,10^{-9}&26.782\\
 4&126&465&2&7.880330238\,10^{-7}&39.913\\
 5&318&2532&2&1.318023575\,10^{-7}&62.413\\
 6&766&15040&3&2.309270917\,10^{-12}&97.632
\end{array}
\]
In particular, this finite arithmetic calculation certifies
simplicity of every nontrivial zero with
\(0<\Im\rho\le97.632\).
The largest prime power in that calculation is \(162751\).
Proposition~\ref{prop-finite-fd-even-operator} also gives the strict
operator estimate \(\|C-C_6\|<0.0133\): raising this bound
to the sixth power reduces its verification to the exact rational
inequality \(64(2.309270917\cdot10^{-12})<27(0.0133)^6\).

Here is the numerical error control. On each dyadic interval,
\(h(x)+h(-x)\) is a rational polynomial of degree at most four.
The polar integrals are polynomial-exponential antiderivatives.
The remaining integrals have the form
\[
 I_{\ell,r}=\int_{\ell h_N}^{(\ell+1)h_N}
       \frac{x^r e^{-x/2}}{1-e^{-2x}}\,dx,\qquad 0\le r\le4.
\]
At the origin the constant term is cancelled before evaluation.
Writing
\(\operatorname{exprel}(z)=(e^z-1)/z={}_1F_1(1;2;z)\),
the regular integrand for \(r\ge1\) is
\[
 \frac{x^{r-1}e^{-x/2}}{2\operatorname{exprel}(-2x)}.
\]
The constant-term integrand is
\[
 -\frac32 e^{-x/2}
       \frac{\operatorname{exprel}(-3x/2)}
            {\operatorname{exprel}(-2x)}.
\]
The contribution of \(2h(0)e^{-2x}/(1-e^{-2x})\) beyond the
first interval is exactly
\(-h(0)\log(1-e^{-2h_N})\).
All integration callbacks are meromorphic on their complex
domains; interval division detects their possible poles.

Outward ball arithmetic at $430$ bits encloses all integrals, prime terms and matrix entries. Positive definiteness is the mathematical consequence of Suzuki's local coercivity, already used above. Numerically, the reflection decomposition gives two real Gram blocks of half the dimension. Direct interval inversion encloses both inverses, and a residual bound is checked at every level. The symmetric and antisymmetric entry identities are checked independently. For the normalized parity basis $(b_i+b_{-i})/\sqrt2,(b_i-b_{-i})/\sqrt2$, write its Gram blocks as $E,O$ and its real antisymmetric primitive block as $K$, so $B=\left(\begin{smallmatrix}0&K\\-K^{\mathsf T}&0\end{smallmatrix}\right)$. Then
\[
 \operatorname{tr}(C_N^{2k})=2\operatorname{tr}\bigl((E^{-1}KO^{-1}K^{\mathsf T})^k\bigr).
\]
This evaluates the even trace without a matrix square root and reduces peak memory. The original inverse has blocks $(E^{-1}+O^{-1})/2$ and $(E^{-1}-O^{-1})/2$, which give the required entrywise inverse bound. The code checks the parity formulas against the original entries before inversion. The scalar moments use the ball Taylor series of $\xi$ at $1/2$, followed by its formal logarithm; no zero ordinate is an input.

The strict interval comparisons give the displayed six rows. We next
give a second enclosure of the last row and the mass trace needed for
the stronger separation bound.

\paragraph{Taylor evaluation at level six.}
Put \(h=1/64\). The cubic correlation and its primitive can be written
\[
 \beta(u)=\frac16\sum_{\ell=-2}^{2}c_\ell(u-\ell)_+^3,\qquad
 \mathcal B(u)=\frac1{24}\sum_{\ell=-2}^{2}c_\ell(u-\ell)_+^4,
 \quad(c_{-2},\ldots,c_2)=(1,-4,6,-4,1).
\]
Thus \(b(x)=h\beta(x/h)\), \(\mathcal B'=\beta\), and
\(\mathcal B(-u)=1-\mathcal B(u)\). For the tests defining
\(g(kh)\) and \(a(kh)\), their even sums are respectively
\[
 \begin{split}
 s_{g,k}(x)&=h\{\beta(x/h-k)+\beta(x/h+k)\},\\
 s_{a,k}(x)&=h^2\{\mathcal B(x/h+k)-\mathcal B(x/h-k)\}.
 \end{split}
\]
These identities follow by integrating \(b\), using its evenness
and \(\int b=h^2\). All required indices satisfy \(0\le k\le766\);
both sums vanish for \(x\ge12\). On each interval
\([rh,(r+1)h]\) they are polynomials of degree at most four,
with exact rational coefficients.

The pole integrals have elementary expressions. Direct integration
of the central hat gives
\[
 L=\int_{\mathbb R}b(x)e^{x/2}\,dx
   =\left(\frac{16\sinh^2(h/4)}h\right)^2.
\]
Translation and integration in the shift then give the pole
contributions \(2L\cosh(kh/2)\) and \(4L\sinh(kh/2)\).
For the archimedean contribution put
\[
 K(x)=\frac{e^{-x/2}}{1-e^{-2x}}-\frac1{2x}
     =\frac{xe^{x/2}-\sinh x}{2x\sinh x}.
\]
Its singularity at zero is removable. For either test \(\eta\)
and \(s(x)=\eta(x)+\eta(-x)\), the entire archimedean term in
\eqref{eq-finite-fd-arithmetic-weil} equals
\[
 \begin{split}
 &-\eta(0)\{\log(2h)+\log\pi+\gamma_{\!E}\}\\
 &\quad-\frac12\int_0^h\frac{s(x)-s(0)}x\,dx
       -\frac12\int_h^{12}\frac{s(x)}x\,dx
       -\int_0^{12}K(x)s(x)\,dx .
 \end{split}
\]
Indeed, cutting the original integral off at \(\varepsilon>0\)
gives
\(\int_\varepsilon^\infty
 2e^{-2x}\eta(0)/(1-e^{-2x})\,dx
 =-\eta(0)\log(1-e^{-2\varepsilon})\).
Subtracting the constant part of \(s(x)/(2x)\) on \((0,h)\)
and taking the limit proves the displayed identity, including
the finite constant and the tail beyond the support.

The first two integrals are exact polynomial integrals and logarithms.
For example, on a cell write \(t=x/h-r-\tfrac12\). For \(r\ge1\),
the needed singular moments satisfy
\[
 T_{r,0}=\log\frac{r+1}r,\qquad
 T_{r,j}=\int_{-1/2}^{1/2}t^{j-1}\,dt
                   -(r+\tfrac12)T_{r,j-1}.
\]
On the first cell,
\((t^j-(-1/2)^j)/(t+1/2)
 =\sum_{\ell=0}^{j-1}(-1/2)^\ell t^{j-1-\ell}\);
hence the subtracted integral has rational coefficients as well.

The remaining integration error admits a uniform explicit bound.
Every disk of radius one about a cell centre lies in
\(\lvert\Im z\rvert\le1\), \(\lvert z\rvert<13\). Writing
\(z=x+iy\), one has
\[
 |\sinh z|^2=\sinh^2x+\sin^2y
       \ge(\sin1)^2|z|^2.
\]
The power series also gives
\[
 |ze^{z/2}-\sinh z|
 \le\frac{|z|^2}{2}e^{|z|/2}
       +\frac{|z|^3}{6}\cosh|z|.
\]
Consequently, throughout these disks,
\[
 |K(z)|\le
 \frac{e^{13/2}/4+13\cosh(13)/12}{\sin1}<10^6.
\]
There are no poles in the disks after removing the singularity
at zero. Cauchy's coefficient bound shows that the degree-\(39\)
Taylor polynomial at a cell centre has error at most
\[
 R=10^6\frac{(h/2)^{40}}{1-h/2}
\]
everywhere on the cell. Taylor coefficients are enclosed by outward
power-series arithmetic. Integrating the polynomial exactly and
adding \(hR/2^j\) to the radius encloses
\[
 K_{r,j}=\int_{rh}^{(r+1)h}
          K(x)(x/h-r-\tfrac12)^j\,dx,\qquad 0\le j\le4.
\]
This error follows directly from
\(\lvert x/h-r-\tfrac12\rvert\le1/2\).
It includes the first cell, where no numerical endpoint limit
is required.

The prime sum is finite. Outward evaluation proves
\(162754<e^{12}<162755\); an exact sieve up to \(162754\)
gives \(15040\) prime powers, with maximum \(162751\).
For each \(n=p^\ell\), outward logarithms verify its cell
\(rh<\log n<(r+1)h\). The five sums
\[
 \sum_{\log n\ \mathrm{in\ cell}\ r}
 \frac{\log p}{\sqrt n}
       (\log n/h-r-\tfrac12)^j,\qquad0\le j\le4,
\]
therefore evaluate every prime contribution by the same rational
cell polynomials. The cutoff, all cell assignments, the kernel
bound and every strict comparison are checked with outward
arithmetic.

\paragraph{The mass trace.}
Use the unnormalized parity basis
\[
 e_j=b_j+b_{-j},\qquad o_j=b_j-b_{-j},
 \qquad1\le j\le383.
\]
The exact inverse map is \(b_j=(e_j+o_j)/2\),
\(b_{-j}=(e_j-o_j)/2\). In these coordinates put
\[
 \begin{split}
 (G_{\mathrm e})_{ij}
  &=2\{g((j-i)h)+g((j+i)h)-2g(jh)-2g(ih)+2g(0)\},\\
 (G_{\mathrm o})_{ij}
  &=2\{g((j-i)h)-g((j+i)h)\},\\
 F_{ij}&=2\{a((j-i)h)+a((j+i)h)-2a(jh)\}.
 \end{split}
\]
Reflection gives
\[
 G=\begin{pmatrix}G_{\mathrm e}&0\\0&G_{\mathrm o}\end{pmatrix},
 \qquad
 H=\begin{pmatrix}0&-iF\\iF^{\mathsf T}&0\end{pmatrix}.
\]
These are simultaneous congruences of the original matrices;
in the normalized coordinates above they are \(G_{\mathrm e}=2E\),
\(G_{\mathrm o}=2O\), and \(F=2K\). With
\(X=G_{\mathrm e}^{-1}F\) and
\(Y=G_{\mathrm o}^{-1}F^{\mathsf T}\), direct multiplication gives
\[
 (G^{-1}H)^2=\operatorname{diag}(XY,YX),\qquad
 \operatorname{tr}(C_6^6)=2\operatorname{tr}((XY)^3).
\]
The ordinary mass correlation is exactly
\[
 m(kh)=\int_{\mathbb R}t_0(x)t_k(x)\,dx
  =\begin{cases}
     2h/3,&k=0,\\
     h/6,&|k|=1,\\
     0,&|k|\ge2.
    \end{cases}
\]
Integrating the overlapping linear pieces proves these values.
The matrices \(M_{\mathrm e},M_{\mathrm o}\) are obtained from
the two displayed Gram formulas by replacing \(g\) with \(m\).
For instance, direct integration of the first two parity functions
gives
\(\|e_1\|_2^2=8h/3=1/24\) and
\(\|o_1\|_2^2=4h/3=1/48\), in agreement with those entries.
Thus the ordinary and Weil forms use exactly the same coordinates.

Verified real-ball solves at \(512\) bits, with the above
Taylor remainders included, give
\[
 \begin{split}
 D_{6,3}
 &\in[\,2.30927091609723675733890226894
             \ \pm 3\cdot10^{-30}\,]\,10^{-12},\\
 \mathcal T_6
 &=\operatorname{tr}(G_{\mathrm e}^{-1}M_{\mathrm e})
       +\operatorname{tr}(G_{\mathrm o}^{-1}M_{\mathrm o})
       <45247524200 .
 \end{split}
\]
The deliberately widened displayed enclosure is still strictly
below \(2.309270917\cdot10^{-12}\).
For the scalar moment the same arithmetic evaluates
\(S_3=6[w^6]\log\xi(1/2+w)\); the factor six and its sign follow
by substituting \(w=iz\) in the definition of \(S_3\).
No zero ordinate enters any of these operations.
The positive-form trace argument preceding
Proposition~\ref{prop-finite-fd-arithmetic-separation} now gives
the stated coercivity and separation bounds. The norm bound and
the height follow from their exact rational comparisons above.

The proof uses the enclosure guarantee of ball arithmetic
\citep[\S\S2, 4--5]{Johansson2017arb}. The first evaluation also uses
certified complex integration \citep[\S2]{Johansson2018integration},
whose enclosure contract is stated in \citet{flint-acb-calc}.
The Taylor evaluation supplies its own explicit remainder.
Neither calculation is a formalization in a proof assistant.
\end{proof}
\section{A finite input-accuracy bound}\label{sec-finite-arithmetic-accuracy}
This section bounds propagation of arithmetic entry errors through the Hermitian pencil. It separates the numerical accuracy problem from the mathematical distance of a true defect to its threshold.
\begin{proposition}[Perturbing the Hermitian pencil]\label{prop-finite-arithmetic-input-error}
Let $G>0$ and $H=H^*$ be $d\times d$ matrices, $G\ge g_0I$ with $g_0>0$, and $\|G^{-1/2}HG^{-1/2}\|\le1/4$. Suppose Hermitian matrices $G_0,H_0$ differ entrywise by at most $\varepsilon$, and put $\tau=d\varepsilon/g_0\le1/8$. Then $G_0>0$ and
\[
 \left|\tr((G_0^{-1}H_0)^{2k})-
                \tr((G^{-1}H)^{2k})\right|
 \le4kd^2\varepsilon/g_0.
\]
Consequently, if $|S_{k,0}-S_k|\le T^{-2k}/4$ and
\[
 \varepsilon\le\min\{g_0/(8d),\ g_0T^{-2k}/(16kd^2)\},
\]
the central trace defect differs from $D_{N,k}$ by at most $T^{-2k}/2$.
\end{proposition}
\begin{proof}
Put $B=G^{-1/2}HG^{-1/2}$, $E=G^{-1/2}(G_0-G)G^{-1/2}$, and $F=G^{-1/2}(H_0-H)G^{-1/2}$. The entrywise error bound implies $\|E\|,\|F\|\le\tau$. In particular $I+E>0$. The generalized eigenvalues of $(H_0,G_0)$ are those of
\[
 \widetilde B=(I+E)^{-1/2}(B+F)(I+E)^{-1/2}.
\]
For $R=(I+E)^{-1/2}$, functional calculus gives $\|R\|\le(1-\tau)^{-1/2}$ and
\[
 \|R-I\|(\|R\|+1)\le\frac{\tau}{1-\tau}.
\]
Thus $\|\widetilde B-B\|\le\tau(1+\|B\|)/(1-\tau)\le2\tau$. Both matrices have norm at most one. The variational principle displaces each ordered eigenvalue by at most $2\tau$, and $x^{2k}$ is $2k$-Lipschitz on $[-1,1]$. Summing over $d$ eigenvalues gives $4kd\tau$. Adding the scalar moment error proves the second assertion. The matrices may be chosen over $\mathbb Q(i)$, making the central trace exactly rational; a floating evaluation instead must add its own rounding bound.
\end{proof}
In the zeta application $\|C\|^2\le S_1<1/16$, the last inequality being enclosed by the same ball Taylor computation as the certificates. One may take $g_0=(\sum_{i,j}|(G^{-1})_{ij}|)^{-1}$. Hence every quantity needed in Proposition~\ref{prop-finite-arithmetic-input-error} has a finite certified value. This bound makes no assertion about the number of operations or about the size of a successful $(N,k)$ at a growing height.
\section{Logarithmic support for a positive proportion}
This section proves the quantitative inertia bound by putting separated sampling coordinates into the prescribed arithmetic spaces.
\subsection{The nonnegative pair input}
We use the Fourier convention $\mathcal Fg(\alpha)=\int g(u)e^{-2\pi i\alpha u}\,du$ in this subsection. The proof of Lemma~8 of \citet{CGL2020}, together with their certified test in Section~4.1.1, supplies an even nonnegative Schwartz function $g$ with $g(0)=1$ such that, for every $\epsilon>0$,
\begin{equation}\label{eq-finite-cgl-pairs}
 \sum_{0<\gamma_j,\gamma_k\le T}
 g\!\left(\frac{(\gamma_j-\gamma_k)\log T}{2\pi}\right)
 \frac4{4+(\gamma_j-\gamma_k)^2}
 \le(1.3155+\epsilon+o(1))n(T).
\end{equation}
The indices label occurrences. This is the intermediate pair-sum inequality in that proof, before it is bounded below by the diagonal multiplicity sum. It uses Dirichlet GRH through the form-factor lower bound on $1\le|\alpha|\le3/2-\delta$. Alp\"oge's Dirichlet theorem makes this input unconditional. The published bound and existence of its certified test are used here; the optimization is not repeated.

The weight in \eqref{eq-finite-cgl-pairs} can be removed at cost $o(n(T))$. Write $L=\log T$ and $d=\gamma_j-\gamma_k$. For $|d|\le1$, Schwartz decay gives $d^2|g(dL/(2\pi))|\le C/L^2$, and the unit-interval zero bound gives $O(L)$ partners for each occurrence. This part is $O(n(T)/L)$. For $|d|>1$, use $|g(dL/(2\pi))|\le C L^{-4}|d|^{-4}$ and sum unit-distance shells; the bound is $O(n(T)/L^3)$. Since $1-4/(4+d^2)\le\min\{d^2/4,1\}$, these estimates prove the assertion. Removing the $n(T)$ labelled diagonal terms therefore gives the hypothesis of Theorem~\ref{thm-finite-quantitative-inertia} with $I_g=0.3155+\epsilon$.

For comparison, Montgomery and Taylor's cosine test gives $I_g$ arbitrarily close to $1-c_{\rm MT}$ \citep[p.~381]{Montgomery1975}. Its Fourier-side function is a normalized $\cos(\sqrt2 s)$ on $[-1/2,1/2]$. Dilation and smooth approximation produce nonnegative strict-band tests with the same limiting value. Thus the original constant $d_{\rm MT}$ is also an instance of the general assertion.

\subsection{From separated coordinates to the fixed arithmetic space}
\begin{proof}[Proof of Theorem~\ref{thm-finite-quantitative-inertia}]
We prove its general assertion. Fix $\kappa<1-I_g/2$. Choose $\epsilon>0$ and $0<\alpha<\beta<1$ so that
\[
 \beta-\alpha-\frac{I_g}{2(1-\epsilon)}>\kappa.
\]
Continuity and $g(0)=1$ give $\delta>0$ with $g(u)\ge1-\epsilon$ for $|u|\le\delta$. Every unordered pair of distinct labels in $[\alpha T,\beta T]$ at distance less than $h=2\pi\delta/\log T$ contributes at least $2(1-\epsilon)$ to the ordered off-diagonal sum. The number of such pairs is therefore at most $(I_g/(2(1-\epsilon))+o(1))n(T)$. Form the finite graph joining these pairs, and delete one endpoint of every edge. The remaining labels have mutually $h$-separated ordinates. The Riemann--von Mangoldt formula gives a set
\[
 Z_T=\{\gamma_1,\ldots,\gamma_M\}\subset[\alpha T,\beta T],
 \qquad M\ge\kappa n(T)
\]
for large $T$. Its ordinates are distinct. A selected ordinate may still have multiplicity greater than one; those other occurrences stay in the sampling measure and only strengthen its positive contribution.

Write
\[
 Q_T(f)=\sum_{\gamma\in\Gamma}m_\gamma
             (T/\gamma-1)|\widehat f(\gamma)|^2,
 \qquad
 \|f\|_T^2=\sum_{\gamma\in\Gamma}m_\gamma
             (1+T/|\gamma|)|\widehat f(\gamma)|^2.
\]
The second expression bounds the absolute sesquilinear form of the
first. If \(\gamma_0>0\) is the least absolute ordinate, then
\(\|f\|_T^2\le(1+T/\gamma_0)q(f)\).
The unit-interval counted zero bound gives
\begin{equation}\label{eq-finite-strong-inertia-count-sums}
 \begin{split}
 n(T)&=O(T\log(3T)),\\
 \sum_{0<|\gamma|\le T}\frac{m_\gamma}{|\gamma|}
       &=O(\log^2(3T)),\\
 \sum_{|\gamma|>T}\frac{m_\gamma}{\gamma^2}
       &=O\bigl(\log(3T)/T\bigr).
 \end{split}
\end{equation}
These follow by summing over unit intervals, with the finite initial
range absorbed in the constants.

Take \(N=\lceil A\log T\rceil\), \(a=\lfloor N/2\rfloor\), and
\[
 g_a(x)=\frac1a(1-|x|/a)_+,
 \qquad
 K_a(t)=\widehat g_a(t)
       =\left(\frac{\sin(at/2)}{at/2}\right)^2.
\]
The integral of \(g_a\) is one. Define
\[
 d_j=K_a(\gamma_j),\qquad
 f_j(x)=e^{i\gamma_jx}g_a(x)-d_jg_a(x),\qquad
 Uc=\sum_{j=1}^M c_jf_j.
\]
Every \(f_j\) has integral zero and support in \([-a,a]\).
The selected sampling matrix is exactly \(I+R-dd^*\), with
\(R_{kj}=K_a(\gamma_k-\gamma_j)\) for \(k\ne j\) and zero diagonal.
The elementary bound
\(|K_a(t)|\le\min(1,4/(a^2t^2))\) and separation give
\[
 \|R\|\le\frac{4}{a^2}\,2h^{-2}\sum_{r\ge1}r^{-2},
 \qquad
 \|d\|^2\le\frac{16M}{a^4\alpha^4T^4}=o(1).
\]
Choose \(A\) sufficiently large that the selected matrix is bounded
below by \(1/2\) for every sufficiently large \(T\). Each selected
coefficient satisfies \(T/\gamma_j-1\ge1/\beta-1\), and its
multiplicity is at least one. Its total contribution to \(Q_T(Uc)\)
is therefore at least
\begin{equation}\label{eq-finite-strong-inertia-positive}
 \frac{1/\beta-1}{4}\|c\|_2^2.
\end{equation}
All remaining coordinates in \((0,T)\) have nonnegative
coefficients and can be omitted from a lower bound.

The negative part is confined to \(\gamma<0\) or \(\gamma>T\).
For these ordinates and all selected \(\gamma_j\),
\[
 |\gamma-\gamma_j|\ge c_0(T+|\gamma|),
 \qquad c_0=\min\{\alpha,(1-\beta)/2\}>0.
\]
For the uncorrected columns \(K_a(\gamma-\gamma_j)\), the row sum
is at most \(CM/[a^2(T+|\gamma|)^2]\). With output weight
\(m_\gamma(1+T/|\gamma|)\), the column sum is at most
\[
 \frac C{a^2}\sum_\gamma
 \frac{m_\gamma(1+T/|\gamma|)}{(T+|\gamma|)^2}
       \le\frac{C\log^2(3T)}{a^2T},
\]
by \eqref{eq-finite-strong-inertia-count-sums}. Weighted Schur therefore
bounds the squared operator norm of the entire negative sampling
part by
\begin{equation}\label{eq-finite-strong-inertia-negative}
 \frac{CM\log^2(3T)}{a^4T^3}
       =O\left(\frac{\log^3(3T)}{a^4T^2}\right)=o(1).
\end{equation}
Here the weighted Schur inequality follows directly from
\(|\sum_j k_{\gamma j}c_j|^2
 \le(\sum_j|k_{\gamma j}|)
        (\sum_j|k_{\gamma j}||c_j|^2)\), followed by summation
with the output weights.
The mean correction is negligible in the full norm, since
\[
 \|g_a\|_T^2\le\frac{16}{a^4}
   \sum_\gamma\frac{m_\gamma(1+T/|\gamma|)}{\gamma^4}
      \le\frac{C(1+T)}{a^4},
 \qquad \|d\|\|g_a\|_T=o(1).
\]
Equations~\eqref{eq-finite-strong-inertia-positive} and
\eqref{eq-finite-strong-inertia-negative} imply
\begin{equation}\label{eq-finite-strong-inertia-margin}
 Q_T(Uc)\ge c_\beta\|c\|_2^2
\end{equation}
with fixed \(c_\beta>0\), for all large \(T\).

We also need a bound on the full coefficient map. For any output
ordinate, at most three selected points lie within distance \(h\):
four \(h\)-separated points would span at least \(3h\) in an
interval of length \(2h\). On either side the remaining distances
are bounded below by successive positive multiples of \(h\).
Thus the unweighted row sum of
\(|K_a(\gamma-\gamma_j)|\) is at most
\(3+8(a h)^{-2}\sum_{r\ge1}r^{-2}=O(1)\), including arbitrarily
close unselected ordinates. For a fixed column, the counted zeros
within distance one contribute \(O(\log T)\). Outside that interval
and with \(|\gamma|\ge\alpha T/2\), the weight
\(1+T/|\gamma|\) is bounded, and unit-distance shells contribute
\[
 O\left(\frac1{a^2}\sum_{r\ge1}
                    \frac{\log(T+r)}{r^2}\right)=O(\log T).
\]
The remaining range \(|\gamma|<\alpha T/2\) contributes
\(O(\log^2(3T)/(a^2T))\), again by
\eqref{eq-finite-strong-inertia-count-sums}. Weighted Schur and the mean
correction consequently give
\begin{equation}\label{eq-finite-strong-inertia-fullnorm}
 \|U\|_{\mathbb C^M\to\|\cdot\|_T}=O(\sqrt{\log T}).
\end{equation}

Finally interpolate into the specified arithmetic space. Let
\(b=2^{-N}\), let \(I_b\) be nodal PL interpolation, and set
\[
 v_j=I_bf_j-g_a\int I_bf_j,\qquad U_Nc=\sum_jc_jv_j.
\]
The knots \(-a,0,a\) belong to the mesh, and \(g_a\) is an exact
mesh function. Hence \(v_j\in V_N\), with integral exactly zero.
Within the mesh cells,
\(\|f_j''\|_2\le CT^2/\sqrt a\). The derivative of a cell
interpolant is the average derivative; the one-dimensional Poincar\'e
inequality on each cell, followed by integration, gives
\[
 \|(I_bf_j-f_j)'\|_2\le CbT^2/\sqrt a,
 \qquad
 \|I_bf_j-f_j\|_2\le Cb^2T^2/\sqrt a.
\]
No derivative jump lies inside a mesh cell. Integration by parts gives $q(e)\le\|e'\|_1^2 S_1$ for each compactly supported error $e$. Since its support has length $2a$, Cauchy--Schwarz and the preceding derivative bound give $q(e)\le Cb^2T^4$, and in particular
\[
 q(I_bf_j-f_j)\le Ca b^2T^4.
\]
Also \(|\int I_bf_j|\le Cb^2T^2\), so the exact mean correction
satisfies the same bound. Therefore
\[
 \|U_N-U\|_{\mathbb C^M\to\|\cdot\|_T}
   \le C\sqrt{Ma}\,bT^{5/2}
   \le CbT^3\sqrt{a\log(3T)}.
\]
Choose \(A\) also so that \(A\log2>3\). Together with
\eqref{eq-finite-strong-inertia-fullnorm}, this makes the norm of the
pulled-back quadratic-form difference tend to zero:
\[
 \|U_N^*Q_TU_N-U^*Q_TU\|
 \le(\|U_N\|_T+\|U\|_T)\|U_N-U\|_T=o(1).
\]
The positive margin in \eqref{eq-finite-strong-inertia-margin} persists.
Thus the range of \(U_N\) is an \(M\)-dimensional positive subspace
for \(Q_T\) in \(V_N\). Sylvester's law identifies its finite
matrix as \(T H_N-G_N\), and proves the stated inertia bound.
For the numerical constant take $I_g=0.3155+\epsilon$ and then choose $\epsilon$ sufficiently small compared with $\eta$. The dimension and prime range follow directly from
\(\dim V_N=2N2^N-2\) and \(N\le A\log T+1\).
\end{proof}

\subsection{Approximation of isolated simple coordinates}
The same support scale approximates individual spectral coordinates on a somewhat smaller cohort. This assertion includes every complementary multiplicity in its error norm.
\begin{theorem}[Localized spectral coordinates]\label{thm-finite-localized-coordinates}
For every $0<\eta<0.6845$ and $\epsilon>0$, there are constants $A,\alpha,\beta,C,T_0>0$, with $0<\alpha<\beta<1$, such that for every $T\ge T_0$ there is a set of simple ordinates $Z_T=\{\gamma_1,\ldots,\gamma_M\}\subset[\alpha T,\beta T]$, with $M\ge(0.6845-\eta)n(T)$, and a map $U_N:\mathbb C^M\to V_N$, $N=\lceil A\log T\rceil$, satisfying
\[
 \|U_N-E\|\le\epsilon,\qquad
 \|CU_N-U_N\Lambda\|\le\frac C{T^2\log T}.
\]
Here $E$ places the standard basis at the selected unit spectral coordinates, $\Lambda=\diag(1/\gamma_j)$, and both norms have target the Weil completion. The same maps give $\iota_N(T)\ge M$, with the dimension and prime range of Theorem~\ref{thm-finite-quantitative-inertia}.
\end{theorem}
\begin{proof}
We first obtain the exact data needed by the approximation. Use the fixed nonnegative test in \eqref{eq-finite-cgl-pairs}. Call an occurrence bad if another labeled occurrence lies within $\delta/\log T$. For sufficiently small fixed $\delta$, continuity at zero makes the contribution of that other label at least $1-\kappa$. Since the diagonal-label contribution is $n(T)$, the off-diagonal bound gives at most $(0.3155+o(1))n(T)/(1-\kappa)$ bad occurrences. Choose $\kappa$ small, then restrict the good centers to $[\alpha T,\beta T]$, choosing $\alpha$ small and $\beta$ close to one. The zero-count asymptotic makes the lost fraction arbitrarily small. Every retained center is simple and is separated by $\delta/\log T$ from all other signed occurrences, including those outside $(0,T]$: for large $T$, both $\alpha T$ and $(1-\beta)T$ exceed $\delta/\log T$.

To bound their reciprocal-square crowding, use the fixed even function
\[
 h(u)=\left|\frac{\sin(\pi(u+i)/2)}{\pi(u+i)}\right|^2
 =\frac{\sin^2(\pi u/2)+\sinh^2(\pi/2)}{\pi^2(1+u^2)}.
\]
Its Fourier transform is the autocorrelation of $e^{-2\pi s}\mathbf1_{[-1/4,1/4]}(s)$, hence is continuous and supported in $[-1/2,1/2]$. It is an admissible test for the pair estimate in the proof of \citet[Lemma~8]{CGL2020}, after division by $h(0)$. Thus the weighted pair sum at heights through $2T$ is $O(n(T))$. On pairs with $|\gamma-\gamma'|\le1$, its weight $4/(4+(\gamma-\gamma')^2)$ is at least $4/5$. Markov's inequality deletes an arbitrarily small fraction of centers so that the local sum of $h((\gamma-\gamma')\log T/(2\pi))$ is bounded at each remaining center. The harmless change from $\log(2T)$ to $\log T$ follows either from the same fixed-band formula or by rescaling within its strictly interior Fourier support.

On an isolated center, $|u|\ge\delta/(2\pi)$, so $u^{-2}\le C_\delta h(u)$. This bounds the sum over $0<|\gamma-\gamma'|\le1$ by $B\log^2T$. For the remaining occurrences through $4T$, the unit-interval count gives $O(\log T)\sum_{j\ge1}j^{-2}$. The tails beyond $4T$ contribute $O(\log T/T)$ by partial summation; the negative ordinates obey the same bound away from the selected positive window. After allocating the small losses, there are constants $\delta,B>0$ with
\begin{equation}\label{eq-finite-selected-data}
 M\ge(0.6845-\eta/2)n(T),\quad
 |\gamma-\gamma_j|\ge\delta/\log T\quad(\gamma\ne\gamma_j),\quad
 \sum_{\gamma\ne\gamma_j}\frac{m_\gamma}{(\gamma-\gamma_j)^2}\le B\log^2T.
\end{equation}
Write $h=\delta/\log T$ from now on.
Let \(\varphi\) be the convolution of eight copies of
\(4\mathbf1_{[-1/8,1/8]}\). It has integral one, support
\([-1,1]\), and square-integrable derivatives through order three.
Its Fourier transform in the convention used here is
\[
 K(v)=\left(\frac{\sin(v/8)}{v/8}\right)^8,
 \qquad K(0)=1.
\]
For every nonzero real \(v\),
\begin{equation}\label{eq-finite-coord-bump-decay}
 |K(v)|\le\frac{64}{v^2},\qquad
 |vK(v)|\le\frac{512}{v^2}.
\end{equation}
Indeed, \(|K(v)|\le\min\{1,(8/|v|)^8\}\); split at
\(|v|=8\) to obtain both inequalities.

Put \(\ell=\log T\), choose \(N=\lceil A\ell\rceil\), and
let \(L=N/2\). For each selected ordinate define compact functions
\[
 g_j(x)=L^{-1}e^{i\gamma_jx}\varphi(x/L),\qquad
 f_j(x)=\frac1{i\gamma_j}\,g_j'(x).
\]
They are supported on \([-L,L]\), and \(f_j\) has integral zero.
Their Fourier transforms and compact primitives satisfy
\[
 \widehat f_j(\gamma)
    =\frac{\gamma}{\gamma_j}K(L(\gamma-\gamma_j)),
 \qquad C f_j=\frac{g_j}{\gamma_j}.
\]
The second identity follows either from the compact primitive
\(i\int_{-N}^x f_j\) or from division of the Fourier transform by
\(\gamma\).

Use the unitary spectral coordinates
\(f\mapsto(\sqrt{m_\gamma}\widehat f(\gamma))_\gamma\).
Let \(E:\mathbb C^M\to\mathcal H\) place the standard basis
at the selected simple coordinates, and let
\(U:\mathbb C^M\to\mathcal H\) have columns \(f_j\).
Define two matrices, omitting their selected diagonal entries,
\[
 \mathcal K_{\gamma j}=\sqrt{m_\gamma}
       K(L(\gamma-\gamma_j)),\qquad
 \mathcal L_{\gamma j}=\sqrt{m_\gamma}
       (\gamma-\gamma_j)K(L(\gamma-\gamma_j)).
\]
For every row ordinate, the selected ordinates on either side are
\(h\)-separated, and every retained distance is at least \(h\).
Consequently
\[
 \sum_{j:\gamma_j\ne\gamma}(\gamma-\gamma_j)^{-2}
       \le2h^{-2}\sum_{r\ge1}r^{-2}<4h^{-2}.
\]
Apply the weighted Schur test with row weights
\(\sqrt{m_\gamma}\) and column weights one. The row and column
bounds for \(\mathcal K\) are respectively
\(256/(L^2h^2)\) and \(64B\ell^2/L^2\). For
\(\mathcal L\) they are \(2048/(L^3h^2)\) and
\(512B\ell^2/L^3\). Thus
\begin{equation}\label{eq-finite-coord-bump-matrix-bounds}
 \|\mathcal K\|\le\frac{128\sqrt B}{\delta}
                 \frac{\ell^2}{L^2},\qquad
 \|\mathcal L\|\le\frac{1024\sqrt B}{\delta}
                 \frac{\ell^2}{L^3}.
\end{equation}
The Schur test follows directly by applying Cauchy's inequality in
each row with these weights and then summing the column bounds.
In particular its use here includes every complementary multiplicity.

Let \(\Lambda=\operatorname{diag}(1/\gamma_j)\). The exact
Fourier formulas give
\[
 U-E=\mathcal K+\mathcal L\operatorname{diag}(1/\gamma_j),
 \qquad C U-U\Lambda
       =-\mathcal L\operatorname{diag}(1/\gamma_j^2).
\]
Since \(L\ge A\ell/2\), these imply
\begin{align}
 \|U-E\|&\le\frac{512\sqrt B}{\delta A^2}
       +\frac{8192\sqrt B}{\delta\alpha A^3T\ell},
       \label{eq-finite-coord-bump-isometry}\\
 \|CU-U\Lambda\|&\le
       \frac{8192\sqrt B}{\delta\alpha^2A^3T^2\ell}.
       \label{eq-finite-coord-bump-residual}
\end{align}
These estimates do not use a lower bound for a zeta derivative.

Put \(g=1/\beta-1>0\), \(M_0=1/\alpha-1\), and
\(\varepsilon_0=\min\{1/4,g/(12M_0)\}\).
Choose \(A\ge8\) sufficiently large and then \(T\) sufficiently
large that \(\|U-E\|\le\min(\varepsilon_0,\epsilon/2)\).
It follows that
\(\|U^*U-I\|\le3\varepsilon_0\).
For a unit vector \(a\in\mathbb C^M\), write
\(R=CU-U\Lambda\). Taking real parts in the exact identity
for the quadratic form gives
\begin{align*}
 \langle(C-T^{-1})Ua,Ua\rangle
 &\ge\frac gT-
       \|U^*U-I\|\frac{M_0}{T}-\|U\|\|R\|\\
 &\ge\frac{g}{2T}
\end{align*}
for all sufficiently large \(T\), by
\eqref{eq-finite-coord-bump-residual}. Also \(U\) is injective, since it
is within \(1/4\) of the isometry \(E\).

It remains to place this whole positive subspace in the prescribed
finite piecewise-linear space. We include the needed norm estimates.
For every \(f\in H^1(\mathbb R)\) supported on \([-N,N]\),
\(N\ge1\), we have
\begin{equation}\label{eq-finite-coord-sampling-sobolev}
 \|f\|_q\le50N\|f\|_{H^1}.
\end{equation}
Here are explicit constants. The completion estimates in
Lemma~\ref{lem-finite-heat-fd-multiplicity-log}, now at an arbitrary real ordinate
\(v\), give
\[
 \Re\frac{\xi'}{\xi}(2+iv)
 <\frac{13}{5}+\frac12\log(|v|+2)
 <4\log(|v|+3).
\]
Each zero in \([k,k+1)\) contributes at least \(3/5\) to the
positive logarithmic-derivative sum at \(v=k+1/2\). The counted
zeros in this interval therefore number at most
\(10\log(|k|+4)\). On a unit interval,
\(\sup|F|^2\le2\int(|F|^2+|F'|^2)\): choose a point where
\(|F|^2\) is no larger than its integral and integrate \(F'\)
from that point. For \(F=\widehat f\), summing gives
\[
 q(f,f)\le60\int_{\mathbb R}(1+v^2)
                   (|F(v)|^2+|F'(v)|^2)\,dv,
\]
where we used \(\log(|v|+5)\le3(1+v^2)\).
Plancherel identifies the integral as
\[
 2\pi\{\|f\|_2^2+\|f'\|_2^2+
                  \|xf\|_2^2+\|(xf)'\|_2^2\}
 \le6\pi(1+N^2)\|f\|_{H^1}^2.
\]
Thus \(q(f,f)\le720\pi N^2\|f\|_{H^1}^2
<2500N^2\|f\|_{H^1}^2\), proving
\eqref{eq-finite-coord-sampling-sobolev}.

Write \(b=2^{-N}\), and let \(I_b f\) be linear interpolation
on the mesh in \([-N,N]\). The cellwise Poincar\'e inequality gives
\[
 \|(I_bf-f)'\|_2\le b\|f''\|_2,\qquad
 \|I_bf-f\|_2\le b^2\|f''\|_2.
\]
Let \(v_0(x)=(1-|x|)_+\), which belongs to the mesh space and
has integral one. Correct the mean by defining
\[
 J_bf=I_bf-v_0\int_{-N}^{N}I_bf.
\]
For mean-zero \(f\),
\[
 \left|\int I_bf\right|\le\sqrt{2N}\,b^2\|f''\|_2.
\]
Since \(b\sqrt N\le1\) and
\(\|v_0\|_{H^1}=\sqrt{8/3}\), the preceding three estimates imply
\begin{equation}\label{eq-finite-coord-interpolation-h1}
 \|J_bf-f\|_{H^1}\le5b\|f''\|_2.
\end{equation}
The corrected interpolant belongs to \(V_N\).

For our functions, direct differentiation gives
\[
 f_j''(x)=e^{i\gamma_jx}
 \left[-\frac{\gamma_j^2}{L}\varphi(x/L)
       +\frac{3i\gamma_j}{L^2}\varphi'(x/L)
       +\frac3{L^3}\varphi''(x/L)
       +\frac1{i\gamma_jL^4}\varphi'''(x/L)\right].
\]
For large \(T\), \(1\le\gamma_j\le T\) and \(L\ge1\),
so
\[
 \|f_j''\|_2\le C_\varphi T^2/\sqrt L,\qquad
 C_\varphi=\|\varphi\|_2+3\|\varphi'\|_2+
             3\|\varphi''\|_2+\|\varphi'''\|_2\le1458.
\]
For the last bound, each original box has \(L^1\) norm one and
\(L^2\) norm two, and its distributional derivative has total
variation eight. Young's convolution inequality therefore gives
\(\|\varphi^{(r)}\|_2\le2\cdot8^r\) for \(0\le r\le3\).
Let \(U_N\) have columns \(J_bf_j\). Combining
\eqref{eq-finite-coord-sampling-sobolev} and
\eqref{eq-finite-coord-interpolation-h1}, then using
\(M\le C T\log T\), gives
\begin{align*}
 \|U_N-U\|
 &\le\sqrt M\max_j\|J_bf_j-f_j\|_q\\
 &\le C_\eta\,2^{-N}T^{5/2}\log T
 \le C_\eta T^{5/2-A\log2}\log T=o(T^{-1}).
\end{align*}
Here \(A\ge8\) makes the final exponent strictly less than
\(-1\). The form difference is bounded by
\[
 \|U_N^*(C-T^{-1})U_N-U^*(C-T^{-1})U\|
 \le(\|C\|+T^{-1})
       (\|U_N\|+\|U\|)\|U_N-U\|=o(T^{-1}).
\]
Consequently the form \(q(Cf,f)-T^{-1}q(f,f)\) is positive
definite on the \(M\)-dimensional range of \(U_N\) for all large
\(T\). The finite variational principle gives
\(\iota_N(T)\ge M\). The same interpolation estimate is
\(o(T^{-2}/\log T)\), since \(A\ge8\). Thus
\(\|U_N-E\|\le\epsilon\) for large \(T\), and
\[
 \|CU_N-U_N\Lambda\|
 \le\|CU-U\Lambda\|+(\|C\|+\|\Lambda\|)\|U_N-U\|
 \le C/(T^2\log T).
\]
This proves the coordinate and residual assertions. Finally, \(N\le A\log T+1\) and the explicit arithmetic formula
prove the stated prime range and matrix dimension.
\end{proof}
\section{The least detecting heat tests}\label{sec-finite-heat-fd-main}
The exact limits require control of both the finite clusters and all distant zeros. We state the analytic heat input before deriving the finite tests.
\subsection{Analytic heat input and conventions}
The theta integral gives $\log\max_{|z|\le R}|H_t(z)|=O(R\log(R+3))$ uniformly for $t$ in a compact set. Thus $F_a$ has order at most $1/2$ and a genus-zero product. At the endpoint,
\[
 H_0(z)=H_0(0)\prod_{x>0}(1-z^2/x^2)^{m_x},\qquad
 N_H(R)=\sum_{0<x\le R}m_x\ll R\log(R+3).
\]
For $z\notin\mathbb R$ put
\[
 L(z)=H_0'(z)/H_0(z),\quad
 S(z)=\sum_{x\in\mathbb R:H_0(x)=0}\frac{m_x}{|z-x|^2},\quad
 \alpha(a)=\sup_{\substack{H_{-a}(z)=0\\\Re z>0}}|\arg z|.
\]
The analytic heat theorem \citep[Lemmas~7.2--7.3 and Theorem~7.4]{SeriesHeat2026} gives the following three facts in this normalization. There are no imaginary-axis zeros. If $A=aS(z)\le2^{-10}$ and $B=a^2|L(z)|^2S(z)\le2^{-10}$, then
\begin{equation}\label{eq-finite-heat-fd-gauss}
 \left|\frac{H_{-a}(z)}{H_0(z)e^{aL(z)^2}}-1\right|
 \le16e^{16B}\left\{\frac{4B}{\sqrt{1-16A}}
                +\frac{2A}{(1-16A)^{3/2}}\right\}<\frac7{16}.
\end{equation}
For $r=|z|$ and $|\Im z|\ge qr$, $0<q\le1$, its canonical-product estimates are
\begin{equation}\label{eq-finite-heat-fd-cones}
 S(z)\ll q^{-2}\frac{\log(r+3)}{r+1},\qquad
 |L(z)|\ll q^{-1}\log(r+3).
\end{equation}
They imply $\alpha(a)=O(\sqrt a)$ and
\begin{equation}\label{eq-finite-heat-fd-tail}
 \lim_{R\to\infty}\sup_{0<a\le1}
 \sup_{\substack{H_{-a}(z)=0,\ \Re z>0\\|z|\ge R}}
 \frac{|\arg z|}{\sqrt a}=0.
\end{equation}
At a real endpoint zero of multiplicity $m$ the local heat expansion of the same paper \citep[Section~9, (75)]{SeriesHeat2026} is
\begin{equation}\label{eq-finite-heat-fd-localheat}
 z_j(-a)=x+i\sqrt{2a}\,h_{m,j}+O(a).
\end{equation}
For clarity, the lowest weighted Taylor terms under $a=q^2$, $z=x+qu$ are $e^{D_u^2}u^m=(i\sqrt2)^m\He_m(u/(i\sqrt2))$. The Hermite roots are simple, so each local branch follows from the implicit function theorem. In particular simple endpoint zeros have real simple continuations. Compact zero convergence and \eqref{eq-finite-heat-fd-tail} give
\begin{equation}\label{eq-finite-heat-fd-anglelimit}
 \lim_{a\downarrow0}\frac{\alpha(a)}{\sqrt a}
  =\sup_{x>0}\frac{\sqrt2 h_{m_x}}x,
 \qquad h_m=\max_j|h_{m,j}|.
\end{equation}
The supremum is attained when positive: the Jacobi matrix of $\He_m$ gives $h_m\le2\sqrt m$, and $m_x\ll\log(x+3)$ follows from the counted zeros in a unit interval, so the terms tend to zero.
\subsection{From angles to all Toeplitz minors}

We next use the classical skew Schur and dual Jacobi--Trudi identities \citep[Section~3]{vanLeeuwen2006} to keep control of arbitrary indices.
For the alphabet $be^{i\theta},be^{-i\theta}$, the complete homogeneous polynomial of degree $d$ is
\[
 h_d=b^d\frac{\sin((d+1)\theta)}{\sin\theta},
\]
with value $(d+1)b^d$ at $\theta=0$.  The dual Jacobi--Trudi identity
turns a Toeplitz minor of order $r$ in elementary coefficients into
a skew Schur function with diagram width at most $r$.
One direct index formula, for allowed lists $i_\ell\le j_\ell$, is
\[
 \lambda'_p=j_{r+1-p}+p-i_1-r,\qquad
 \mu'_p=i_{r+1-p}+p-i_1-r\quad(1\le p\le r).
\]
Transposing the minor and reversing both lists gives
$s_{\lambda/\mu}$.  These formulas also prove the stated width bound.
A two-variable tableau has zero weight sum when a column has more
than two boxes.  Each two-box column otherwise contributes $b^2$,
and the unpaired interval in each row contributes one of the displayed
$h_d$, with $d\le r$.  The unpaired intervals are independent because
paired boxes below occupy an initial row segment and paired boxes above
occupy a final row segment.  Thus
\begin{equation}\label{eq-finite-heat-fd-sector}
 (r+1)|\theta|<\pi
 \quad\Longrightarrow\quad
 (1+be^{i\theta}w)(1+be^{-i\theta}w)\text{ has }PF_r\text{ coefficients}.
\end{equation}
Coefficient convolution is Toeplitz multiplication, so Cauchy--Binet
preserves this property under products.  For a fixed minor its sum
is finite, since intermediate indices stay between its extreme row
and column indices.  Local uniform limits preserve the inequalities.

The reciprocal parameters of $F_a$ are $z^{-2}$, one for each
right-half-plane zero of $H_{-a}$, counted with multiplicity.  Their
arguments have absolute values at most $2\alpha(a)$.
The genus-zero product and~\eqref{eq-finite-heat-fd-sector} therefore prove
$PF_r$ whenever $2(r+1)\alpha(a)<\pi$.
Every allowed minor is then strictly positive.  Indeed there are
infinitely many linear or conjugate quadratic factors, each with
constant coefficient one and positive first coefficient.  In iterated
Cauchy--Binet, move the rightmost row index to its target one step at
a time, then the next, using a fresh factor for every step.  The
selected factor minor is its positive first coefficient; all stationary
factor minors are one.  This gives a positive term, and all other terms
are nonnegative.  Finitely many factors realize the required path,
so the same positive lower bound survives the infinite limit.
There must be infinitely many factors because otherwise $H_{-a}$
would be a polynomial, whereas its Fourier integral tends to zero on
the real axis and has positive value at zero.

It follows already that $m_*(-a),R_*(-a)\gg a^{-1/2}$.
Equation~\eqref{eq-finite-heat-fd-anglelimit} proves that simplicity of all endpoint
zeros gives $\sqrt a\,m_*(-a)\to\infty$.
Edrei's entire-function theorem \citep[Propositions~A--B, pp.~86--87]{Edrei1953} identifies $PF_\infty$ with all zeros of
$F_a$ being negative real.  The map $w=-z^2$ identifies this with
all-real zeros of $H_{-a}$.  RH and \citet[Theorem~1]{rodgers-tao2020} give
$\Lambda=0$, so $m_*(-a)$ is finite for $a>0$.

\subsection{The orbital constant and isolation of one cluster}

The exact constant requires a whole coalescing cluster to be treated at once.
For a nonzero traceless Hermitian $D$ with sign-symmetric spectrum,
$\phi_D(X)=\int e^{i\operatorname{Tr}(DUXU^*)}\,dU$ is real and takes
a negative value.  On the $m^2$-dimensional Euclidean space of Hermitian
matrices with norm squared $\operatorname{Tr}(X^2)$, Gaussian Fourier
integration gives
\[
 \int e^{-t\|X\|^2/2}\phi_D(X)\,dX
   =(2\pi/t)^{m^2/2}e^{-\|D\|^2/(2t)}.
\]
The right side tends to zero as $t\downarrow0$.  Nonnegativity of
$\phi_D$ everywhere would contradict its being at least $1/2$ on a
fixed ball about zero.  A negative value can be diagonalized, perturbed
to distinct eigenvalues, and translated by a scalar without changing its sign.
This proves $\mathfrak r_m<\infty$.

There is strict positivity on every compact spectral-diameter range
$c<\mathfrak r_m$.  Differentiation under the integral gives
$\Delta\phi_m=-\|D_m\|^2\phi_m$.  At a zero in a nonnegative
neighborhood, the first nonzero homogeneous Taylor term would be
nonnegative and harmonic.  Its average on a sphere is its value at
zero, hence zero, contradicting its nonvanishing.  Such a neighborhood
therefore contains no zero.  Scalar translation puts every spectrum of
diameter at most $c$ in $[0,c]$, a compact set, giving a positive minimum.
The same observation at zero gives $\mathfrak r_m>0$.

For a tuple $a$, let $\Delta(a)=\prod_{i<j}(a_i-a_j)$ be its Vandermonde product. We use the classical Harish--Chandra--Itzykson--Zuber integral
\citep[(11)--(12), pp.~312--313]{Zuber2018}:
\[
 \mathcal I(A,B)=\int_{U(m)}e^{\operatorname{Tr}(AUBU^*)}\,dU
  =\left(\prod_{j=1}^{m-1}j!\right)
       \frac{\det[e^{a_i b_j}]}{\Delta(a)\Delta(b)}.
\]
Repeated eigenvalues are interpreted by analytic continuation.
For $\rho=(m-1,\ldots,0)$ the Weyl alternant gives the exact identity
\begin{equation}\label{eq-finite-heat-fd-weylhciz}
 \frac{s_\mu(e^{\varepsilon a_1},\ldots,e^{\varepsilon a_m})}
      {s_\mu(1^m)}
 =\frac{\mathcal I(\operatorname{diag}(a),
                   \operatorname{diag}(\varepsilon(\mu+\rho)))}
        {\mathcal I(\operatorname{diag}(a),
                   \operatorname{diag}(\varepsilon\rho))}.
\end{equation}
This follows by dividing the two alternants; their remaining Vandermonde
quotient is $s_\mu(1^m)=\Delta(\mu+\rho)/\Delta(\rho)>0$.

Suppose a fixed cluster has parameters
$b_\varepsilon e^{\varepsilon a_j(\varepsilon)}$, with positive
$b_\varepsilon$ and
$a_j(\varepsilon)=i\kappa h_{m,j}+O(\varepsilon)$, and is stable
under conjugation.  For $c<\mathfrak r_m/\kappa$, formula
\eqref{eq-finite-heat-fd-weylhciz} is uniformly positive for every partition of
at most $m$ rows and width $r$ with $\varepsilon r\le c$.
The numerator ranges over a compact set of matrices with eigenvalues
in $[0,c+(m-1)\varepsilon]$ and tends uniformly to the strictly
positive orbital value.  The denominator tends to one.  Conjugation
makes the quotient real.  Partitions of more than $m$ rows have value
zero.  The Littlewood--Richardson expansion \citep[Section~5]{vanLeeuwen2006} of a skew Schur function
is a sum with nonnegative integer coefficients of ordinary Schur
functions whose width is no larger than that of the skew diagram;
it therefore gives $PF_r$ for the whole cluster.

In particular $\mathfrak r_m\ge\pi/h_m$.  Apply
\eqref{eq-finite-heat-fd-sector} to the pairs in $e^{i\varepsilon h_{m,j}}$ and
take partitions with $\varepsilon\mu$ approaching an arbitrary
spectrum of diameter less than $\pi/h_m$.  Formula~\eqref{eq-finite-heat-fd-weylhciz}
shows that every orbital value in this range is nonnegative.
For $m=2$ the same formula is
$\phi_2(X)=\operatorname{sinc}(\lambda_1-\lambda_2)$.
For $m=3$, factoring its exponential Vandermonde gives
\[
 \phi_3(X)=\prod_{i<j}\operatorname{sinc}
              \left(\tfrac{\sqrt3}{2}(\lambda_i-\lambda_j)\right).
\]
The first formula gives $\mathfrak r_2=\pi$.  The second is positive
below diameter $2\pi/\sqrt3$, and negative at the spectrum
$(0,L/2,L)$ for $2\pi/\sqrt3<L<4\pi/\sqrt3$.
Thus $\mathfrak r_3=2\pi/\sqrt3$.

We now justify isolation of the negative cluster from every other zero.
Let its parameters be $\xi_j=b e^{\varepsilon a_j}$, with
$a_j=id_j+O(\varepsilon)$, $\sum a_j=0$, and distinct real $d_j$.
Let $\zeta_1,\ldots,\zeta_p$ be a finite conjugation-stable prefix
with positive limiting values strictly larger than $b^0=\lim b$.
Allow repeated prefix limits, but require pairwise separation at least
$c\varepsilon$ for distinct prefix parameters.  Let the remaining
parameters $\eta_j$ have uniformly bounded $\ell^1$ norm, modulus at
most $c_0<b^0$, and positive endpoint limits.  Their generating product
$C(v)=\prod_j(1-\eta_jv)^{-1}$ then converges locally uniformly on
$|v|<1/c_0$ to the positive endpoint product.

Choose distinct $L_1>\cdots>L_m>0$ at a strictly negative orbital
value of $\operatorname{diag}(d)$ and choose $C_1>L_1$.
Put
\[
 \mu_i=\lfloor L_i/\varepsilon\rfloor,\quad
 n=\lceil C_1/\varepsilon\rceil,\quad
 \lambda=(n^p,\mu_1,\ldots,\mu_m).
\]
Both $\mu_m$ and $n-\mu_1$ exceed a positive multiple of
$1/\varepsilon$.  The cluster character divided by
$b^{|\mu|}s_\mu(1^m)$ tends to the chosen negative orbital value,
by~\eqref{eq-finite-heat-fd-weylhciz}.

Here are the determinant estimates that transfer its sign.
Put $q=p+m$, $\mathcal A=\{\zeta_i,\xi_j\}$ and choose
$c_0<c_1<b^0$.  Partial fractions on $|v|=1/c_1$ give the full
complete symmetric coefficients in the form
\[
 h_k=\sum_{\alpha\in\mathcal A}A_\alpha\alpha^k+g_k,
 \quad |A_\alpha|\le C_2\varepsilon^{-(q-1)},\quad
 |g_k|\le C_2\varepsilon^{-(q-1)}c_1^k.
\]
Indeed the only small denominators are pairwise top-pole differences,
each bounded below by a constant times $\varepsilon$; after removing
the poles the same circle bounds the analytic remainder.
In the $q$ by $q$ Jacobi--Trudi determinant for $s_\lambda$, the
term using all top poles is exactly
\[
 s_\lambda(\mathcal A)\prod_{\alpha\in\mathcal A}C(1/\alpha).
\]
To check this equality, factor the pole matrix as
$[\alpha^{\lambda_i-i}]_{i,\alpha}
\operatorname{diag}(A_\alpha)[\alpha^j]_{\alpha,j}$.
The Vandermonde determinants cancel the internal factors in the residues.
The displayed product is real and has a positive nonzero limit.

Write $P=\prod_i\zeta_i>0$ and $W=P^n b^{|\mu|}>0$.
Every term using at least one remainder column uses distinct top-pole
labels for the other columns, since repeated labels give identical
columns.  Sort the logarithms of their moduli and assign them to the
nonincreasing row exponents.  Replacing any top modulus by $c_1$
loses a fixed factor less than one raised to at least $\mu_m$.
The chosen cluster moduli differ from $b$ by $e^{O(\varepsilon^2)}$,
and all prefix row exponents are $n$; hence the full top weight is
$W e^{O(\varepsilon)}$.
The fixed number of residue factors contributes only a power of
$\varepsilon^{-1}$.  Thus the whole remainder is
$O(W\varepsilon^{-K}q_1^{\mu_m})$, with $q_1<1$.

Expand the Weyl numerator of $s_\lambda(\mathcal A)$ along its
first $p$ rows.  The assignment of every prefix column to these
rows gives exactly
\[
 P^n s_\mu(\xi_1,\ldots,\xi_m)
       \prod_{i,j}(1-\xi_j/\zeta_i)^{-1}.
\]
The prefix block is $P^{n+m}\Delta(\zeta)$; cancellation against
the full Vandermonde proves the formula even with coalescing prefix
parameters.  Its extra product has a positive limit.
Every other assignment exchanges a larger prefix modulus and a
smaller cluster modulus between row lengths differing by at least
$n-\mu_1$.  Sorting again bounds the error by
$O(W\varepsilon^{-K'}q_2^{n-\mu_1})$, $q_2<1$.
Division by the Vandermonde costs only another power of
$\varepsilon^{-1}$.  Both errors are exponentially small in
$1/\varepsilon$, whereas the leading negative term has magnitude
at least a positive constant times $W s_\mu(1^m)$.
Consequently $s_\lambda<0$ for all sufficiently small $\varepsilon$.
Dual Jacobi--Trudi realizes it as a Toeplitz minor of order
$\lambda_1\le n$ in the window $0,\ldots,n+q-1$.
By translating the negative orbital spectrum, its smallest eigenvalue
and the extra gap $C_1-L_1$ can both be chosen arbitrarily small.
Thus the upper limit of $\varepsilon\lambda_1$ is at most the
negative spectral diameter plus an arbitrary positive error.

\begin{proof}[Proof of the Toeplitz limits in Theorem~\ref{thm-finite-heat-detection}]
Put $\varepsilon=\sqrt a$.  Equation~\eqref{eq-finite-heat-fd-localheat} gives
near each endpoint $x$, after removing the positive geometric mean,
\[
 z_j(-a)^{-2}=b_x(a)e^{\varepsilon a_{x,j}},\qquad
 a_{x,j}=-\frac{2i\sqrt2}{x}h_{m_x,j}+O(\varepsilon).
\]
Let $\mathcal L=\min_{m_x\ge2}x\mathfrak r_{m_x}/(2\sqrt2)$.
Since $\mathfrak r_m\ge\pi/h_m$ and $h_{m_x}/x\to0$, these
local constants tend to infinity with $x$.  Every nonempty minimum
is therefore attained among finitely many endpoints.

Fix $c<\mathcal L$.  Choose a large circle so that~\eqref{eq-finite-heat-fd-tail}
makes every exterior parameter angle smaller than
$\pi\varepsilon/(2(c+1))$.  All exterior quadratic factors are
$PF_{\lfloor c/\varepsilon\rfloor}$ for small $\varepsilon$.
There are finitely many interior endpoint clusters, and the uniform
orbital argument gives the same property for each one; a simple
cluster is a positive linear factor.  Cauchy--Binet and the positive
path argument give strict positivity of every allowed minor of that
order.  This proves both lower limits, since $R_*\ge m_*-1$.
It also proves their divergence when $\mathcal L=\infty$.

For a multiple endpoint attaining $\mathcal L$, choose a negative
orbital spectrum within any prescribed positive error of its radius.
All preceding endpoint clusters form the finite prefix in the
isolation argument; Hermite simplicity gives their
$\varepsilon$ separation.  The complementary tail hypotheses hold
uniformly: the theta growth estimate and Jensen's formula give
$N_t(R)\ll R\log(R+3)$ on compact time intervals, and partial
summation makes $\sum_{|z_j(t)|>R}|z_j(t)|^{-2}$ tend uniformly
to zero.  Compact zero convergence handles the finite intervening
annulus and gives the required strict modulus separation.
Cluster isolation now produces negative minors of order $n$ in a
window of size $n+O_x(1)$, with
$\limsup\sqrt a\,n\le\mathcal L$ plus the arbitrary error.
This proves the upper limits and the first line of the theorem.
\end{proof}

\subsection{The exact Jensen degree}

We finish the proof by controlling both the finite endpoint clusters and the remaining zeros of every Jensen polynomial.
For an entire series $F(w)=\sum b_kw^k$ with $b_k\ge0$, its normalized
Jensen approximation obeys
\begin{equation}\label{eq-finite-heat-fd-japprox}
 \sup_{|w|\le R}|J_N(w/N)-F(w)|
 \le\frac{R^2F''(R)}{2N}\le\frac{F(2R)}{2N}.
\end{equation}
For $k\le N$, the coefficient multiplier is
$t_{N,k}=\prod_{j=0}^{k-1}(1-j/N)$ and
$0\le1-t_{N,k}\le k(k-1)/(2N)$.
For $k>N$ the same bound holds with $t_{N,k}=0$.
Sum the coefficient bounds and use $k(k-1)\le2^k$.
This proves~\eqref{eq-finite-heat-fd-japprox}.
Every $F_a$ with $a>0$ has a nonreal zero by the already established
Newman boundary.  Rouch\'e on a small disk around one such zero,
disjoint from the real axis, proves that $j_*(-a)<\infty$.

The finite-degree sector-preservation principle goes back to Obreschkoff;
see \citet[Theorem~3.3, p.~7 of the author manuscript]{Chasse2013}.
We give the short conjugate-pair calculation, including its boundary
case, from Borcea--Br\"and\'en's Theorem~2(b), printed p.~470
\citep{BB2009}.  A real operator on polynomials of degree at most $N$
preserves hyperbolicity whenever its symbol $T[(z+w)^N]$ is nonzero
for $\Im z,\Im w>0$.
For $N\ge2$ and a conjugate parameter pair $be^{\pm i\theta}$, the symbol of
$1+2b\cos\theta D+b^2D^2$ is
\[
 (z+w)^{N-2}\big((z+w)^2+2Nb\cos\theta(z+w)+N(N-1)b^2\big).
\]
The quadratic discriminant is $4Nb^2(1-N\sin^2\theta)$.
Thus $N\sin^2\theta\le1$ and $|\theta|<\pi/2$ make its roots
negative real and its symbol stable.  A positive linear factor
$1+bD$ has stable symbol $(z+w)^{N-1}(z+w+Nb)$.
For $N=1$ the quadratic-factor operator has symbol
$z+w+2b\cos\theta$, so the same conclusion holds directly.
Their successive application to $z^N$ gives
\begin{equation}\label{eq-finite-heat-fd-operatorj}
 F(D)z^N=z^N J_N(1/z).
\end{equation}
Finite products preserve hyperbolicity, and coefficientwise limits of
monic hyperbolic polynomials remain hyperbolic.  The latter assertion
follows directly from Rouch\'e on a disk about any proposed nonreal
limit root.  We have proved that every parameter pair satisfying
$N\sin^2\theta\le1$ guarantees hyperbolicity of the degree-$N$
Jensen polynomial of the full product.

To examine a multiple endpoint, set
\[
 G(a,w)=H_{-a}(i\sqrt w)=\sum_{k\ge0}c_k(a)w^k,
 \qquad
 \mathcal J(a,\epsilon,w)=\sum_{k\ge0}c_k(a)w^k
                  \prod_{j=0}^{k-1}(1-j\epsilon).
\]
This interpolation is jointly entire.  Indeed the theta integral gives,
on $|a|\le A$,
$|G(a,w)|\le\exp(C_A(1+|w|^{3/4}))$.
Splitting the integral at $u=\log(\sqrt{|w|}+3)$ proves the stronger
bound $\exp(C_A(1+\sqrt{|w|})\log(\sqrt{|w|}+3))$.
Cauchy's estimate consequently gives
$|c_k(a)|\le C_A^k k^{-4k/3}$.
On $|\epsilon|\le E$ the multiplier product is at most
$(1+E)^k k!$, so the interpolating series converges normally on
compact sets.  In particular
\begin{equation}\label{eq-finite-heat-fd-jinterp}
 \mathcal J(a,1/N,w)=H_{-a}(0)J_{N,a}(w/N).
\end{equation}

The coefficient of $\epsilon^s$ in this interpolation is a differential
operator $Q_s$ of order at most $2s$, with principal part
\[
 \frac{(-1)^s w^{2s}}{2^s s!}D_w^{2s}.
\]
To verify it, let $e_s(k)$ be the elementary symmetric function of
$0,1,\ldots,k-1$.  Its recursion
$e_s(k+1)-e_s(k)=k e_{s-1}(k)$ shows inductively that it is a
polynomial of degree $2s$ with leading coefficient $1/(2^s s!)$.
Expand it in falling factorials of $k$; these are exactly the
coefficient multipliers of $w^jD_w^j$.
The heat equation becomes
\begin{equation}\label{eq-finite-heat-fd-wheat}
 \partial_aG=\mathcal L G,\qquad
 \mathcal L=-4wD_w^2-2D_w.
\end{equation}
Its $r$th Taylor coefficient is $\mathcal L^rG(0,w)/r!$ and has
principal differential term $(-4w)^rD_w^{2r}/r!$.

Suppose $G(0,w)=A(w-w_0)^m+O((w-w_0)^{m+1})$,
where $w_0=-x^2$ and $A\ne0$.
Substitute $a=\gamma q^2$, $\epsilon=q^2$, $w=w_0+qu$.
A term of bidegree $(r,s)$ in $a,\epsilon$ has differential order
at most $2(r+s)$, so no power of $q$ below $m$ occurs.
At degree $m$, only its principal differential coefficient contributes.
Summing over $r+s=k$ gives
\[
 \sum_{r+s=k}\frac{(-4\gamma w_0)^r}{r!}
                 \frac{(-w_0^2/2)^s}{s!}
       =\frac{(4\gamma x^2-x^4/2)^k}{k!}.
\]
Thus the quotient extends analytically to $q=0$ and
\begin{equation}\label{eq-finite-heat-fd-jlocal}
 \frac{\mathcal J(\gamma q^2,q^2,w_0+qu)}{Aq^m}
   =e^{c_x(\gamma)D_u^2}u^m+O(q),\qquad
 c_x(\gamma)=4\gamma x^2-x^4/2.
\end{equation}
The error is uniform on compact sets of $u,\gamma$ by joint analyticity.
When $m\ge2$ and $\gamma>x^2/8$, the leading polynomial has a
simple nonreal pair, since it is
$(i\sqrt{2c_x(\gamma)})^m
\operatorname{He}_m(u/(i\sqrt{2c_x(\gamma)}))$.
Rouch\'e preserves this pair.  Set $N=\lceil\gamma/a\rceil$,
$q=N^{-1/2}$, and replace $\gamma$ by $aN\to\gamma$ in
\eqref{eq-finite-heat-fd-jlocal}.  Equation~\eqref{eq-finite-heat-fd-jinterp} gives
\begin{equation}\label{eq-finite-heat-fd-jupper}
 \limsup_{a\downarrow0}a j_*(-a)\le x_*^2/8
 \quad\text{when }x_*<\infty.
\end{equation}

The matching lower bound needs more than compact Jensen approximation.
Fix $0<\gamma_0<x_*^2/8$ and choose
$\kappa=1/(4\sqrt{\gamma_0})$.
By~\eqref{eq-finite-heat-fd-tail}, choose $R_0$ so that all heat zeros of modulus
at least $R_0$ have $|\arg z|\le\kappa\sqrt a$ for $0<a\le1$.
Choose $R>R_0^2$ with no endpoint zero on $|w|=R$ and at least one
endpoint zero inside.  For small complex $a$ this contour contains
a fixed number $d$ of zeros of $F_a$.
The integrals
\[
 p_k(a)=\frac1{2\pi i}\int_{|w|=R}
             w^k\frac{\partial_wF_a(w)}{F_a(w)}\,dw
 \quad(1\le k\le d)
\]
are holomorphic and are their power sums.  Newton identities give a
monic polynomial with these zeros.  Divide by its nonzero constant
coefficient to obtain $P_a(0)=1$.
Then $F_a=P_a T_a$, with $P_a$ of degree $d$ and $T_a$ holomorphic
and nonvanishing inside the circle.  This factorization is jointly
holomorphic: inside, use the Cauchy integral of the boundary quotient;
outside, division is already holomorphic.  Both factors have real
coefficients for real $a$.

The finite polynomial $P_a$ has the same lowest weighted jets as $G$.
To see this, locally write $P_a=U(a,w)G(a,w)$, where $U$ is a
nonvanishing holomorphic unit.  At an endpoint $w_0$ of multiplicity
$m$, let $A_0$ be the leading coefficient of $P_0$ there.
For $2r\le m$, the coefficient of $a^r$ in $P_a$ is
\[
 \frac{A_0(-4w_0)^r m!}{r!(m-2r)!}(w-w_0)^{m-2r}
       +O((w-w_0)^{m-2r+1}).
\]
Indeed a term using a positive power $a^j$ from $U$ has vanishing
order at least $m-2r+2j$; the $j=0$ term has exactly the displayed
principal derivative from~\eqref{eq-finite-heat-fd-wheat}.  Variation of its
coefficient or of $U(0,w)$ adds at least one order.

Apply the finite interpolation
$\mathcal J_P(a,\epsilon,w)=\sum_{k=0}^d b_k^{P}(a)w^k
\prod_{j<k}(1-j\epsilon)$ to $P_a$.
The preceding weighted-jet argument proves~\eqref{eq-finite-heat-fd-jlocal}
for $\mathcal J_P$, with $A_0$ replacing $A$, uniformly for
$0\le\gamma\le\gamma_0$.
At a multiple endpoint, $x\ge x_*$ gives
$c_x(\gamma)<0$ uniformly on this compact interval; its limiting
polynomial is a real Hermite polynomial with simple separated roots.
At a simple endpoint the limiting polynomial is $u$.
Uniform Rouch\'e disks about these real roots each contain exactly
one root; real coefficients force that root to be real.  Their
$w$ coordinates remain negative.  The finitely many endpoint
multiplicities sum to $d$, so all roots of the degree-$d$ finite
interpolation have been counted.  Hence there is $N_1>d$ such that
\[
 N\ge N_1,\quad 0\le aN\le\gamma_0
 \quad\Longrightarrow\quad
 J_N(P_a)\text{ has only real negative zeros}.
\]

For the remaining finitely many $N<N_1$, strictness at $a=0$ is
needed.  Factor $P_0(w)=\prod_{i=1}^d(1+\beta_iw)$ with
$\beta_i>0$ and apply $1+\beta_iD$ successively to $z^N$.
The nonzero roots at each stage are negative and simple, with a
possible root at zero.  In fact, for a polynomial whose zero root
has multiplicity $v$ and whose other roots are simple negative
$\xi_1<\cdots<\xi_s$,
\[
 \frac{p'}p(z)=\frac vz+\sum_{j=1}^s\frac1{z-\xi_j}
\]
is strictly decreasing on each real complementary interval.
The equation $p'/p=-1/\beta$ has one simple solution to the left
of the smallest root and between consecutive distinct roots,
including the interval ending at zero when $v>0$.
No solution lies to the right of the largest root.  Old nonzero
roots cease to be roots; zero's multiplicity decreases by one.
This proves the induction and shows that every $J_N(P_0)$ has
only simple negative roots.  Coefficient continuity preserves them
for small real $a$.  Intersect these finitely many neighborhoods.
We have proved head hyperbolicity for every $N\le\gamma_0/a$.

Finally every conjugate parameter pair of $T_a$ has argument
$|\theta|\le2\kappa\sqrt a$ and therefore
\[
 N\sin^2\theta\le4\gamma_0\kappa^2=1/4
 \quad (N\le\gamma_0/a).
\]
Every real tail parameter is positive.  The already proved
finite-degree operator criterion shows that $T_a(D)$ preserves
hyperbolicity in degree at most $N$, first for finite tail products
and then by coefficientwise limits.  Apply it to the hyperbolic
polynomial $P_a(D)z^N$ and use~\eqref{eq-finite-heat-fd-operatorj}.
This gives hyperbolicity of $J_{N,a}$ for every $N\le\gamma_0/a$.
Thus
$\liminf_{a\downarrow0}a j_*(-a)\ge\gamma_0$.
Let $\gamma_0\uparrow x_*^2/8$ and combine with
\eqref{eq-finite-heat-fd-jupper}; for $x_*=\infty$ let $\gamma_0$ grow without
bound. This proves the Jensen assertion of
Theorem~\ref{thm-finite-heat-detection}; its unitary-rank clause is
proved in Section~\ref{sec-finite-heat-fd-unitary}.

\subsection{An explicit small-time certificate}\label{sec-finite-heat-small-time}
\begin{proposition}[Rational bounds at small negative time]\label{prop-finite-heat-small-time}
For every integer $r\ge1$, all allowed Toeplitz minors of orders at most $r$ are strictly positive for
\[
 -2^{-36}(r+1)^{-2}\le t\le0.
\]
For $0<a\le2^{-38}$,
\[
 m_*(-a)\ge\left\lfloor2^{-18}a^{-1/2}\right\rfloor,
 \quad R_*(-a)\ge\left\lfloor2^{-18}a^{-1/2}\right\rfloor-1,
 \quad j_*(-a)>\left\lfloor2^{-36}a^{-1}\right\rfloor.
\]
Here an allowed minor has increasing indices with $i_\ell\le j_\ell$ for every $\ell$; otherwise it vanishes by triangularity.
\end{proposition}
\begin{proof}

We give rational constants for the preceding lower bounds.
A direct ball evaluation of the entire completed function gives
\[
 0<p_0:=F_0'(0)=\frac{\xi''(1/2)}{8\xi(1/2)}<\frac12,
 \qquad
 p_0=0.00577624827885474269723345260758\ldots .
\]
The decimal is accompanied by an outward ball enclosure in the
\href{\workbenchurl}{\emph{Detection constants} certificate}.
The inequality, together with $\cos v\ge1-v^2/2$, proves
$H_0(x)\ge H_0(0)(1-p_0x^2)>0$ for $|x|\le1$.
Writing $x_1$ for the least positive endpoint zero, this gives $x_1>1$ and $\sum_xx^{-2}=p_0<1/2$.

Let $N_\zeta(T)$ count nontrivial zeros with $0<\Im\rho\le T$, including multiplicity. Hasanalizade--Shen--Wong's bound
\citep[Corollary~1.2, (1.5), p.~2]{HSW2021} is
\[
 \left|N_\zeta(T)-\frac{T}{2\pi}\log\frac{T}{2\pi e}\right|
 \le0.1038\log T+0.2573\log\log T+9.3675\quad(T\ge e).
\]
It gives $N_\zeta(e)<10$ and $N_\zeta(T)\le6T\log(T+3)$
for $T\ge e$.  Since $N_H(X)=N_\zeta(X/2)$, one obtains the
convenient bound $N_H(X)\le100X\log(X+3)$ for every $X>0$.
For $X<1$ the count is zero; for $1\le X<2e$ it is less than ten;
for $X\ge2e$ the preceding estimate is stronger.

For $r\ge1/2$, the three ranges in the proof of~\eqref{eq-finite-heat-fd-cones}
give the following respective upper bounds; write $\ell=\log(r+3)$:
\[
\begin{array}{c|cc}
 \text{range}&S&|L|\\ \hline
 x<r/2&400\ell/r&(400/3)\ell\\
 r/2\le x\le2r&800q^{-2}\ell/r&800q^{-1}\ell\\
 x>2r&3200\ell/r&(3200/3)\ell.
\end{array}
\]
For the last row, partial summation gives
$\sum_{x>2r}x^{-2}\le400\ell/r$.
Thus $S\le13200q^{-2}\ell/(r+1)$ and
$|L|\le2000q^{-1}\ell$.
For $r\le1/2$, the product and $p_0<1/2$ give
$S<4$ and $|L|\le4r/3$.
Both cases fit~\eqref{eq-finite-heat-fd-cones} with $C=2^{14}$.
The elementary inequalities
$\ell/(r+1)\le2$ and $\ell^3/(r+1)\le16$ give
$S\le2^{15}q^{-2}$ and $|L|^2S\le2^{46}q^{-4}$.
For the second inequality, use $r+1\ge(r+3)/3$ and the maximum
$\max_{y>0}(\log y)^3/y=27/e^3$ on $y\ge1$.
Taking $q=2^{16}\sqrt a\le1/2$ in~\eqref{eq-finite-heat-fd-gauss} proves
\[
 \alpha(a)\le2^{17}\sqrt a\qquad(0<a\le2^{-34}).
\]
Consequently, for every integer $r\ge1$, all allowed Toeplitz minors
of orders at most $r$ are strictly positive on
\[
 -\frac{2^{-36}}{(r+1)^2}\le t\le0.
\]
For $0<a\le2^{-38}$ this yields
\[
 m_*(-a)\ge\left\lfloor\frac{2^{-18}}{\sqrt a}\right\rfloor,
 \qquad
 R_*(-a)\ge\left\lfloor\frac{2^{-18}}{\sqrt a}\right\rfloor-1.
\]
The Jensen operator criterion gives, on the same time range,
\[
 j_*(-a)>\left\lfloor\frac{2^{-36}}a\right\rfloor.
\]
Indeed $|\theta|\le2\alpha(a)\le2^{18}\sqrt a\le1/2$,
so $N\sin^2\theta\le1$ throughout the displayed degree range.

\end{proof}
\subsection{Computing the Hermite orbital radii}\label{sec-finite-heat-radii}
\begin{proposition}[Computability and size of the orbital constants]\label{prop-finite-heat-computable-radii}
For each integer $m\ge2$, the constant $\mathfrak r_m$ is computable to arbitrary rational accuracy. If $h_m$ is the largest absolute Hermite root, then
\[
 \frac{\pi}{h_m}\le\mathfrak r_m\le\frac{(m-1)\pi}{h_m}\le\pi\sqrt{m-1}.
\]
There is an absolute $\epsilon_0>0$ for which
\[
 \mathfrak r_m\ge\epsilon_0\sqrt m,
 \qquad \limsup_{m\to\infty}\frac{\mathfrak r_m}{\sqrt m}\le\frac\pi2.
\]
The algorithm remains valid when a scalar Wronskian has a tangential first zero.
\end{proposition}
\begin{proof}

The orbital constants can be reduced to finitely many one-variable equations.
Put
\[
 P_m(z)=i^m\operatorname{He}_m(z/i),\qquad
 S_m(x)=\sum_{j=1}^m\frac{e^{ih_{m,j}x}}{P_m'(ih_{m,j})},
 \qquad
 W_{m,k}(x)=\det[S_m^{(p+q)}(x)]_{p,q=0}^k.
\]
Then
\begin{equation}\label{eq-finite-heat-fd-wradius}
 \mathfrak r_m=
 \min_{0\le k\le\lfloor(m-2)/2\rfloor}
        \inf\{x>0:W_{m,k}(x)=0\}.
\end{equation}
Here a first-zero infimum is $+\infty$ when there is no positive zero.
To prove the formula, let $E_m$ be the real solution space of
$P_m(D)f=0$.  Lagrange interpolation gives
$S_m^{(j)}(0)=0$ for $j<m-1$ and $S_m^{(m-1)}(0)=1$.
Thus $u_j=S_m^{(m-1-j)}$, $0\le j\le m-1$, is a canonical basis
at zero: $u_j^{(i)}(0)=0$ for $i<j$ and $u_j^{(j)}(0)=1$.
The space is invariant under translations and reflections.
The confluent HCIZ formula says that $\phi_m$ vanishes at a spectrum
with distinct locations $t_\ell$ and multiplicities $\nu_\ell$ precisely
when the matrix with columns
\[
 \left((ih_{m,j})^r e^{ih_{m,j}t_\ell}/r!\right)_{j=1}^m,
 \qquad 0\le r<\nu_\ell,
\]
is singular.  This is the evaluation map from $E_m$ to the corresponding
Hermite jets.  Singularity is equivalent to a nonzero real solution
having at least $m$ zeros there, counted with multiplicity.
Consequently the critical interval length for the extended Chebyshev
property of $E_m$ is exactly $\mathfrak r_m$: below it all these
orbital values are strictly positive; beyond it a radial path from
zero to a negative value crosses a singular evaluation matrix.
At the endpoint take a convergent sequence of spectra with negative
values and decreasing diameters; its limit is a zero value, since a
negative limiting value could be radially contracted.

Carnicer--Mainar--Pe\~na's critical-length theorem
\citep[Section~3, Proposition~3, p.~6]{Carnicer2023} now applies.
It identifies the critical length of a reflection-invariant space with
the first positive zero among $W(u_j,\ldots,u_{m-1})$,
$j>(m-1)/2$.  Reversing its columns and putting $k=m-1-j$
gives exactly~\eqref{eq-finite-heat-fd-wradius}.
Also $\sin(h_mx)\in E_m$ has $m$ zeros on
$[0,(m-1)\pi/h_m]$, so
\[
 \frac\pi{h_m}\le\mathfrak r_m\le\frac{(m-1)\pi}{h_m}.
\]
For example $S_2=\sin x$ and
$S_3=(1-\cos(\sqrt3x))/3$.  The latter first zero is tangential,
which is why a sign-change search on the scalar functions alone
would be insufficient.

There is a rigorous algorithm for arbitrary rational accuracy in
\eqref{eq-finite-heat-fd-wradius}.  At zero,
\[
 W_{m,k}(x)=c_{m,k}x^{d}(1+O(x)),\quad
 d=(k+1)(m-1-k),\quad
 c_{m,k}=(-1)^{k(k+1)/2}\prod_{j=0}^k\frac{j!}{(m-1-j)!}.
\]
This follows by inserting the leading monomials in the determinant
and evaluating their Vandermonde.  Divide by $c_{m,k}x^d$.
The resulting entire function has value one at zero and computable
Taylor coefficients.  If
$W_{m,k}(x)=\sum_J A_Je^{b_Jx}$ is its Cauchy--Binet expansion,
then $J$ ranges over $(k+1)$-subsets,
\[
 A_J=\frac{\Delta((ih_{m,j})_{j\in J})^2}
             {\prod_{j\in J}P_m'(ih_{m,j})},\qquad
 b_J=\sum_{j\in J}ih_{m,j}.
\]
Writing $B=\sum_J|A_J|$ and $M=(k+1)h_m$, the degree-$N$
Taylor remainder of the normalized function on $|x|\le R$ is at most
\[
 \frac{BM^d}{|c_{m,k}|}
      \frac{(MR)^{N+1}e^{MR}}{(N+d+1)!},
\]
and its derivative is bounded by
$BM^{d+1}e^{MR}/|c_{m,k}|$.
A rational mesh therefore certifies positivity on every rational
$[0,c]$ with $c<\mathfrak r_m$.
Independently enumerate distinct rational spectra and certify a
negative orbital value by HCIZ.  Every rational
$C>\mathfrak r_m$ admits such a spectrum of diameter less than $C$,
by continuity.  Dovetail the two searches until their interval width
is smaller than the requested error.  Both searches terminate, including
when a scalar Wronskian has a tangential first zero.

Novak's uniform nonvanishing theorem supplies the dependence on $m$
\citep[Theorem~1.2, p.~6]{Novak2022}.  It gives an absolute
$\epsilon_0>0$ such that
$\int_{U(m)}\exp(zm\operatorname{Tr}(AUBU^*))\,dU\ne0$
for $|z|\le\epsilon_0$ and spectra of $A,B$ in the unit disk.
For a Hermitian $X$ of diameter $R$, take
$A=2(X-cI)/R$, $B=D_m/h_m$ and $z=iRh_m/(2m)$,
where $c$ is the spectral midpoint.  The integral is exactly $\phi_m(X)$.
It is real, starts at one on the path $uX$, and never vanishes when
$R\le2\epsilon_0m/h_m$.  Therefore
\[
 \frac{2\epsilon_0m}{h_m}\le\mathfrak r_m
                 \le\frac{(m-1)\pi}{h_m}.
\]
The Hermite Jacobi matrix gives
$\sqrt{m-1}\le h_m\le2\sqrt{m-1}$, the lower bound following
from its mean squared eigenvalue.
Its last $k$ coordinates have off-diagonal weights at least
$\sqrt{m-k}$.  The positive sine eigenvector of the unweighted
$k$-vertex path gives
$h_m\ge2\sqrt{m-k}\cos(\pi/(k+1))$.
Taking $k\to\infty$ with $k/m\to0$ proves $h_m/(2\sqrt m)\to1$.
In particular
\[
 \epsilon_0\sqrt m\le\mathfrak r_m\le\pi\sqrt{m-1},\qquad
 \epsilon_0\le\liminf\frac{\mathfrak r_m}{\sqrt m}
 \le\limsup\frac{\mathfrak r_m}{\sqrt m}\le\frac\pi2.
\]
The source theorem gives no numerical value of $\epsilon_0$ used here;
the rational small-time certificate of Proposition~\ref{prop-finite-heat-small-time} is independent of that constant.

\end{proof}
\section{A fixed unitary rank}\label{sec-finite-heat-fd-unitary}

For \(a\ge0\) put
\[
 p(a)=F_a'(0),\qquad E_a(w)=F_a(w/p(a)),\qquad
 \Psi_a(z)=E_a(z-1)=\sum_{k\ge0}a_k(a)z^k.
\]
Thus \(E_a(0)=E_a'(0)=1\) and \(\Psi_a(1)=1\).
For a unitary \(d\) by \(d\) matrix \(U\) with eigenvalues
\(z_1,\ldots,z_d\), define
\[
 \chi_{a,d}(U)=\prod_{\nu=1}^d\Psi_a(z_\nu).
\]
A normalized character here means a continuous central function of
positive type with value one at the identity: for every finite list
\(U_i\), its matrix \([\chi(U_i^{-1}U_j)]_{i,j}\) is positive
semidefinite.

\begin{theorem}[Fixed-rank positivity and the exact first failing rank]
\label{thm-finite-heat-unitary}
For each \(d\ge1\) there is \(\eta_d>0\) such that \(\chi_{a,d}\)
is a normalized character for \(0\le a\le\eta_d\). Its expansion is
\[
 \chi_{a,d}(U)=\sum_{\ell(\lambda)\le d}
   c_{\lambda,d}(a)s_\lambda(U),\qquad
 c_{\lambda,d}(a)=\det[a_{\lambda_i-i+j}(a)]_{i,j=1}^d>0.
\]
Here \(\lambda\) is a partition padded with zeros, \(s_\lambda\)
is its irreducible polynomial character, and \(a_k=0\) for \(k<0\).
The expansion converges absolutely and uniformly, and
\[
 \sum_{\ell(\lambda)\le d}c_{\lambda,d}(a)s_\lambda(1^d)=1.
\]
For each \(a>0\), some finite rank fails positive type. If \(d_*(-a)\)
is the first such rank, then \(d_*(-a)\to\infty\) as \(a\downarrow0\).
Near zero it is exactly the least negative Toeplitz-minor order
of the translated coefficients \((a_k(a))_{k\ge0}\).
With $p_0=p(0)$ and $\beta_x=(p_0x^2)^{-1}$, its exact limit is
\[
 \lim_{a\downarrow0}\sqrt a\,d_*(-a)
 =\mathcal L_U:=\min_{x:m_x\ge2}
              \frac{x(1-\beta_x)\mathfrak r_{m_x}}{2\sqrt2}.
\]
The empty minimum is $+\infty$; otherwise it is positive, finite
and attained.
\end{theorem}

The translation in Theorem~\ref{thm-finite-heat-unitary} is essential:
its first failing rank concerns the coefficients of $\Psi_a$, whereas
the original Toeplitz order concerns those of $F_a$. The factor
$1-\beta_x$ records the change in each endpoint's angular speed.

We prove Theorem~\ref{thm-finite-heat-unitary}, including the converse at a fixed rank.
\begin{proof}[Proof of Theorem~\ref{thm-finite-heat-unitary}]

The genus-zero product takes the form
\[
 E_a(w)=\prod_j(1+\beta_j(a)w),\qquad
 \beta_j(a)=\frac1{p(a)z_j(-a)^2},\qquad
 \sum_j\beta_j(a)=1.
\]
There is one parameter for each right-half-plane heat zero, with
multiplicity. At \(a=0\) these parameters are positive and there
are infinitely many. Their sum is one, so their maximum is
strictly less than one. Choose a fixed \(b<1\) larger than that
maximum. The function \(E_0\) has no zero on \(|w|\le1/b\);
compact convergence gives the same property for small \(a\).
Thus every \(|\beta_j(a)|<b\).

Translation now gives an exact parameter map:
\[
 \Psi_a(z)=E_a(-1)\prod_j(1+\alpha_j(a)z),\qquad
 \alpha_j(a)=\frac{\beta_j(a)}{1-\beta_j(a)}.
\]
The real parameters \(\beta_j\) are positive near zero, their
factors \(1-\beta_j\) are positive, and conjugate parameters
give the positive product \(|1-\beta_j|^2\). Therefore
\(E_a(-1)>0\). The \(\alpha_j\) are summable in absolute value.
For \(\beta=re^{i\theta}\), \(r\le b\), differentiation of the
argument along the circular arc gives
\[
 \left|\arg\frac{\beta}{1-\beta}\right|
 \le\frac{|\theta|}{1-b}.
\]
Indeed the derivative of \(\log(\beta/(1-\beta))\) with respect
to \(\theta\) is \(i/(1-re^{i\theta})\), of modulus at most
\((1-b)^{-1}\). The angle at \(\theta=0\) is zero.
The uniform heat-angle estimate makes these translated angles
tend uniformly to zero. For each fixed \(d\), the pairwise
Schur criterion~\eqref{eq-finite-heat-fd-sector} and Cauchy--Binet now give
\(PF_d\) for \((a_k(a))\) on a small closed interval. The
positive path term proves strict positivity at every allowed
index, since there are still infinitely many factors.

We give the precise character calculation. For any entire
\(\Psi(z)=\sum a_kz^k\), multiply \(\prod_i\Psi(z_i)\) by the
Weyl alternant \(\det[z_i^{d-j}]\). Cauchy--Binet expands the
resulting determinant in alternants with decreasing exponents
\(\lambda_j+d-j\). Division by the original alternant gives
\[
 \prod_i\Psi(z_i)=
 \sum_{\ell(\lambda)\le d}
       \det[a_{\lambda_i-i+j}]_{i,j=1}^d s_\lambda(z_1,\ldots,z_d).
\]
The Weyl interpretation is
\citep[Section~4.2, p.~57]{Faraut2007}; the compact-group
positive-type convention is \citep[Section~4.1, p.~56]{Faraut2007}.
This identity is initially a degree-wise identity of power series.
To justify it uniformly on the unit torus, choose \(R>1\) and
let \(M_R=\max_{|z|=R}|\Psi(z)|\). Cauchy's estimate gives
\[
 \left|\det[a_{\lambda_i-i+j}]\right|
 \le d!M_R^d R^{-|\lambda|}.
\]
The sum of the indices in each determinant term is \(|\lambda|\);
terms with negative indices vanish. The Weyl dimension formula
bounds \(s_\lambda(1^d)\) by a polynomial in \(|\lambda|\), and
there are at most \((n+1)^d\) partitions of \(n\) with at most
\(d\) parts. Hence the series converges absolutely and uniformly.
Its value at coincident eigenvalues follows by continuity.

For the heat coefficients the determinant is an allowed Toeplitz
minor: its row indices are \(i-\lambda_i\), its column indices
are \(j\), and a common integer shift makes them nonnegative.
It is consequently positive. Evaluation at \(U=I\) gives the
displayed sum of probability weights, and a positive mixture
of normalized irreducible characters is of positive type.

We also need the converse at a fixed rank. For an entire real
\(\Psi\) with \(a_0>0\) and \(\Psi(1)=1\), positive type makes
every irreducible coefficient in the preceding expansion
nonnegative, by compact-group orthogonality, equivalently by
\citep[Section~4.1, p.~56]{Faraut2007}. Padding a partition
of length at most \(k\le d\) by zeros multiplies its determinant
by \(a_0^{d-k}\). Thus the specialization \(h_n\mapsto a_n/a_0\)
is nonnegative on every ordinary Schur function of length at most
\(d\).

An allowed minor of order \(k\), with row indices \(i_\ell\)
and column indices \(j_\ell\), becomes the skew Schur value
\(a_0^k s_{\lambda/\mu}\) under this specialization, where
\[
 \lambda_p=j_{k+1-p}+p-i_1-k,\qquad
 \mu_p=i_{k+1-p}+p-i_1-k,\qquad 1\le p\le k.
\]
Transposition and reversal of both lists prove the identity by
ordinary Jacobi--Trudi. The Littlewood--Richardson expansion \citep[Section~5]{vanLeeuwen2006}
of \(s_{\lambda/\mu}\) has nonnegative coefficients and only
partitions contained in \(\lambda\), hence of length at most \(k\).
All these values are nonnegative. Forbidden minors vanish by
upper triangularity. This proves the exact equivalence
\[
 \chi_d\text{ is of positive type on }U(d)
 \quad\Longleftrightarrow\quad (a_k)_{k\ge0}\in PF_d
 \qquad(a_0>0).
\]
It also proves the minimum-order assertion, since \(E_a(-1)>0\)
near zero.

To finish, suppose that all ranks were of positive type for
some \(a>0\). Rank one gives nonnegative Taylor coefficients.
If \(k\) is the first nonzero index, write \(\Psi_a(z)=z^k B(z)\).
The products of \(B\) remain of positive type at every rank,
because they are multiplied by the one-dimensional unitary
character \(\det(U)^{-k}\). Now \(B(0)>0\), so the proved
equivalence makes its coefficient sequence \(PF_\infty\).
Edrei's theorem makes every zero of \(B\), and therefore every
zero of \(\Psi_a\), nonpositive real. But \(H_{-a}\) has a
nonreal zero \(z\) with \(\Re z\ne0\), and
\(1-p(a)z^2\) is a nonreal zero of \(\Psi_a\). This contradiction
proves finiteness of \(d_*(-a)\). Positivity at rank \(d+1\)
restricts to positivity at rank \(d\), since
\(\chi_{a,d+1}(U\oplus1)=\chi_{a,d}(U)\). The intervals already
proved for every fixed \(d\) then give its divergence.

It remains to identify the scaled limit. The theta integral makes
$p(a)$ real analytic near zero, with $p(a)=p_0+O(a)$ and $p_0>0$.
At zero the genus-zero product gives
$\sum_{x>0}m_x\beta_x=1$, so $0<\beta_x<1$ for every $x$.
Put $\varepsilon=\sqrt a$. The local Hermite expansion at an
endpoint $x$ of multiplicity $m$ gives
\[
 z_j(-a)=x+i\sqrt2\,\varepsilon h_{m,j}+O(\varepsilon^2),
 \qquad
 \beta_j(a)=\beta_x
       \exp\left(-\frac{2i\sqrt2}{x}\varepsilon h_{m,j}
                         +O(\varepsilon^2)\right).
\]
The logarithmic derivative of the map $\beta\mapsto\beta/(1-\beta)$
is $1/(\beta(1-\beta))$. Therefore, after removing the positive
geometric mean $\alpha_x(a)$ of this conjugation-stable cluster,
\[
 \alpha_j(a)=\alpha_x(a)\exp\left(
       -\frac{2i\sqrt2}{x(1-\beta_x)}
          \varepsilon h_{m,j}+O(\varepsilon^2)\right),
 \qquad
 \alpha_x(0)=\frac1{p_0x^2-1}.
\]
Thus its scaled Hermite diagonal is
$2\sqrt2 D_m/[x(1-\beta_x)]$, up to sign, and its orbital
threshold is exactly the summand defining $\mathcal L_U$.
The remainder after division by $\varepsilon$ is $O(\varepsilon)$,
as required by the uniform cluster estimate of
Section~\ref{sec-finite-heat-fd-main}.

We verify the global hypotheses of that estimate and of the cluster
isolation argument. The endpoint values
$\alpha_x(0)=(p_0x^2-1)^{-1}$ decrease strictly with $x$.
Consequently all earlier endpoint clusters form a finite prefix with
larger limiting moduli. The nonzero derivative of the parameter map
preserves separation of order $\varepsilon$ within each multiple
prefix cluster, while distinct endpoint centers remain separated.
Every prefix is conjugation stable and its product is positive.
The uniform growth bound for $H_{-a}$, Jensen's formula and a lower
bound for $H_{-a}(0)$ give a zero count $O(R\log(R+3))$ uniformly
for small $a$. Since $p(a)$ stays bounded below and $|\beta_j|<b<1$,
\[
 |\alpha_j(a)|\le\frac{C}{|z_j(-a)|^2},\qquad
 \sum_{|z_j(-a)|>R}|\alpha_j(a)|
                  =O\left(\frac{\log(R+3)}R\right).
\]
This proves the uniform summable tail and its locally uniform
product convergence. Moreover
\[
 |\arg\alpha_j(a)|\le\frac{2|\arg z_j(-a)|}{1-b},
\]
so the angular tail in~\eqref{eq-finite-heat-fd-tail}
remains uniformly negligible after division by $\varepsilon$.

For any finite $c<\mathcal L_U$, choose a large zero-free endpoint
circle so that every exterior pair has angle less than
$\pi\varepsilon/[2(c+1)]$ for small $a$. Such pairs are
$PF_{\lfloor c/\varepsilon\rfloor}$ by the quadratic criterion.
There are finitely many interior clusters; the uniform orbital
estimate makes each $PF_{\lfloor c/\varepsilon\rfloor}$ because
$c$ lies below its transformed threshold. Multiplication and the
uniform product limit preserve these inequalities. The positive
path through infinitely many factors makes every allowed minor
strictly positive. Hence
$\liminf\sqrt a\,d_*(-a)\ge\mathcal L_U$, also for an empty
minimum.

For a multiple endpoint $x$, take a negative orbital value of the
transformed diagonal with diameter within $\delta>0$ of its
threshold. The finite prefix just verified and the uniformly
summable smaller tail satisfy every hypothesis of the isolation
argument in Section~\ref{sec-finite-heat-fd-main}. It gives a
negative minor of order $n$ with
\[
 \limsup_{a\downarrow0}\sqrt a\,n
 \le\frac{x(1-\beta_x)\mathfrak r_{m_x}}{2\sqrt2}+2\delta.
\]
The positive constant $E_a(-1)$ multiplies a minor of order $n$ by
$E_a(-1)^n$ and does not change its sign. The proved character
criterion therefore gives the same upper bound for $d_*(-a)$.
Finally $h_{m_x}/x\to0$ for escaping endpoints,
$\mathfrak r_m\ge\pi/h_m$, and $\beta_x\to0$.
Thus the transformed thresholds tend to infinity along escaping
multiple endpoints; a nonempty minimum is positive, finite and
attained. Choose a minimizing endpoint and let $\delta\downarrow0$.
This proves the exact limit and completes the unitary clause of
Theorem~\ref{thm-finite-heat-detection}.
\end{proof}

The formulas specify the full relation with the earlier Toeplitz
test: reciprocal endpoint parameters first undergo
\(z^{-2}\mapsto z^{-2}/p(a)\), and then
\(\beta\mapsto\beta/(1-\beta)\). The character determinant uses
the coefficients after both operations. All claims about the
untranslated detecting order use \(F_a\), as in
Theorem~\ref{thm-finite-heat-detection}.
\begin{corollary}[Comparison of detecting sizes]
\label{cor-finite-heat-detection-ratios}
Suppose a multiple endpoint exists, and put
$\mathcal L_F=\min_{m_x\ge2}x\mathfrak r_{m_x}/(2\sqrt2)$.
Then
\[
 \frac{j_*(-a)}{m_*(-a)^2},\quad
 \frac{j_*(-a)}{R_*(-a)^2}
       \longrightarrow\frac{x_*^2}{8\mathcal L_F^2},
 \qquad
 \frac{j_*(-a)}{d_*(-a)^2}
       \longrightarrow\frac{x_*^2}{8\mathcal L_U^2}.
\]
If all multiple endpoints have one common multiplicity $m\ge2$,
these specialize to
\[
 m_*(-a),\ R_*(-a)\sim\mathfrak r_m\sqrt{j_*(-a)},\qquad
 d_*(-a)\sim(1-\beta_{x_*})\mathfrak r_m\sqrt{j_*(-a)}.
\]
\end{corollary}
\begin{proof}
Multiply each numerator and denominator by $a$ and use the positive
finite limits in Theorem~\ref{thm-finite-heat-detection}. In the
common-multiplicity case, both minima occur at $x_*$ because $x$
and $x-1/(p_0x)$ are strictly increasing for positive $x$.
\end{proof}
With varying multiplicities the orbital minimizers need not be
identified with $x_*$. When every endpoint is simple, the divergent
scaled limits alone give no assertion about these ratios.

\subsection{High finite positivity with a fixed nonreal angle}
The sector argument is a sufficient condition for finite positivity. The following example, based on Schoenberg's finite sharp family as recorded by \citet[Theorem~5.7 and (5.9), p.~161]{AGT2018}, explains why an upper detecting bound needs the actual heat deformation.
\begin{proposition}\label{prop-finite-no-angle-converse}
For each integer $n\ge1$, put
\[
 \vartheta=\frac{\pi}{3n},\qquad
 g_n(z)=\prod_{j=0}^n(1+e^{i\vartheta(n-2j)}z),\qquad
 F_n(z)=g_n(z)\cosh\sqrt z.
\]
Then $F_n$ is real entire of order $1/2$, has $F_n(0)=1$ and strictly positive Taylor coefficients, and every allowed Toeplitz minor of order at most $2n$ is strictly positive. Its maximal zero-angle deviation from the negative real ray is exactly $\pi/3$. Its first negative-minor order is finite and exceeds $2n$. Positive rescaling can additionally impose $F_n'(0)=1$ without changing these conclusions. The functions $U\mapsto\det(F_n(U)/F_n(1))$ are normalized characters on every $U(d)$ with $d\le2n$, with strictly positive polynomial-irreducible coefficients; each fails positive type at some larger rank.
\end{proposition}
\begin{proof}
For $m=n+1$, consider the centered alphabet
$x_j=e^{i\vartheta(m+1-2j)}$, $1\le j\le m$. Evaluating both Weyl alternants as geometric Vandermonde determinants gives
\[
 s_\lambda(x_1,\ldots,x_m)=
 \prod_{1\le i<j\le m}
 \frac{\sin(\vartheta(\lambda_i-\lambda_j+j-i))}
      {\sin(\vartheta(j-i))}.
\]
The phases cancel because the alphabet is centered. If $\lambda$ has at most $m$ rows and width at most $2n$, every numerator argument belongs to $(0,\pi]$, since
$1\le\lambda_i-\lambda_j+j-i\le2n+m-1=3n$.
Every denominator is positive. Partitions with more than $m$ rows have value zero. The nonnegative Littlewood--Richardson expansion therefore makes every skew Schur value of width at most $2n$ nonnegative. By the minor/width correspondence proved above, $g_n$ has $PF_{2n}$ coefficients. Its alphabet is conjugation invariant; its extreme phases are $\pm\pi/3$.

The genus-zero product
\[
 Q(z)=\cosh\sqrt z
   =\prod_{j\ge1}\left(1+\frac{4z}{\pi^2(2j-1)^2}\right)
\]
has strictly positive allowed Toeplitz minors by the positive-path argument already proved. Its coefficients are $1/(2k)!$. The product $F_n=Qg_n$ has $PF_{2n}$ coefficients by Cauchy--Binet. In the minor with row set $I$ and column set $J$, the intermediate set $J$ contributes
$\det T_Q[I,J]\det T_{g_n}[J,J]>0$, because the second factor is triangular with diagonal one. The other contributions are nonnegative, so the target minor is strictly positive. Coefficients are positive since $g_n(0)=1$.

The polynomial factor does not change order $1/2$, and the nonreal zeros $-e^{\pm i\pi/3}$ persist. All the other zeros have smaller angular deviation. Edrei's theorem excludes $PF_\infty$, hence some finite minor is negative. Substitution $z\mapsto z/F_n'(0)$ multiplies each minor by a positive power, and preserves angles. The character assertions follow from the coefficient criterion proved in Theorem~\ref{thm-finite-heat-unitary}, applied directly to $F_n(z)/F_n(1)$; this normalization is separate from the derivative normalization.
\end{proof}

There is also a short reason not to infer the failure of $PF_r$ for a product from the failure of its quadratic factors. Set
\[
 q(z)=1+\tfrac9{10}z+z^2,\qquad
 q(z)^2=1+\tfrac95z+\tfrac{281}{100}z^2+\tfrac95z^3+z^4.
\]
The central order-two minor of $q$ is $-19/100$. The three adjacent log-concavity differences of $q^2$ are $43/100$, $46561/10000$, and $43/100$, all positive. Its successive coefficient ratios therefore decrease. Multiplying the ratio inequalities gives
$a_{h+d}a_{h+e}\ge a_ha_{h+d+e}$ for all $d,e>0$; consecutive support handles the zero coefficients at either end. These are all the order-two Toeplitz inequalities, so $q^2$ is $PF_2$. Thus the product inference immediately following (5.11)--(5.12) in \citet[p.~162]{AGT2018} is false. Their valid single-quadratic criterion and the sufficient sector theorem, both proved in the form needed here, are unaffected.

\section{The trace determinants on a fixed contour}\label{sec-finite-heat-local}
This section proves the local partition formula and makes its finite-precision requirements explicit. All notation is as in Theorem~\ref{thm-finite-heat-partition}. By compactness of the boundary, $H(t,z)$ remains nonzero there for all sufficiently small complex $t$. The argument principle fixes the enclosed degree $M$, and proves that every $S_j$ is holomorphic in $t$.

\subsection{Hermite splitting and the leading coefficient}
At a zero $c$ of multiplicity $m$, write $H(0,c+y)=a_my^m+O(y^{m+1})$, where $a_m\ne0$. The heat equation recursively determines every time derivative by $\partial_t^nH=(-1)^n\partial_z^{2n}H$. Consequently, on putting $t=u^2/2$ and $z=c+uy$,
\[
 \frac{H(u^2/2,c+uy)}{a_mu^m}
 =\sum_{\ell=0}^{\lfloor m/2\rfloor}
 \frac{(-1)^\ell m!}{2^\ell\ell!(m-2\ell)!}y^{m-2\ell}+O(u)
 =\He_m(y)+O(u).
\]
The series is convergent locally uniformly in $y$. To see the divisibility, the coefficient of $u^{2n+j}$ comes from $\partial_z^{2n+j}H(0,c)$ and vanishes for $2n+j<m$; joint holomorphy supplies convergence. The monic probabilists' Hermite polynomial $\He_m$ has $m$ distinct real roots $h_{m,j}$. Its three-term recurrence is the characteristic-polynomial recurrence of the symmetric tridiagonal matrix with off-diagonals $\sqrt1,\ldots,\sqrt{m-1}$. That matrix has simple eigenvalues: an eigenvector is determined by its first coordinate through the tridiagonal equations, and a zero first coordinate forces all coordinates to vanish. The implicit function theorem now gives all the branches
\[
 z_{ij}(t)=c_i+\sqrt{2t}\,h_{m_i,j}+O(t).
\]
For small positive $t$ they are real, by conjugation and uniqueness.

For $0\le a\le m$ define
\[
 C(m,0)=1,\qquad
 C(m,a)=m^a\prod_{\ell=1}^{a-1}(m-\ell)^{a-\ell}\quad(a\ge1).
\]
\begin{proposition}[The exact leading coefficient]\label{prop-finite-heat-leading-coefficient}
With $v=v_k$ from Theorem~\ref{thm-finite-heat-partition}, the coefficient $c_k=[t^v]D_k(t)$ is
\[
 c_k=2^v\!\sum_{\substack{0\le a_i\le m_i,\ \sum_i a_i=k\\
                  \sum_i\binom{a_i}{2}=v}}
       \prod_i C(m_i,a_i)\prod_{i<j}(c_j-c_i)^{2a_i a_j}>0.
\]
\end{proposition}
\begin{proof}
For the $M$ enclosed roots $z_1,\ldots,z_M$, repeated with multiplicity, let $V_{u,j}=z_j^u$ for $0\le u<k$. Then the moment matrix is $VV^{\mathsf T}$. Cauchy--Binet gives
\[
 D_k=\sum_{|I|=k}\prod_{\substack{p<q\\p,q\in I}}(z_q-z_p)^2,
\]
the classical subdiscriminant identity; see \citet[Proposition~1]{roy}. A selection containing $a_i$ roots from the $i$th center has order $e(a)=\sum_i\binom{a_i}{2}$. Each internal squared difference contributes one power of $t$; cross-center differences have nonzero limits. The successive costs at center $i$ are $0,1,\ldots,m_i-1$. Choosing the $k$ least costs respects each center's preceding costs, so the minimum of $e(a)$ is $v_k$. Every term attaining the minimum has a positive leading coefficient. This proves the order formula without any cancellation.

It remains to evaluate the sum of the internal squared Vandermonde factors on $a$ Hermite roots. Let $J_m$ be the tridiagonal matrix just described. Cramer's rule at its last vertex gives the resolvent entry $\He_{m-1}(z)/\He_m(z)$. Differentiating the Hermite recurrence, or its displayed coefficients, gives $\He_m'=m\He_{m-1}$. The spectral measure at that vertex therefore puts mass $1/m$ at each root. Reverse the vertices. The monic orthogonal-polynomial recurrence now has coefficients $m-1,m-2,\ldots,1$. The squared norm of its degree-$j$ monic polynomial is $\prod_{\ell=1}^j(m-\ell)$: apply that polynomial in $J_m$ to the first basis vector, obtaining the product of the first $j$ off-diagonal entries times the $(j+1)$st basis vector. Changing from monomials to these monic polynomials has determinant one. Thus the degree-$a$ moment determinant for the counting measure is
\[
 m^a\prod_{j=0}^{a-1}\prod_{\ell=1}^j(m-\ell)=C(m,a).
\]
Substitution into Cauchy--Binet proves the coefficient formula. Finally, the multiplicity of the integer $h$ among the costs is exactly the number of centers with $m_i\ge h+1$, proving the reconstruction assertion.
\end{proof}

At zero time the moment form is $\sum_i m_iP(c_i)Q(c_i)$, of rank $r$. In particular
\[
 D_r(0)=\prod_i m_i\prod_{i<j}(c_j-c_i)^2>0,
 \qquad D_k(0)=0\quad(k>r).
\]
\begin{proposition}[The first negative local minor]\label{prop-finite-heat-first-negative}
Set $Q(z)=\prod_i(z-c_i)$. For $r<M$,
\[
 D_{r+1}'(0)=2D_r(0)\sum_i m_i(m_i-1)Q'(c_i)^2>0.
\]
Hence $D_{r+1}(-a)<0$ for all sufficiently small $a>0$.
\end{proposition}
\begin{proof}
Replace the degree-$r$ monomial in the moment basis by the monic polynomial $Q$. This basis change has determinant one. Its last row and column vanish at $t=0$, so differentiating the determinant leaves $D_r(0)$ times the derivative of the moment of $Q^2$. For a polynomial $P$, differentiate its contour moment, use $H_t=-H_{zz}$, and integrate by parts on the closed contour to obtain
\[
 \left.\frac d{dt}\sum_zP(z)\right|_{t=0}
 =\sum_i\operatorname*{Res}_{z=c_i}
      P'(z)\frac{H_{zz}(0,z)}{H(0,z)}.
\]
Writing $H(0,z)=(z-c_i)^{m_i}g_i(z)$, the double-pole coefficient is $m_i(m_i-1)$ and the simple-pole coefficient is $2m_i g_i'(c_i)/g_i(c_i)$. For $P=Q^2$, $P'(c_i)=0$ and $P''(c_i)=2Q'(c_i)^2$. The residue is therefore the summand asserted. At least one $m_i$ exceeds one.
\end{proof}

\subsection{Two partitions worked out}
Here $D=d/dz$. For $P(z)=z^3(z-1)$, its heat evolution is
\[
 e^{-tD^2}P=z^4-z^3-12tz^2+6tz+12t^2.
\]
Newton's identities give
\[
 D_1=4,\quad D_2=3+96t,\quad
 D_3=36t+864t^2+9216t^3,
\]
and the leading term of $D_4$ is $864t^3$. The costs are $0,0,1,2$, giving orders $(0,0,1,3)$. For $P(z)=z^2(z-1)^2$, the costs are $0,0,1,1$, giving orders $(0,0,1,2)$; its leading coefficients for $D_1,D_2,D_3,D_4$ are respectively $4,4,32,64$. The exact program \emph{Heat-minor identities}, available through the \href{\workbenchurl}{workbench}, reproduces all 66 multiplicity partitions and 416 principal minors through degree eight, and separately prints these two determinant lists. The program compares coefficients as well as orders and leading terms; the proof of the general formula is Proposition~\ref{prop-finite-heat-leading-coefficient}.

The closeness of different centers affects the signal. For $P(z)=z^2-\delta^2$,
\[
 D_2(t)=4\delta^2+8t,
\]
so a simple endpoint pair gives a negative minor at times $t<-\delta^2/2$. For $P(z)=z^2(z-\delta)$,
\[
 D_3(t)=8t(\delta^4+18\delta^2t+108t^2).
\]
Its detecting derivative is $8\delta^4$, tending to zero with the distance to the other center. These exact models explain why a negative observation at a prescribed nonzero time needs endpoint control before it can certify multiplicity at time zero.

\subsection{Explicit contour and coefficient errors}
Choose a complex time radius $R>0$ on which the boundary is zero-free. Let $\ell$ be the boundary length and put
\[
 Z=\max(1,\max_{z\in\partial U}|z|),\quad
 A=\frac{\ell}{2\pi}\max_{\substack{|t|\le R\\z\in\partial U}}
       \left|\frac{H_z(t,z)}{H(t,z)}\right|,
 \qquad B_k=k^{k/2}A^kZ^{k(k-1)}.
\]
These are finite numbers for this contour. The boundary integral gives $|S_j(t)|\le AZ^j$. Divide row $u$ and column $v$ of the moment matrix by $Z^u$ and $Z^v$ and apply Hadamard's determinant inequality. Thus
\begin{equation}\label{eq-finite-heat-det-bound}
 |D_k(t)|\le B_k\qquad(|t|\le R).
\end{equation}
For $r>1$ put $\delta=\min_{i<j}|c_i-c_j|>0$; for $r=1$ put $\delta=1$. Proposition~\ref{prop-finite-heat-leading-coefficient} immediately gives
\begin{equation}\label{eq-finite-heat-lead-lower}
 c_k\ge 2^{v_k}\delta^{k(k-1)-2v_k}.
\end{equation}
Indeed, every factor $C(m_i,a_i)$ is a positive integer, at least one minimizing selection exists, and the cross-center exponent is $k(k-1)-2v_k$.

\begin{proposition}[A coefficient certificate]\label{prop-finite-heat-coefficient-certificate}
For $0<\varrho<R$, take $N$ equally spaced points $t_l=\varrho e^{2\pi il/N}$. Let $\widetilde D_l$ approximate $D_k(t_l)$ with absolute error at most $\varepsilon$. For $0\le j<N$ define
\[
 \widetilde d_j=\frac1{N\varrho^j}\sum_{l=0}^{N-1}
           \widetilde D_l e^{-2\pi ilj/N}.
\]
Then
\[
 |\widetilde d_j-[t^j]D_k(t)|
 \le \varepsilon\varrho^{-j}
   +B_kR^{-j}\frac{(\varrho/R)^N}{1-(\varrho/R)^N}.
\]
Furthermore, for $|t|\le R/2$,
\[
 |D_k(t)-c_kt^{v_k}|
 \le 2B_k|t|^{v_k+1}/R^{v_k+1}.
\]
\end{proposition}
\begin{proof}
Write $D_k(t)=\sum_{n\ge0}d_nt^n$. Cauchy's estimate from \eqref{eq-finite-heat-det-bound} is $|d_n|\le B_kR^{-n}$. The discrete Fourier sum of exact samples equals $d_j+\sum_{h\ge1}d_{j+hN}\varrho^{hN}$, since $j<N$. Summing the geometric majorant proves the aliasing bound, and averaging the sample errors proves the first term. The lower Taylor coefficients vanish through degree $v_k-1$ by Theorem~\ref{thm-finite-heat-partition}. Summing the coefficient bounds above degree $v_k$ proves the remainder estimate.
\end{proof}

For example, a lower bound $c\le c_k$ and the last estimate certify the sign of $D_k(-a)$ for
\[
 0<a<\min\{R/2,\ cR^{v_k+1}/(2B_k)\}.
\]
Exact recovery of an order from approximate coefficients uses the uniform lower bound on its first nonzero coefficient in \eqref{eq-finite-heat-lead-lower}, scanning $0\le j\le\binom{k}{2}$ with an error below one third of the minimum of those lower bounds. Coefficients preceding the first nonzero coefficient have absolute value at most that error; the first nonzero one has absolute value at least twice that error.

There is also a direct route to the time disk. Let $\eta=\min_{\partial U}|H(0,z)|>0$ and let $V$ bound $|H_t|$ on $|t|\le R$, $z\in\partial U$. The estimate $RV<\eta$ proves boundary nonvanishing by integrating in $t$. A bound for $H_z$ then bounds $A$ above. This identifies the precise analytic estimates required as the contour grows.
\section{Transporting a finite trace certificate to detection growth}
\label{sec-finite-heat-trace-detection}

This section converts the finite trace defect into a lower bound for
the global detection thresholds.  Use $D_m$, $\phi_m$ and $\mathfrak r_m$ from Section~\ref{sec-finite-heat-setup}; for a real diagonal matrix $X$, write $R(X)$ for its spectral diameter. The Hermite recurrence gives $\Tr D_m=0$ and $\Tr D_m^2=m(m-1)$.

\begin{proposition}[An orbital radius bound]
\label{prop-finite-heat-orbital-unimodal-bound}
For every $m\ge2$,
\begin{equation}
 \mathfrak r_m^2\ge\frac{4\pi^2(m+1)}{3m^2},
 \qquad (m-1)\mathfrak r_m^2\ge\pi^2.
 \label{eq-finite-heat-orbital-unimodal-radius}
\end{equation}
The constant $\pi^2$ in the second inequality is attained for $m=2$.
\end{proposition}

\begin{proof}
We first prove the elementary inequality
\begin{equation}
 \frac{\sin u}{u}\ge\frac12-\frac{u^2}{2\pi^2}
 \quad (u\in\mathbb R),
 \label{eq-finite-heat-sinc-parabola}
\end{equation}
with the continuous value at zero.  The difference $g(u)$ between the
two sides is even.  On $[0,\pi]$, write
$h(u)=\sin u-u\cos u-u^3/\pi^2$.  Then
$g'(u)=-h(u)/u^2$ and
$h'(u)=u^2(\sin u/u-3/\pi^2)$.  The function $\sin u/u$ decreases
strictly from one to zero on this interval, since the derivative of
$u\cos u-\sin u$ is $-u\sin u$.  Thus $h$ first increases and then
decreases.  Its values at both endpoints are zero, so $h\ge0$.
Consequently $g$ decreases to $g(\pi)=0$.  On $[\pi,3\pi/2]$,
\[
 g''(u)=\left(-\frac1u+\frac2{u^3}\right)\sin u
              -\frac{2\cos u}{u^2}+\frac1{\pi^2}>0,
\]
and $g'(\pi)=0$.  Finally, for $u\ge3\pi/2$,
$g'(u)\ge u/\pi^2-1/u-1/u^2>0$.  The last inequality follows because
$u^3/\pi^2-u-1$ increases there and its initial value is
$15\pi/8-1>0$.  This proves \eqref{eq-finite-heat-sinc-parabola}.

Let $Y$ have an even probability density $p$ which is nonincreasing on
the positive half-line.  The Stieltjes measure
$\nu(da)=-2a\,dp(a)$ represents this law as a mixture of uniform laws on
$[-a,a]$; explicitly,
\[
 p(y)=\int_{a\ge |y|}\frac{\nu(da)}{2a},\qquad
 \int\nu(da)=1,
 \qquad
 \mathbb E Y^2=\frac13\int a^2\nu(da).
\]
These identities follow by Stieltjes integration by parts, first for
step functions and then by monotone approximation.  An atom at zero
can be included as a uniform law with $a=0$.  Integrating
\eqref{eq-finite-heat-sinc-parabola} therefore gives
\begin{equation}
 \mathbb E\cos Y\ge\frac12-\frac{3\mathbb E Y^2}{2\pi^2}.
 \label{eq-finite-heat-unimodal-cosine-bound}
\end{equation}

We apply this to $Y=\Tr(D_mUXU^*)$.  We give the exact
map that makes its density unimodal.  For distinct entries
$x_1<\cdots<x_m$ of $X$, let $y^{(k)}_1\le\cdots\le y^{(k)}_k$ be the
eigenvalues of the upper left $k\times k$ corner of $UXU^*$.
Olshanski's corner-measure formula and its iterated form
\citep[Proposition 3.1 and Corollary 3.2, pp.~6--7]{olshanski2013}
send Haar measure to uniform Lebesgue measure on the convex
Gelfand--Tsetlin polytope
\[
 \{(y^{(1)},\ldots,y^{(m-1)}):
             y^{(1)}\prec\cdots\prec y^{(m-1)}\prec x\}.
\]
Here $\prec$ means interlacing.  If $s_k=\sum_jy^{(k)}_j$, $s_0=0$,
and $s_m=\Tr X$, the $k$th diagonal entry of $UXU^*$ is
$s_k-s_{k-1}$.  Thus the map to $Y$ is precisely the linear functional
\[
 (y^{(1)},\ldots,y^{(m-1)})
       \longmapsto\sum_{k=1}^m h_{m,k}(s_k-s_{k-1}).
\]
For $m=2$ its density is uniform on an interval.  For $m>2$, the
Brunn--Minkowski inequality \citep[Eq.~(2), p.~355]{Gardner2002} applied to parallel sections of this
convex polytope says that a positive power of the density is concave
on its support.  Conjugating $D_m$ by the permutation that reverses its
eigenvalues sends $Y$ to $-Y$ without changing its law.  The density is
therefore even, and concavity makes it nonincreasing on the positive
half-line.  Repeated entries of $X$ follow by approximation from
distinct entries: the orbital integrals and their second moments are
continuous in $X$.  Scalar $X$ gives $Y=0$ directly.

For completeness, its variance can be computed without an orbital
integration formula.  The squared absolute entries of one Haar row
are uniform on the probability simplex.  Their second moments are
$2/[m(m+1)]$ on the diagonal and $1/[m(m+1)]$ off the diagonal, as
follows by dividing independent exponential variables by their sum.
Hence, with $A=UXU^*$ and
$V_X=\Tr X^2-(\Tr X)^2/m$,
\[
 \operatorname{Var}(A_{11})=\frac{V_X}{m(m+1)},\qquad
 \operatorname{Cov}(A_{11},A_{22})
       =-\frac{V_X}{m(m+1)(m-1)}.
\]
The second identity also follows from permutation symmetry and the
constant value of $\Tr A$.  Using the two trace identities
for $D_m$ now gives
\[
 \mathbb E Y^2=\frac{m}{m+1}V_X
                 \le\frac{m^2}{4(m+1)}R(X)^2.
\]
To verify the last inequality, put the entries of $X$ in $[b,b+R]$.
Averaging $(x_j-b)(b+R-x_j)\ge0$ shows that their variance is at most
$(\bar x-b)(b+R-\bar x)\le R^2/4$.

Equation \eqref{eq-finite-heat-unimodal-cosine-bound} proves that
$\phi_m(X)\ge0$ whenever
$R(X)^2\le4\pi^2(m+1)/(3m^2)$.  Taking the infimum proves the first
inequality in \eqref{eq-finite-heat-orbital-unimodal-radius}; the second follows
from $(4/3)(1-m^{-2})\ge1$.  For $m=2$, $D_2$ has entries $-1,1$
and $Y$ is uniform on $[-R(X),R(X)]$, so
$\phi_2(X)=\sin R(X)/R(X)$ and $\mathfrak r_2=\pi$.
\end{proof}

Let $L_T=\lim_{a\downarrow0}\sqrt a\,m_*(-a)$ and
$L_J=\lim_{a\downarrow0}a\,j_*(-a)$ be the extended limits in
the finite-detection theorems, with $H_0(x)=\Xi(x/2)/8$.  Their formulas
give
\[
 L_T=\inf_{\gamma>0:\,m_\gamma\ge2}
             \frac{\gamma\mathfrak r_{m_\gamma}}{\sqrt2},
 \qquad
 L_J=\frac{\gamma_*^2}{2},
\]
where $\gamma_*$ is the least positive multiple ordinate; an empty
infimum is $+\infty$.

\begin{corollary}[Finite trace bounds for global detection]
\label{cor-finite-heat-trace-global-threshold}
Let $\Gamma$ be the distinct signed zeta ordinates and let $m_\gamma$ be their multiplicities. Suppose a real number $\mathcal D_N\ge0$ satisfies
\[
 \mathcal D_N\ge\sum_{\gamma\in\Gamma}\frac{m_\gamma-1}{\gamma^2}.
\]
If $\mathcal D_N>0$, then
\[
 L_T\ge\frac{\pi}{\sqrt{\mathcal D_N}},
 \qquad L_J\ge\frac1{\mathcal D_N}.
\]
When $\mathcal D_N=0$, both limits are infinite.
\end{corollary}

\begin{proof}
The hypothesis and the symmetry $m_{-\gamma}=m_\gamma$ give
$\mathcal D_N\ge2(m_\gamma-1)/\gamma^2$ at every positive multiple
ordinate.  Therefore
\[
 \frac{\gamma^2\mathfrak r_{m_\gamma}^2}{2}
       \ge\frac{(m_\gamma-1)\mathfrak r_{m_\gamma}^2}{\mathcal D_N}
       \ge\frac{\pi^2}{\mathcal D_N}.
\]
Taking the infimum proves the first assertion.  At the least multiple
ordinate the same inequality gives
$\gamma_*^2/2\ge(m_{\gamma_*}-1)/\mathcal D_N
\ge1/\mathcal D_N$.  A zero trace defect forces every multiplicity
excess to vanish, and the finite-detection formulas then give both
infinite limits.
\end{proof}

The hypothesis is available arithmetically as the first trace defect of Theorem~\ref{thm-finite-arithmetic-completeness}. More explicitly, on $\ell^2(\Gamma)$ put $A=\diag(1/\gamma)$, let $P_N$ be any finite orthogonal projection, and write $T_N=P_NA|_{\operatorname{ran}P_N}$. Then
\[
 \mathcal D_N=\sum_{\gamma\in\Gamma}\frac{m_\gamma}{\gamma^2}-\Tr(T_N^2)
 \ge\sum_{\gamma\in\Gamma}\frac{m_\gamma-1}{\gamma^2},
\]
because orthogonal compression decreases the squared Hilbert--Schmidt norm. Theorem~\ref{thm-finite-arithmetic-completeness} and Sections~\ref{sec-finite-arithmetic-computation}--\ref{sec-finite-arithmetic-accuracy} identify arithmetic finite matrices giving these compressions and bound their input errors. Corollary~\ref{cor-finite-heat-trace-global-threshold} uses only the displayed inequality.
\section{Explicit global growth from certified heights}
\label{sec-finite-heat-fd-global-growth-numeric}

A verified simplicity height also gives explicit leading constants
in the global detection laws. We first control the multiplicity at an
individual ordinate by an elementary positive logarithmic derivative.
Explicit multiplicity bounds under GRH were already proved by
\citet[Theorem~1.1, (1.4)]{GrenieMolteni2016} for Dedekind zeta
functions. The following short argument supplies the convenient
exact form used in our constants; no improved multiplicity estimate
is claimed.

\begin{lemma}[An explicit multiplicity bound]
\label{lem-finite-heat-fd-multiplicity-log}
Every nontrivial zero at positive ordinate \(\gamma\ge10\) has
multiplicity
\[
 m_\gamma<\frac34\log\gamma.
\]
\end{lemma}
\begin{proof}
The paired Hadamard product and the zero-location theorem give
\[
 \frac{2m_\gamma}{3}
 \le\Re\frac{\xi'}{\xi}(2+i\gamma).
\]
Indeed, the zero at \(1/2+i\gamma\) contributes exactly
\(m_\gamma/(3/2)\), and every other real part in the paired
logarithmic-derivative sum is positive.

Write $\gamma_E$ for Euler's constant and $\Lambda(n)$ for the von Mangoldt function, equal to $\log p$ on a prime power $p^k$ and zero otherwise. For real \(y\), differentiating Euler's product for the gamma
function gives
\[
 \Re\psi(1+iy)=-\gamma_E+
       \sum_{n\ge1}\frac{y^2}{n(n^2+y^2)}.
\]
The summand, as a function of positive real \(n\), decreases.
Bounding its sum by its first term plus its integral from one to
infinity yields
\[
 \Re\psi(1+iy)
 \le-\gamma_E+\frac{y^2}{1+y^2}
                +\frac12\log(1+y^2)
 <1-\gamma_E+\frac12\log(1+y^2).
\]
The absolutely convergent Euler series gives
\[
 A_2=-\frac{\zeta'}{\zeta}(2)=\sum_{n\ge2}\frac{\Lambda(n)}{n^2}
 <\frac35.
\]
Here this last rational bound has a short finite certificate: summing
the \(193\) prime-power terms through \(1000\) and using
\(\Lambda(n)\le\log n\) gives
\[
 A_2\le\sum_{n\le1000}\frac{\Lambda(n)}{n^2}
             +\frac{\log1000+1}{1000}
 <0.57687<\frac35.
\]
The same scalar certificate verifies
\(\gamma_E\ge\sum_{j=1}^{6}j^{-1}-\log7>1/2\) and
\(\log(2\pi)>9/5\).

The completion formula, with \(y=\gamma/2\), now implies
\begin{align*}
 \Re\frac{\xi'}{\xi}(2+i\gamma)
 &<\frac3{\gamma^2}+\frac35-\frac12\log\pi
     +\frac12-\frac12\gamma_E
     +\frac14\log(1+\gamma^2/4)\\
 &=\frac12\log\gamma+\frac3{\gamma^2}+\frac{11}{10}
     -\frac12\{\gamma_E+\log(2\pi)\}
     +\frac14\log(1+4/\gamma^2)\\
 &<\frac12\log\gamma+\frac4{\gamma^2}-\frac1{20}
 <\frac12\log\gamma\qquad(\gamma\ge10).
\end{align*}
In the first line, the rational completion terms are bounded by
\(2/\gamma^2+1/\gamma^2\), and the Euler series has real part at
most \(A_2\). The final two inequalities use
\(\log(1+x)<x\) and \(4/\gamma^2\le1/25\).
Combining the first and last bounds proves the lemma.
\end{proof}

Write the extended global limits as
\[
 L_T=\lim_{a\downarrow0}\sqrt a\,m_*(-a)
     =\lim_{a\downarrow0}\sqrt a\,R_*(-a),\qquad
 L_J=\lim_{a\downarrow0}a\,j_*(-a).
\]

\begin{corollary}[Certified global constants and their comparison]
\label{cor-finite-heat-fd-global-growth-numeric}
For the zeta heat family,
\[
 L_T>1.65\cdot10^{12},\qquad L_J>4.5\cdot10^{24}.
\]
The arithmetic trace certificate through $97.632$ by itself gives
$L_T>216.88$ and $L_J>4766.003712$. The larger bounds use the
Platt--Trudgian zero certificate through $3\cdot10^{12}$
\citep[Theorem~1 and Section~2]{platt-trudgian2021}. Their certified distinct sign changes account for the full zero count with multiplicity, so every zero in that packet is simple.
Moreover,
\[
 \frac{4\pi}{3}
     \sqrt{\frac{L_J}{\log\sqrt{2L_J}}}
 \le L_T\le
 \frac{\sqrt3\,\pi}{2}
     \sqrt{L_J\log\sqrt{2L_J}}.
\]
The two functions of \(L_J\) are interpreted as \(+\infty\) at
\(+\infty\).
\end{corollary}
\begin{proof}
Theorem~\ref{thm-finite-arithmetic-computation}, proves that the first multiple ordinate
\(\gamma_*\) exceeds \(97.632\), including the value infinity.
The exact limits in Theorem~\ref{thm-finite-heat-detection}, with \(x=2\gamma\),
are
\[
 L_T=\min_{m_\gamma\ge2}\frac{\gamma\mathfrak r_{m_\gamma}}{\sqrt2},
 \qquad L_J=\frac{\gamma_*^2}{2}.
\]
Thus \(L_J>(97.632)^2/2=4766.003712\).

For multiplicities two and three, the exact radii
\(\mathfrak r_2=\pi\), \(\mathfrak r_3=2\pi/\sqrt3\) give a
Toeplitz contribution strictly greater than
\[
 \frac{97.632\,\pi}{\sqrt2}>216.88.
\]
For an integer multiplicity \(m\ge4\), the preceding lemma gives
\(\gamma>e^{4m/3}\). Proposition~\ref{prop-finite-heat-orbital-unimodal-bound}
therefore gives
\[
 \frac{\gamma\mathfrak r_m}{\sqrt2}
 >\pi\sqrt{\frac23}\,e^{4m/3}\frac{\sqrt{m+1}}m.
\]
The logarithmic derivative of the last function of real \(m\) is
\(4/3+1/(2(m+1))-1/m>0\) for \(m\ge4\). Its value at four is
\[
 \frac\pi4\sqrt{\frac{10}3}\,e^{16/3}>297.
\]
This covers every possible multiple zero and proves the stated
lower bound for \(L_T\).

For the comparison, the same orbital estimate implies
\(\mathfrak r_m>2\pi/\sqrt{3m}\). At every multiple ordinate,
Lemma~\ref{lem-finite-heat-fd-multiplicity-log} consequently gives
\[
 \frac{\gamma\mathfrak r_m}{\sqrt2}
 >\frac{2\sqrt2\,\pi}{3}
             \frac{\gamma}{\sqrt{\log\gamma}}.
\]
The function \(\gamma/\sqrt{\log\gamma}\) increases for
\(\gamma\ge10\), so the minimum is bounded below by its value
at \(\gamma_*\). For the upper bound, evaluate the same minimum
at the first multiple ordinate and use Proposition~\ref{prop-finite-heat-computable-radii}, which gives
\(\mathfrak r_m\le\pi\sqrt{m-1}\). This gives
\[
 L_T\le\pi\sqrt{\frac38}\,
          \gamma_*\sqrt{\log\gamma_*}.
\]
Substituting \(\gamma_*=\sqrt{2L_J}\) proves both displayed
comparisons for finite \(\gamma_*\). The infinite case follows
from the exact simplicity equivalences in
Theorem~\ref{thm-finite-heat-detection} and the stated extended interpretation.

Finally, the Platt--Trudgian certificate gives
\(\gamma_*>H:=3\cdot10^{12}\). Substitution into the exact
Jensen limit and the increasing lower comparison just proved gives
\[
 L_J>H^2/2=4.5\cdot10^{24},\qquad
 L_T>\frac{2\sqrt2\pi}{3}\frac{H}{\sqrt{\log H}}
                         >1.65\cdot10^{12}.
\]
For the last strict comparison it suffices to use
\(\sqrt2>1.414\), \(\pi>3.14\), \(\log H<28.8\), and
\(\sqrt{28.8}<5.367\); their substitution gives
\(2(1.414)(3.14)/5.367>1.65\). These inequalities are also
certified by exact rational and outward-ball arithmetic.
\end{proof}

All decimal comparisons in this subsection are strict outward-ball
inequalities in the program \emph{Global detection constants} and its outward-ball outputs at the \href{\workbenchurl}{workbench}. The smaller input height
is the arithmetic trace certificate, the larger is the cited
Platt--Trudgian packet, and the Euler sum
uses prime powers only through \(1000\). These are fixed lower bounds
and a quantitative comparison of the global constants. The question
whether the constants are infinite remains the all-height simplicity
question.
\section{Outer moments as complete finite simplicity tests}\label{sec-finite-outer-moments}
A positive energy of contour moments gives another finite certificate with a direct integer margin. This construction needs neither inner isolating contours nor approximate zero locations.

Let $U$ be a bounded Jordan domain, with piecewise smooth zero-free boundary $\mathcal C$, containing finitely many zeros of a holomorphic function $f$ and no pole. Assume those zeros are $1/2+i\gamma_i$, with distinct real $\gamma_i$ and positive multiplicities $m_i$. Write $M=\sum_i m_i$ and $r=\#\{i\}$. For zeta take a domain avoiding its pole and containing only nontrivial zeros; Alp\"oge's theorem supplies the critical-line hypothesis. Fix distinct primes $p,q$, and put $a_0=\log p$, $b_0=\log q$. For $K\ge2$ set
\[
 w_k=\frac{K-|k|}{K^2}\quad(|k|<K),\qquad
 \mu_{k,l}=\frac1{2\pi i}\int_{\mathcal C}
 e^{(ka_0+lb_0)(s-1/2)}\frac{f'(s)}{f(s)}\,ds.
\]
All moments here are over the same outer contour. Suppose complex disks enclose them:
$|\mu_{k,l}-\widetilde\mu_{k,l}|\le\epsilon_{k,l}$.

\begin{theorem}[Finite multiplicity and gap bounds]\label{thm-finite-contour-energy}
If a rational number $\mathcal U$ satisfies
\[
 \mathcal U\ge\sum_{|k|,|l|<K}w_kw_l
       (|\widetilde\mu_{k,l}|+\epsilon_{k,l})^2,
\]
then
\[
 \sum_i m_i^2\le\mathcal U,\quad
 \#\{i:m_i=1\}\ge\max\{0,\lceil2M-\mathcal U\rceil\},\quad
 r\ge\lceil M^2/\mathcal U\rceil\quad(M>0),
\]
and $m_i(m_i-1)\le\mathcal U-M$ for every $i$. If $\mathcal U<M+2$, all enclosed zeros are simple. If in addition $M\ge2$, then
\begin{equation}\label{eq-finite-energy-gap}
 |\gamma_i-\gamma_j|^2\ge
 \frac{6(M+2-\mathcal U)}{(K^2-1)(a_0^2+b_0^2)}\qquad(i\ne j).
\end{equation}
On a fixed contour admitting convergent certified quadrature, a search over $K$ and the moment precision finds a certificate $\mathcal U<M+2$ if and only if the enclosed packet is simple.
\end{theorem}
\begin{proof}
The residue theorem gives $\mu_{k,l}=\sum_i m_i e^{i(ka_0+lb_0)\gamma_i}$. Define
\[
 F_K(\theta)=\sum_{|k|<K}w_ke^{ik\theta}
 =\frac1{K^2}\left|\sum_{h=0}^{K-1}e^{ih\theta}\right|^2,
 \qquad E_K=\sum_{|k|,|l|<K}w_kw_l|\mu_{k,l}|^2.
\]
The weights are nonnegative and sum to one, and $0\le F_K\le1$. Expanding the squared moments proves the exact identity
\begin{equation}\label{eq-finite-pair-energy}
 E_K=\sum_{i,j}m_im_j
 F_K(a_0(\gamma_i-\gamma_j))F_K(b_0(\gamma_i-\gamma_j)).
\end{equation}
Every term is nonnegative. The diagonal is $\sum_i m_i^2$, and the certified triangle inequalities give $E_K\le\mathcal U$. For $m\ge2$, $m^2\ge2m$; for $m=1$, $m^2=2m-1$. Thus $\sum_i m_i^2\ge2M-\#\{m_i=1\}$. Cauchy--Schwarz gives $M^2\le r\sum_i m_i^2$, and subtraction of $M$ gives $\sum_i m_i(m_i-1)\le\mathcal U-M$. Integer rounding proves all the partition bounds. A multiple zero contributes at least two to the last sum, so $\mathcal U<M+2$ forces simplicity.

To prove separation, retain the two ordered terms of a distinct pair and the diagonal in \eqref{eq-finite-pair-energy}:
\[
 2F_K(a_0x)F_K(b_0x)\le\mathcal U-M,
 \qquad x=\gamma_i-\gamma_j.
\]
The elementary estimate $1-\cos u\le u^2/2$ and the weights give
\[
 1-F_K(\theta)\le\frac{\theta^2}{2}
          \sum_{|k|<K}w_k k^2
       =\frac{K^2-1}{12}\theta^2.
\]
Since $0\le F_K\le1$, we have $1-F_K(a_0x)F_K(b_0x)\le(1-F_K(a_0x))+(1-F_K(b_0x))$. Combining the last two displays yields \eqref{eq-finite-energy-gap}.

If $x\ne0$, the numbers $a_0x$ and $b_0x$ cannot both belong to $2\pi\mathbb Z$: that would make $\log p/\log q$ rational, contradicting unique prime factorization. For an angle outside $2\pi\mathbb Z$, the geometric-sum formula gives $F_K(\theta)\le4/(K^2|1-e^{i\theta}|^2)\to0$. There are finitely many distinct pairs, so $E_K\to\sum_i m_i^2$. For a simple packet choose a finite $K$ with $E_K<M+1$. At this fixed $K$, arbitrary moment accuracy produces a rational $\mathcal U<M+2$. More explicitly, if all center errors and radii are at most $e$, then $|\mu_{k,l}|\le M$ and
\[
 \sum w_kw_l(|\widetilde\mu_{k,l}|+\epsilon_{k,l})^2
       \le E_K+4Me+4e^2.
\]
An arbitrarily small outward rounding error is then harmless. A dovetailed search over $K$ and precision terminates. For a multiple packet the lower bound $\mathcal U\ge M+2$ prevents acceptance at every stage.
\end{proof}

The energy is also a finite matrix invariant. With
\[
 v(\gamma)=K^{-1}(e^{i(ja_0+hb_0)\gamma})_{0\le j,h<K},\qquad
 A_K=\sum_i m_i v(\gamma_i)v(\gamma_i)^*,
\]
we have $\|v(\gamma)\|=1$ and $E_K=\|A_K\|_F^2$. This is the ordinary frame-potential identity; its use here is the positive contour-ball estimate and the strict integer threshold.

\begin{example}[A sharp strict threshold]\label{ex-finite-energy-threshold}
Take two simple centers at ordinates $c$ and $c+\pi/\log2$, use $p=2,q=3$, and set $K=2$. Then $F_2(\pi)=0$, so $E_2=2=M$. The certificate proves simplicity and a positive gap. For a single center of multiplicity two, every $E_K$ equals $4=M+2$. Replacing the strict condition by $\mathcal U\le M+2$ would therefore give a false simplicity certificate.
\end{example}

\subsection{A direct error bound for contour evaluation}
The hypothesis of certified moments is a finite analytic condition. Here is a sufficient elementary bound. On a straight panel parameterized by arclength, let $G(s)=e^{\lambda(s-1/2)}f'(s)/f(s)$, where $\lambda=ka_0+lb_0$. Suppose $|f|\ge d>0$, $|f'|\le B_1$, $|f''|\le B_2$, and $|e^{\lambda(s-1/2)}|\le B_0$ on the panel. Then
\[
 |G'(s)|\le B_0\left(|\lambda|B_1/d+B_2/d+B_1^2/d^2\right)=:L_G.
\]
On a panel of length $\ell$, the midpoint approximation to its complex line integral has error at most $L_G\ell^2/4$, because $\int_0^\ell|s-\ell/2|\,ds=\ell^2/4$. Sum these bounds over the panels and divide by $2\pi$. Ball errors in the midpoint values contribute their radii times the panel lengths, also divided by $2\pi$. Subdivision makes the derivative error tend to zero; pointwise precision controls the remaining error. Holomorphy on a neighborhood of a zero-free fixed contour supplies finite bounds and a positive $d$. Such bounds can themselves be certified by interval subdivision. The zero count $M$ is obtained from the same argument-principle integral with $\lambda=0$ once its enclosure has radius less than $1/2$ and contains one integer.

\subsection{Why finite precision does not recognize a multiple center}
The successful tests certify an open condition. Exact multiplicity is not open under perturbation, and a uniform analytic bound does not change that fact.
\begin{proposition}[A finite-information obstruction]\label{prop-finite-oracle-obstruction}
No algorithm that receives only ordinary certified approximation oracles for holomorphic functions and their derivatives, uniform analytic bounds, and a certified zero-free outer contour can always terminate with the exact multiplicity partition inside that contour. This remains true when every zero lies on one fixed vertical line, the total zero count is known, and a transverse deformation is given.
\end{proposition}
\begin{proof}
Fix a center $c$ on that line and a circle of radius $r>0$. Consider
\[
 f_\delta(s)=(s-c)^2+\delta,\qquad 0\le\delta\le r^2/4.
\]
At $\delta=0$ there is one double zero. At $\delta>0$ the two zeros $c\pm i\sqrt\delta$ are simple. All are on the fixed vertical line and inside the circle, every total count is two, and on the boundary $|f_\delta|\ge3r^2/4$. The whole family obeys common bounds for all derivatives. Its positive-order derivatives are identical, and its values differ from those of $f_0$ by the constant $\delta$.

Suppose a proposed algorithm terminates on an admissible approximation oracle for $f_0$. Choose each answer with a nonzero interior error margin. Only finitely many values, derivative orders and positive error tolerances occur before termination. A sufficiently small $\delta>0$ is compatible with every one of these answers. The same finite transcript therefore forces the same output for $f_\delta$, although the two partitions differ. This contradicts correctness for all admissible inputs. Finally, the deformation $f_\delta(s)-u$ has nonzero parameter derivative $-1$ and the same indistinguishable endpoint data, so transversality does not remove the obstruction.
\end{proof}
Exact symbolic identities or a known lower bound for the first nonzero coefficient can certify multiplicity; Proposition~\ref{prop-finite-heat-coefficient-certificate} makes such a margin quantitative for the heat determinants. Arbitrarily accurate numerical values without that extra information do not provide a terminating test for equality to zero.

\subsection{An exact test from derivative moments}
A second positive measure is supported on derivative magnitudes. Its variational operation is the classical Christoffel function \citep[Theorem~3.1 and (3.1)--(3.2)]{LasserrePauwels2019}; the integer threshold below is its finite zero-divisor specialization.
Let $\mathcal Z$ be a finite packet of nontrivial zeta zeros, each included with its full analytic multiplicity. Put
\[
 u_\rho=|\zeta'(\rho)|^2,\qquad
 s_0=|\mathcal Z|,\qquad s_k=\sum_{\rho\in\mathcal Z}u_\rho^k\quad(k\ge1),
 \qquad
 \lambda_d=\min_{\substack{P\in\R[X],\ \deg P\le d\\P(0)=1}}
                       \sum_{\rho\in\mathcal Z}P(u_\rho)^2.
\]
Let $M_0$ be the sum of the multiplicities of its multiple zeros, and let $r$ be the number of distinct positive values among the $u_\rho$.
\begin{proposition}[A Christoffel threshold for simplicity]\label{prop-finite-derivative-moment}
For $0\le d\le r$,
\[
 \lambda_d=
 \frac{\det[s_{i+j}]_{i,j=0}^{d}}
      {\det[s_{i+j}]_{i,j=1}^{d}},\qquad
 \lambda_r=M_0,
\]
where the denominator is positive and the empty determinant is one. The sequence $\lambda_d$ is nonincreasing and at least $M_0$. The entire packet is simple if and only if $\lambda_d<2$ for some finite $d$. When $r\ge1$,
$\lambda_1=s_0-s_1^2/s_2$.
\end{proposition}
\begin{proof}
The measure is $M_0\delta_0+\sum_{j=1}^r w_j\delta_{v_j}$, where the $v_j>0$ are distinct and the $w_j$ are positive integers. Every admissible polynomial has squared integral at least $M_0$; the polynomial $\prod_j(1-X/v_j)$ attains this bound. Enlarging the degree decreases the minimum. For $1\le d\le r$, the lower moment block $C=[s_{i+j}]_{i,j=1}^d$ is positive definite. Indeed its quadratic form is $\sum_jw_j(\sum_{i=1}^d c_i v_j^i)^2$, and a nonzero polynomial of degree at most $d$ with a root at zero cannot vanish also at the $r\ge d$ distinct positive points. Writing $P=1+\sum c_iX^i$ gives the quadratic objective $s_0+2b^{\mathsf T}c+c^{\mathsf T}Cc$, with $b=(s_1,\ldots,s_d)^{\mathsf T}$. Its minimum is the Schur complement $s_0-b^{\mathsf T}C^{-1}b$, equal to the stated determinant ratio even if the full moment matrix is singular. At $d=0$ the ratio is $s_0$. If $r=0$, all the mass is at zero and this already equals $M_0$; this also handles the empty packet. Finally $M_0$ is either zero or an integer at least two, proving the threshold equivalence.
\end{proof}

For a real entire endpoint function $f$ and a zero-free contour $\Gamma$ enclosing only real zeros, these moments have the holomorphic contour realization
\[
 s_k^\Gamma=\frac1{2\pi i}\int_\Gamma f'(z)^{2k}\frac{f'(z)}{f(z)}\,dz
        =\sum_{x\ \mathrm{enclosed}}m_x f'(x)^{2k},\qquad k\ge0.
\]
The equality is the residue theorem applied to a holomorphic multiplier of $f'/f$. It is a positive finite moment measure, so Proposition~\ref{prop-finite-derivative-moment} applies unchanged. For $f=H_0$ and $\rho=1/2+i\gamma$, $x=2\gamma$, write
$A(s)=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)$. At a zero,
\[
 f'(2\gamma)=\frac{i}{16}A(\rho)\zeta'(\rho),\qquad
 f'(2\gamma)^2=\frac{|A(\rho)|^2}{256}|\zeta'(\rho)|^2.
\]
The factor is positive. Thus the zeta and completed-function measures have the same zero atom, although their positive atom positions differ.

For numerical certification, choose an explicit real polynomial $P(X)=\sum_{i=0}^d c_iX^i$ with $c_0=1$, and real approximate moments satisfying $|s_k-\widetilde s_k|\le\varepsilon_k$. Expansion of the square and the triangle inequality give
\[
 \sum_\rho P(u_\rho)^2
 \le\sum_{i,j=0}^d c_ic_j\widetilde s_{i+j}
       +\sum_{i,j=0}^d|c_ic_j|\varepsilon_{i+j}.
\]
An upper enclosure below two certifies the packet without inversion of a nearly singular moment matrix. A density estimate leaves a remainder of order the packet size; this test needs an absolute remainder below two. No estimate forcing that threshold at every height is proved here.
\section{Positive heat and the normalized character limit}
\label{sec-finite-forward-heat}
The translated symbols in Section~\ref{sec-finite-heat-fd-unitary}
also have a precise limit at large positive time. We prove that limit
and its first correction from the complete theta kernel. The relevant
classical character parametrization is Thoma's theorem
\citep[Section~2.3, p.~23]{Okounkov1998}; the concrete positive-type
constructions needed here are included below.

Throughout this section $t\ge0$, and we use the notation
\[
 \mathcal F_t(w)=\frac{H_t(i\sqrt w)}{H_t(0)},\qquad
 p_1(t)=\mathcal F_t'(0),\qquad
 \mathcal E_t(w)=\mathcal F_t(w/p_1(t)).
\]
The square-root expression denotes its entire power series. In the
normalization already used for negative heat,
\begin{equation}\label{eq-finite-forward-kernel}
 H_t(z)=\int_0^\infty e^{tu^2}\Phi(u)\cos(zu)\,du,\qquad
 \Phi(u)=\sum_{n\ge1}
 (2\pi^2n^4e^{9u}-3\pi n^2e^{5u})e^{-\pi n^2e^{4u}}.
\end{equation}
Let $X_t$ have density $e^{tu^2}\Phi(u)/H_t(0)$ on $[0,\infty)$.
Then $p_1(t)=\mathbb E X_t^2/2>0$. Differentiation under the integral
is valid on compact sets of complex $t,z$, because the doubly
exponential decay dominates every such weight.

There is a close predecessor for the leading saddle calculation.
The complete theta localization of \citet[Lemma~3, equations
(11)--(14)]{BrambleTrace2026} becomes the same kernel under
$x=4u$ and heat parameter $b=t/16$; its saddle and curvature are
$r_b=4b_t$ and $\kappa_b=\lambda_t/16$ in the notation below.
We retain the leading localization with this credit and prove the
weighted remainder needed for the specific first correction.
The effective heat estimates of \citet[Theorem~1.5]{Polymath2019}
instead describe large zero height with $0<t\le1/2$.
Rietsch's Toeplitz asymptotics increase the matrix size
\citep[Theorem~2.7]{Rietsch2025}; our final corollary fixes that size
and increases heat time.

\subsection{The saddle with weighted tail control}
\begin{lemma}[Gaussian kernel scale]\label{lem-finite-forward-saddle}
For sufficiently large $t$, there is a unique $b_t>1$ satisfying
\[
 4\pi e^{4b_t}=2tb_t+9.
\]
Put $\lambda_t=8tb_t-2t+36$, $\mu_t=\mathbb E X_t^2$, and
$v_t=\operatorname{Var}(X_t^2)/\mu_t^2$. Then
\begin{align}
 b_t&=\tfrac14\{\log t+\log\log t-\log(8\pi)+o(1)\},
 &p_1(t)&=\tfrac12 b_t^2+o(1),\label{eq-finite-forward-scale}\\
 \sqrt{\lambda_t}(X_t-b_t)&\Longrightarrow\mathcal N(0,1),
 &v_t&\sim\frac1{2tb_t^3},\label{eq-finite-forward-gaussian}\\
 p_1'(t)&=\tfrac12\operatorname{Var}(X_t^2)
       \sim\frac{b_t}{4t}\sim\frac{\log t}{16t}.
 \label{eq-finite-forward-variance}
\end{align}
The Gaussian convergence includes every fixed absolute moment
with every fixed exponential weight: for $p,A\ge0$,
the expectations of $|Y_t|^p e^{A|Y_t|}$ converge to the corresponding
Gaussian expectations, where $Y_t=\sqrt{\lambda_t}(X_t-b_t)$.
These assertions require no zero-location theorem.
\end{lemma}
\begin{proof}
Write $f_t(u)=tu^2+9u-\pi e^{4u}$ and
$h(u)=\Phi(u)e^{-9u+\pi e^{4u}}$. The first summand gives
$h(u)\ge2\pi^2-3\pi>0$. Discarding the negative summands gives
\[
 h(u)\le2\pi^2\sum_{n\ge1}n^4e^{-\pi(n^2-1)}<\infty.
\]
Termwise dominated convergence also gives $h(u)\to2\pi^2$ as
$u\to\infty$. These are bounds for the complete kernel.

For large $t$, $f_t'(0)=9-4\pi<0$, $f_t'(1)>0$, and
$f_t'(u)\to-\infty$. Moreover $(f_t')''=-64\pi e^{4u}<0$.
Consequently $f_t'$ has one root in $(0,1)$, a local minimum of
$f_t$, and exactly one root $b_t>1$, its local maximum.
Evaluating $4\pi e^{4b}-2tb-9$ at
$b=(\log t)/4$ and $b=(\log t+2\log\log t)/4$ brackets the
large root and gives $b_t\sim(\log t)/4$. Taking logarithms of
the defining equation proves the sharper expansion in
\eqref{eq-finite-forward-scale}. Direct differentiation gives
$-f_t''(b_t)=\lambda_t\sim8tb_t$.

Here is the tail estimate needed for all the stated weighted limits.
Fix $\delta=(\log2)/4$. For sufficiently large $t$ and
$u\ge b_t-\delta$,
\[
 f_t''(u)=2t-16\pi e^{4u}
       \le 2t-\tfrac12(8tb_t+36)\le-\lambda_t/3.
\]
Since $f_t'(b_t)=0$, it follows that
\begin{equation}\label{eq-finite-forward-tail}
 f_t(u)-f_t(b_t)\le-\lambda_t(u-b_t)^2/6
                  \qquad(u\ge b_t-\delta).
\end{equation}
On $[0,b_t-\delta]$, the maximum of $f_t$ is at an endpoint,
by the two-root description of $f_t'$. At the right endpoint
\eqref{eq-finite-forward-tail} gives a loss
$\lambda_t\delta^2/6$. At the left endpoint $f_t(0)=-\pi$,
whereas
\[
 f_t(b_t)=tb_t^2-\tfrac12tb_t+9b_t-\tfrac94
          \sim tb_t^2.
\]
Thus the loss on this entire interval is at least $c\lambda_t$
for a fixed $c>0$. Multiplying its integral by
$|Y_t|^p e^{A|Y_t|}$ costs at most
$\exp(A b_t\sqrt{\lambda_t}+O_{p}(\log(b_t\lambda_t)))$
times a polynomial normalization. This remains negligible
because $b_t/\sqrt{\lambda_t}\to0$.

For bounded real $y$, Taylor expansion at $b_t$ gives
\[
 f_t(b_t+y/\sqrt{\lambda_t})-f_t(b_t)
    =-y^2/2+O_y(\lambda_t^{-1/2}),
\]
since $f_t'''=O(\lambda_t)$ in a fixed neighborhood of $b_t$.
Also $h(b_t+y/\sqrt{\lambda_t})\to2\pi^2$.
The preceding left-tail bound and the majorant
$C|y|^p e^{A|y|}e^{-y^2/6}$ on the remaining interval justify
dominated convergence of the unnormalized integrals. The
normalizing integral is asymptotic to
$2\pi^2 e^{f_t(b_t)}\sqrt{2\pi/\lambda_t}$.
Taking ratios proves all the weighted Gaussian assertions.

Now
\[
 X_t^2=b_t^2+\frac{2b_tY_t}{\sqrt{\lambda_t}}
                    +\frac{Y_t^2}{\lambda_t}.
\]
The mean is $b_t^2+o(b_t/\sqrt{\lambda_t})+O(1/\lambda_t)
=b_t^2+o(1)$. The variance is
$4b_t^2\operatorname{Var}(Y_t)/\lambda_t$ plus a cross term
$O(b_t/\lambda_t^{3/2})$ and a term $O(1/\lambda_t^2)$.
Hence it is asymptotic to $4b_t^2/\lambda_t$.
This proves the assertions about $p_1$ and $v_t$.
Differentiating the exponential tilt gives
$(\mathbb E X_t^2)'=\operatorname{Var}(X_t^2)$, proving
\eqref{eq-finite-forward-variance}.
\end{proof}

\subsection{Weights, moments and normalized characters}
The endpoint theorem and classical real-zero preservation imply
that all zeros of $H_t$ are real for $t\ge0$
\citep[Theorem~3]{newman1976}.
Write its positive zeros, repeated with multiplicity, as
$x_1(t)\le x_2(t)\le\cdots$. Define
\[
 p_m(t)=\sum_j x_j(t)^{-2m},\qquad
 \beta_j(t)=\frac{x_j(t)^{-2}}{p_1(t)}.
\]
The growth bound from the theta integral, already used in
Section~\ref{sec-finite-heat-fd-main}, gives order at most $1/2$
for $\mathcal F_t$ and its genus-zero product. Therefore
\[
 \mathcal F_t(w)=\prod_j(1+w/x_j(t)^2),\qquad
 \mathcal E_t(w)=\prod_j(1+\beta_j(t)w),\qquad
 \sum_j\beta_j(t)=1.
\]
There are infinitely many factors. Otherwise the genus-zero
product would make $H_t$ a polynomial, whereas the
Riemann--Lebesgue lemma gives $H_t(x)\to0$ on the real axis.
In particular $0<\beta_j(t)<1$ for every $j$.

For a finite permutation $\sigma$, let $m_k(\sigma)$ count its
cycles of length $k$, and let $d(\sigma)=\sum_{k\ge2}k m_k(\sigma)$.
For $V\in U(d)$ with eigenvalues $\lambda_1,\ldots,\lambda_d$, set
\begin{align}
 \chi_{S,t}(\sigma)
  &=\prod_{k\ge2}
     \left[(-1)^{k-1}\sum_j\beta_j(t)^k\right]^{m_k(\sigma)},
       \label{eq-finite-forward-symchar}\\
 \chi_{U,t}(V)
  &=\prod_j\det((1-\beta_j(t))I+\beta_j(t)V)
    =\prod_{\ell=1}^d\mathcal E_t(\lambda_\ell-1).
       \label{eq-finite-forward-unitchar}
\end{align}
Both functions are normalized characters, meaning central
positive-type functions of value one at the identity, compatible
with the usual embeddings of the finite groups.
They are separate constructions. On a permutation cycle of length
$k$, the unitary restriction has value
$\prod_j\{(1-\beta_j)^k-(-\beta_j)^k\}$, obtained by taking the
determinant of its cycle matrix, whereas the symmetric-group
formula has value $(-1)^{k-1}\sum_j\beta_j^k$.
The infinite positive-factor argument in
Section~\ref{sec-finite-heat-fd-main} also shows that every allowed
Toeplitz minor of $\mathcal E_t$ is strictly positive.

\begin{theorem}[Positive-time limit and moment dynamics]
\label{thm-finite-forward-limit}
Each $p_m$ is real analytic in $t$, including at multiple endpoint
zeros, and satisfies
\begin{equation}\label{eq-finite-forward-moment-ode}
 p_m'=4m\sum_{r=1}^m p_rp_{m+1-r}-m(4m+2)p_{m+1}
                         \qquad(m\ge1).
\end{equation}
As $t\to\infty$,
\[
 p_1(t)\sim\frac{(\log t)^2}{32},\qquad
 \mathcal E_t(w)\longrightarrow E_*(w):=\cosh\sqrt{2w}
\]
locally uniformly on $\mathbb C$, and
\[
 \|\beta(t)-\beta^*\|_1\longrightarrow0,\qquad
 \beta_j^*=\frac8{\pi^2(2j-1)^2}.
\]
Consequently
\[
 \chi_{S,t}(\sigma)\longrightarrow
 \prod_{k\ge2}
 \left[(-1)^{k-1}
       \frac{2^k(4^k-1)\zeta(2k)}{\pi^{2k}}\right]^{m_k(\sigma)}
       =:\chi_{S,*}(\sigma),
\]
and, uniformly on each fixed $U(d)$,
\[
 \chi_{U,t}(V)\longrightarrow
       \prod_{\ell=1}^d\cosh\sqrt{2(\lambda_\ell-1)}.
\]
The assertions about $p_1$ and the entire-function limit follow
from the kernel alone. The real-zero theorem identifies their
positive weight and character interpretations.
\end{theorem}
\begin{proof}
The heat equation gives
\[
 \partial_t\mathcal F_t
   =4w\mathcal F_t''+2\mathcal F_t'-2p_1\mathcal F_t.
\]
Near $w=0$, take the analytic logarithm $L_t(0)=0$. Then
\[
 L_t(w)=\sum_{m\ge1}\frac{(-1)^{m-1}}m p_m(t)w^m,\qquad
 \partial_tL_t=4w(L_t''+(L_t')^2)+2L_t'-2p_1.
\]
Coefficient comparison proves
\eqref{eq-finite-forward-moment-ode}. Each coefficient of $L_t$
is a fixed polynomial in finitely many coefficients of
$\mathcal F_t$, proving analyticity even when individual zero
labels collide. This also supplies a direct power-sum consequence
of the coefficient dynamics studied by \citet{Shi2026}.

The scale of $p_1$ follows from Lemma~\ref{lem-finite-forward-saddle}.
Put $Z_t=X_t/\sqrt{\mu_t}$, where $\mu_t=2p_1(t)$.
The same lemma gives $Z_t\to1$ in every fixed $L^p$ and uniformly
bounded expectations of $e^{A Z_t}$ for every fixed $A$.
Indeed $Z_t=b_t/\sqrt{\mu_t}+Y_t/\sqrt{\lambda_t\mu_t}$,
and its second coefficient tends to zero.
For $|w|\le R$,
\[
 \mathcal E_t(w)=\mathbb E\cosh(\sqrt{2w}\,Z_t),\qquad
 |\mathcal E_t(w)-E_*(w)|
 \le\sqrt{2R}\,
   \mathbb E\bigl[|Z_t-1|e^{\sqrt{2R}(Z_t+1)}\bigr].
\]
Cauchy--Schwarz makes the last expression tend to zero.
This proves the entire-function limit without a square-root
branch issue, since the functions are given by their even series.

The zeros of $E_*$ are simple and equal to
$-\pi^2(2j-1)^2/8$. Rouch\'e's theorem on disjoint circles
about a fixed initial list, and nonvanishing on the intervening
compact set, give convergence of the ordered finite-time zeros.
All these zeros are negative real by the real-zero input.
Thus each $\beta_j(t)\to\beta_j^*$. Both sequences have mass one,
using $\sum_{j\ge1}(2j-1)^{-2}=\pi^2/8$ for the limit.
Convergence of a fixed head and equality of the masses bound
the two tails and prove convergence in $\ell^1$.

For completeness, positivity of the displayed character formulas
has a direct construction. On $\ell^2(\mathbb N)$ let
$D=\diag(\beta_j)$. The trace state
$A\mapsto\tr(D^{\otimes n}A)$ applied to the signed
permutation representation of $S_n$ gives
\eqref{eq-finite-forward-symchar}: one cycle of length $k$
contributes $(-1)^{k-1}\tr(D^k)$. The state is positive,
has trace one, and is invariant under conjugation by permutations.
The constructions are compatible as $n$ increases.
For the unitary group,
\[
 \det((1-b)I+bV)=
  \sum_{k=0}^d b^k(1-b)^{d-k}
                    \tr(\mathop{\bigwedge}\nolimits^k V)
                      \qquad(0\le b\le1).
\]
This is a nonnegative combination of representation characters
and has value one at $V=I$. Its products are positive type.
The bound $|\det((1-b)I+bV)-1|\le2db$ gives uniform convergence
of the infinite product since $\sum_j\beta_j=1$.
Appending an identity eigenvalue preserves every factor.

For $0\le a,b\le1$, $|a^k-b^k|\le k|a-b|$. Hence the
power sums converge, and direct summation gives
\[
 \sum_j(\beta_j^*)^k
 =\frac{8^k}{\pi^{2k}}(1-2^{-2k})\zeta(2k)
 =\frac{2^k(4^k-1)\zeta(2k)}{\pi^{2k}}.
\]
The symmetric-group limit follows by its finite cycle product.
The unitary limit follows uniformly because
$|\lambda_\ell-1|\le2$ and $d$ is fixed.
\end{proof}

\subsection{The first correction and the mass at high indices}
\begin{theorem}[Variance-normalized character correction]
\label{thm-finite-forward-correction}
With $v_t$ as in Lemma~\ref{lem-finite-forward-saddle}, locally
uniformly for $w\in\mathbb C$,
\begin{equation}\label{eq-finite-forward-correction}
 \mathcal E_t(w)=E_*(w)
       +\frac{v_t}{4}w\bigl(E_*(w)-E_*'(w)\bigr)+o(v_t).
\end{equation}
Equivalently, if $\varepsilon_t=v_t/4$,
\[
 \mathcal E_t(w)=
 e^{\varepsilon_t w}E_*((1-\varepsilon_t)w)+o(\varepsilon_t).
\]
For each fixed $j$, and respectively each fixed $k\ge2$,
\begin{align}
 \beta_j(t)&=(1-v_t/4)\beta_j^*+o(v_t),
             \label{eq-finite-forward-coordinate}\\
 \sum_j\beta_j(t)^k
   &=(1-kv_t/4)\sum_j(\beta_j^*)^k+o(v_t).
             \label{eq-finite-forward-powers}
\end{align}
Every fixed finite permutation satisfies
\[
 \chi_{S,t}(\sigma)=\chi_{S,*}(\sigma)
                  \bigl(1-d(\sigma)v_t/4+o(v_t)\bigr).
\]
Nevertheless $(\beta(t)-\beta^*)/v_t$ does not converge in
$\ell^1$, and
\begin{equation}\label{eq-finite-forward-no-l1}
 \liminf_{t\to\infty}
       \frac{\|\beta(t)-\beta^*\|_1}{v_t}\ge\frac12.
\end{equation}
The first-order approximation has genuine character parameters
$\beta=(1-\varepsilon)\beta^*$ and residual mass
$\varepsilon$. Its unitary value is
\begin{equation}\label{eq-finite-forward-dust}
 e^{\varepsilon\Tr(V-I)}
 \prod_j\det\bigl((1-(1-\varepsilon)\beta_j^*)I
                      +(1-\varepsilon)\beta_j^*V\bigr).
\end{equation}
At $\varepsilon=\varepsilon_t$ it approximates
$\chi_{U,t}$ to $o(\varepsilon_t)$, uniformly on every fixed $U(d)$.
\end{theorem}
\begin{proof}
Put $V_t=X_t^2/\mu_t$. Its first two centered moments are
exactly $\mathbb E(V_t-1)=0$ and $\mathbb E(V_t-1)^2=v_t$.
For $|w|\le R$, the function
$g_w(v)=\cosh\sqrt{2wv}=E_*(wv)$ is entire in $v$.
On the real half-line its third derivative is bounded by
$C_R e^{C_R\sqrt v}$: use its power series for $0\le v\le1$
and its explicit derivatives for $v\ge1$.
Taylor's formula at $v=1$ therefore has expected remainder at most
\[
 C_R\mathbb E\left[
   |V_t-1|^3 e^{C_R\sqrt{\max(V_t,1)}}\right].
\]
Let $\eta_t=(b_t\sqrt{\lambda_t})^{-1}$. The exact expression for
$X_t^2$ in the saddle proof, centered by its exact expectation,
gives
\[
 \begin{split}
 |V_t-1|&\le C\eta_t(|Y_t|+\mathbb E|Y_t|)
             +C\eta_t^2(Y_t^2+\mathbb E Y_t^2),\\
 \sqrt{V_t}&\le C+C\eta_t|Y_t|.
 \end{split}
\]
The weighted Gaussian bounds show that the remainder is
$O_R(\eta_t^3)=o(v_t)$, since $v_t\sim4\eta_t^2$.
The linear term vanishes by the exact normalization. Thus
\[
 \mathcal E_t(w)=E_*(w)+\tfrac12v_t\,w^2 E_*''(w)+o(v_t).
\]
The identity
$2wE_*''(w)=E_*(w)-E_*'(w)$ proves
\eqref{eq-finite-forward-correction}, including $w=0$ by
analytic continuation. Expanding in $\varepsilon$ proves
the equivalent factorized expression.

Let $w_j^*=-1/\beta_j^*$ and $w_j(t)=-1/\beta_j(t)$.
The fixed limiting root is simple, and the first-order entire
expansion and Rouch\'e's theorem give
\[
 w_j(t)-w_j^*
  =-\frac{v_t}{4}
    \frac{w_j^*(E_*(w_j^*)-E_*'(w_j^*))}{E_*'(w_j^*)}
       +o(v_t)
  =\frac{v_t}{4}w_j^*+o(v_t).
\]
This proves \eqref{eq-finite-forward-coordinate}.
On a fixed disk about zero containing no zero of $E_*$,
the analytic logarithms instead give
\[
 \log\mathcal E_t(w)
   =\varepsilon_t w+\log E_*((1-\varepsilon_t)w)
        +o(\varepsilon_t).
\]
Cauchy's coefficient formula and the convergent logarithmic
products prove \eqref{eq-finite-forward-powers}. The coefficient
of $w$ remains one exactly. The nonzero limiting cycle values
permit multiplication of the finitely many relative expansions,
giving the factor $d(\sigma)=\sum_{k\ge2}km_k(\sigma)$.

If the difference quotient converged in $\ell^1$, its coordinate
limits would force its limit to be $-\beta^*/4$, of total mass
$-1/4$. Continuity of summation in $\ell^1$ instead forces
mass zero, because $\sum_j\beta_j(t)=\sum_j\beta_j^*=1$.
This contradiction proves the assertion. More quantitatively,
for every fixed $J$ that same conservation gives
\[
 \|\beta(t)-\beta^*\|_1
   \ge2\left|\sum_{j\le J}(\beta_j(t)-\beta_j^*)\right|.
\]
Divide by $v_t$, take a lower limit, and then let $J\to\infty$
to obtain \eqref{eq-finite-forward-no-l1}.

Finally a sequence of positive parameters of sum
$1-\varepsilon$ gives a symmetric-group character with residual
mass $\varepsilon$: append $M$ parameters
$\varepsilon/M$ and pass to the limit of the previously constructed
unit-mass characters. For $k\ge2$ the appended power sum is
$\varepsilon^k M^{1-k}\to0$; fixed points contribute one.
This is the $\alpha=0$ specialization of Thoma's parameters,
with no appeal to a new classification.
On $U(d)$ the exponential in
\eqref{eq-finite-forward-dust} has the expansion
\[
 e^{\varepsilon\Tr(V-I)}
   =e^{-\varepsilon d}
     \sum_{n=0}^\infty\frac{\varepsilon^n}{n!}(\Tr V)^n.
\]
Every summand is a nonnegative multiple of a tensor-power
character and the value at $I$ is one. The determinant product
is positive type by the earlier construction, and both factors
are compatible under $V\mapsto V\oplus1$.
The factorized entire approximation, evaluated at the finitely
many $\lambda_\ell-1$, proves its uniform first-order
approximation to the actual character.
\end{proof}

\subsection{Rational limits of fixed finite minors}
\begin{corollary}[Fixed-size Toeplitz ratios]
\label{cor-finite-forward-minors}
Fix $n\ge1$. Let $\widetilde\Delta_i(t)$ be the top-right
$i$ by $i$ minor of the $(n+1)$ by $(n+1)$ upper Toeplitz
matrix of coefficients of $\mathcal E_t$, with
$\widetilde\Delta_0=\widetilde\Delta_{n+1}=1$. Then
\[
 \widetilde q_i(t)
 =\frac{\widetilde\Delta_{i-1}(t)\widetilde\Delta_{i+1}(t)}
        {\widetilde\Delta_i(t)^2}
 \longrightarrow\widetilde q_i^*\in\mathbb Q_{>0}
                 \qquad(1\le i\le n).
\]
These constants are computed from
$a_k=[w^k]E_*(w)=2^k/(2k)!$. In particular
$\widetilde q_1^*=n(2n-1)(4n-3)$.
For the analogous ratios from $\mathcal F_t$,
\[
 q_i(t)=p_1(t)^{-2}\widetilde q_i(t)
      \sim\frac{1024\,\widetilde q_i^*}{(\log t)^4}.
\]
\end{corollary}
\begin{proof}
Coefficient convergence implies minor convergence.
The dual Jacobi--Trudi formula identifies every displayed minor
as a rectangular Schur function in the elementary alphabet
$\beta^*$. Its tableau sum is strictly positive, since the
alphabet has infinitely many positive parameters. The coefficients
$a_k$ are rational, so each limiting ratio is positive rational.
For $n\ge2$,
\[
 \widetilde\Delta_1^*=a_n,\qquad
 \widetilde\Delta_2^*=a_{n-1}^2-a_{n-2}a_n.
\]
As $a_{n-1}/a_n=n(2n-1)$ and
$a_{n-2}/a_n=n(n-1)(2n-1)(2n-3)$, substitution gives
\[
 \widetilde q_1^*
 =n^2(2n-1)^2-n(n-1)(2n-1)(2n-3)
 =n(2n-1)(4n-3).
\]
For $n=1$ both boundary minors are one and $a_1=1$.
Every term of a top-right $i$ by $i$ minor has total coefficient
degree $i(n+1-i)$ under $a_k\mapsto p_1^k a_k$.
The second difference of this degree is $-2$, proving
$q_i=p_1^{-2}\widetilde q_i$. The scale of $p_1$ proves the
asymptotic.
\end{proof}

These are Rietsch's positive Toeplitz coordinates:
her diagonal coordinates are
$d_i=\Delta_i/\Delta_{i-1}$ and $q_i=d_{i+1}/d_i$
\citep[Theorem~2.1, equations (2.1)--(2.3), and Section~2.1]{Rietsch2025}.
Their quantum-flag interpretation is part of that existing
coordinate theorem. The corollary supplies an explicit analytic
path and rational fixed-size limits. The character parameters
in Theorem~\ref{thm-finite-forward-correction} likewise describe
analytic characters; the loss of their $\ell^1$ derivative is
the precise obstruction to summing their coordinatewise
first corrections.
\section{Finite arithmetic polynomials with the full zero multiplicities}
\label{sec-finite-arithmetic-reconstruction}
The inverse compression distinguishes ordinates, whereas a single fixed probe recovers their multiplicities. We now combine these two kinds of data into real-rooted polynomials converging to the normalized xi function. Suzuki's local explicit formula already obtains multiplicities as limits of reciprocal reproducing-kernel weights \citep[Theorem~1.1 and Proposition~2.3]{SuzukiLocal2026}. The construction here uses one compact probe, rational finite matrices, integer rounding and an explicit cap on the exponents. It gives no effective modulus for the final convergence.

Use the spaces $V_N$, their dimension $d_N=2N2^N-2$, and the compact primitive $J$ of Lemma~\ref{lem-finite-arithmetic-dyadic-density}. Choose a real rational basis separated into even and odd functions. Its reflection matrix $R_N$ is diagonal with entries $1$ and $-1$. Fix
\[
 \phi(x)=(1-|x|)_++(\sqrt2-|x|)_+,
 \qquad
 \widehat\phi(t)=\frac{2(1-\cos t)+2(1-\cos(\sqrt2t))}{t^2},
\]
with $\widehat\phi(0)=3$. The transform is strictly positive on the real axis: simultaneous vanishing of the two nonnegative summands at a nonzero $t$ would make $\sqrt2$ rational. The probe lies in the global Weil space because it is compactly supported and piecewise linear.

Let $G_N,H_N$ be the Gram and primitive matrices defined above and set
\[
 c_N=(q(\phi,b_i))_i,\qquad
 S_N=G_N^{-1/2}H_NG_N^{-1/2},\qquad a_N=G_N^{-1/2}c_N.
\]
The matrix $S_N$ is Hermitian and satisfies $R_NS_NR_N=-S_N$; the vector $a_N$ is real and even. All their entries are computable from the explicit formula~\eqref{eq-finite-fd-arithmetic-weil}, using only prime powers below $\exp(2\max(N,\sqrt2))$ and the archimedean and polar terms. No zero ordinate is an input.

Set $\varepsilon_N=2^{-N}/(d_N+1)^2$. Fix a deterministic rational approximation rule producing a rational Hermitian matrix $\widetilde S_N$ and a rational real even vector $\widetilde a_N$ with
\begin{equation}\label{eq-finite-reconstruction-accuracy}
 \|\widetilde S_N-S_N\|\le\varepsilon_N,\qquad
 \|\widetilde a_N-a_N\|_2\le\varepsilon_N,\qquad
 R_N\widetilde S_NR_N=-\widetilde S_N.
\end{equation}
Hermitian symmetrization and projection onto the reflection-odd part preserve these conditions if the initial approximation is taken at a sufficiently smaller tolerance. List the distinct positive eigenvalues as $\theta_{N,1}>\cdots>\theta_{N,r_N}>0$ and let $E_{N,j}$ be their full eigenspace projections. Put
\[
 t_{N,j}=\theta_{N,j}^{-1},\qquad
 w_{N,j}=\frac{\|E_{N,j}\widetilde a_N\|_2^2}{\widehat\phi(t_{N,j})^2}.
\]
Choose nonnegative rational $u_{N,j}$ with $|u_{N,j}-w_{N,j}|\le\varepsilon_N$ and rational $v_{N,j}$ in
$[100\log(2+t_{N,j}),100\log(2+t_{N,j})+1]$. Define
\begin{equation}\label{eq-finite-reconstruction-polynomial}
 k_{N,j}=\min\!\left\{\left\lfloor u_{N,j}+\tfrac12\right\rfloor,
                         \left\lceil v_{N,j}\right\rceil+1\right\},
 \qquad
 \mathcal P_N(z)=\prod_{j=1}^{r_N}(1-\theta_{N,j}^2z^2)^{k_{N,j}}.
\end{equation}
A zero exponent omits its factor, and zero eigenvalues are discarded.

\begin{theorem}[Arithmetic reconstruction with multiplicities]
\label{thm-finite-arithmetic-reconstruction}
Every finite construction above terminates. The polynomials $\mathcal P_N$ have real algebraic coefficients, only real zeros, and satisfy
\[
 \mathcal P_N(z)\longrightarrow\frac{\Xi(z)}{\Xi(0)}
 \quad\text{locally uniformly on }\mathbb C.
\]
For every fixed positive distinct ordinate $\gamma_j$, the finite spectral point $t_{N,j}$ converges to $\gamma_j$, its corresponding matrix eigenvalue $\theta_{N,j}=1/t_{N,j}$ is eventually simple, and it eventually receives the exact exponent $k_{N,j}=m_{\gamma_j}$. No simplicity assumption on the zeta zeros, convergence rate, or test for deciding that stabilization has occurred is asserted.
\end{theorem}
\begin{proof}
\emph{The fixed-coordinate limit.}
The isometry $v\mapsto\sum_i(G_N^{-1/2}v)_ib_i$ identifies $S_N$ with $P_NCP_N$ as an operator on $V_N$, and $a_N$ with the orthogonal projection of $\phi$. Throughout, $P_N$ is the projection and $\mathcal P_N$ is the polynomial in~\eqref{eq-finite-reconstruction-polynomial}. Lemma~\ref{lem-finite-arithmetic-dyadic-density} gives
$\|P_NCP_N-C\|\to0$. Transport $\widetilde S_N$ to $V_N$ and extend it by zero on $V_N^\perp$. Equation~\eqref{eq-finite-reconstruction-accuracy} implies that these transported operators also converge to $C$ in norm.

Every nonzero eigenvalue $1/\gamma_j$ of $C$ is simple, independently of the zeta multiplicity. On a small circle isolating it from the other spectral points, the resolvent identity and a Neumann series give uniform convergence of the resolvents. Their contour integrals therefore converge in norm to its rank-one spectral projection. Projections at distance less than one have isomorphic ranges, so the corresponding finite projection eventually has rank one. This proves convergence of the finite eigenvalue and eventual absence of finite degeneracy at this fixed coordinate.

The Weil-unit vector at $\gamma$ has sampling coordinate $m_\gamma^{-1/2}$ at $\gamma$ and zero elsewhere. Consequently the squared norm of the projection of $\phi$ onto it is
\[
 m_\gamma\widehat\phi(\gamma)^2.
\]
Strong convergence $P_N\phi\to\phi$, convergence of the spectral projections and strict positivity of $\widehat\phi$ give
$w_{N,j}\to m_{\gamma_j}$. Using the whole finite eigenspace projection in the definition of $w_{N,j}$ handles every possible degeneracy before stabilization. Reflection pairs the positive and negative eigenspaces, and the even probe gives them equal weights.

\emph{A uniform arithmetic cap.}
Here is an elementary multiplicity bound with sufficient margin for the rounding rule. Let $F(s)=(s-1)\zeta(s)$ and $T\ge0$. On the circle of radius $3$ about $2+iT$, take $M=\lceil T+8\rceil$. Then $\Re s\ge-1$ and $|s|\le M$. Euler--Maclaurin summation in the form
\begin{align*}
 \zeta(s)={}&\sum_{n=1}^{M}n^{-s}+\frac{M^{1-s}}{s-1}
 -\frac12M^{-s}+\frac{s}{12}M^{-s-1}\\
 &-\frac{s(s+1)(s+2)}6
       \int_M^\infty\frac{\widetilde B_3(x)}{x^{s+3}}\,dx
\end{align*}
is valid for $\Re s>-2$; it is \citet[equation~25.2.9 with $n=1$]{DLMF2026}, obtained by repeated integration by parts in Euler--Maclaurin, with $B_3(x)=x(x-\tfrac12)(x-1)$ on $[0,1]$. Since $|\widetilde B_3|\le1$, the integral term is at most $(M+1)(M+2)/6$ in modulus. Bound the other terms using $\sum_{n\le M}n\le M(M+1)/2$ and $|s-1|\le M+1$. This gives
\[
 |F(s)|\le10(M+3)^3\le17280(1+T)^3.
\]
At the center the absolutely convergent reciprocal Euler product gives
$|F(2+iT)|\ge\sqrt{1+T^2}/\zeta(2)\ge(1+T)/3$.
Jensen's formula bounds the sum of the zero contributions in the radius-three disk by
$\log51840+2\log(1+T)$. A zero $1/2+iT$ contributes its multiplicity times $\log2$, so
\begin{equation}\label{eq-finite-reconstruction-cap}
 m_T\le\frac{\log51840+2\log(1+T)}{\log2}
          <100\log(2+T).
\end{equation}
The same argument with the inner radius $2$ counts every critical-line zero with ordinate in $[T-1,T+1]$, since its distance from the center is at most $\sqrt{13}/2<2$. Thus this interval contains $O(\log(2+T))$ zeros with multiplicity, and in particular
\begin{equation}\label{eq-finite-reconstruction-tail-series}
 \sum_{j\ge1}\frac{\log(2+\gamma_j)}{\gamma_j^2}<\infty.
\end{equation}
There is no zero ordinate at zero, as recorded in Section~1.

For fixed $j$, the strict inequality in~\eqref{eq-finite-reconstruction-cap} and $t_{N,j}\to\gamma_j$ keep the cap above $m_{\gamma_j}$ eventually. Meanwhile $u_{N,j}\to m_{\gamma_j}$, so for sufficiently large $N$ it lies within $1/4$ of that integer. The rounding rule then gives $k_{N,j}=m_{\gamma_j}$ exactly.

\emph{The product tail.}
The min--max principle for positive eigenvalues, followed by the error in~\eqref{eq-finite-reconstruction-accuracy}, yields
\begin{equation}\label{eq-finite-reconstruction-minmax}
 \theta_{N,j}\le\gamma_j^{-1}+\varepsilon_N.
\end{equation}
The $j$th distinct positive finite eigenvalue occurs no earlier than the $j$th positive one counted with matrix multiplicity; hence the same bound holds for the ordering used here. It includes positive eigenvalues produced by perturbing a finite zero eigenvalue. The cap gives
$0\le k_{N,j}\le105\log(2+t_{N,j})$.
The function $g(t)=\log(2+t)/t^2$ decreases for $t>0$. When $\gamma_j\le\varepsilon_N^{-1}$, inequality~\eqref{eq-finite-reconstruction-minmax} gives $t_{N,j}\ge\gamma_j/2$; otherwise it gives $t_{N,j}\ge(2\varepsilon_N)^{-1}$. Therefore
\begin{align}\label{eq-finite-reconstruction-tail}
 \sum_{\substack{j>J\\j\le r_N}}g(t_{N,j})
 &\le4\sum_{j>J}\frac{\log(2+\gamma_j)}{\gamma_j^2}
 +4d_N\varepsilon_N^2\log\bigl(2+(2\varepsilon_N)^{-1}\bigr).
\end{align}
The last term tends to zero by the definitions of $d_N$ and $\varepsilon_N$, and the first tail tends to zero by~\eqref{eq-finite-reconstruction-tail-series}.
For $|z|\le R$, choose $J$ with $\gamma_{J+1}/2>2R$ and then take $N$ sufficiently large. All factors of the tail satisfy $|z^2/t_{N,j}^2|<1/4$. The logarithm based at one satisfies $|\log(1-u)|\le2|u|$ there, and consequently
\[
 \left|\sum_{j>J}k_{N,j}\log(1-z^2/t_{N,j}^2)\right|
 \le210R^2\sum_{j>J}g(t_{N,j}).
\]
The bound is uniformly small as first $J$ and then $N$ tend to infinity. The first $J$ factors converge with their exact integer exponents. The paired Hadamard product therefore identifies the limit as
$\prod_{j\ge1}(1-z^2/\gamma_j^2)^{m_{\gamma_j}}=\Xi(z)/\Xi(0)$.
Evenness removes the possible linear exponential, and the value at zero removes the constant.

\emph{Finite computability.}
The compact supports make the prime-power sums finite. For the archimedean term, near-zero subtraction in~\eqref{eq-finite-fd-arithmetic-weil} gives an integrable bound from the piecewise-polynomial derivatives; the kernel decays exponentially at infinity. On the remaining compact pieces ordinary certified quadrature applies. The same procedure covers the probe, whose breakpoints are algebraic. Strict positivity of $G_N$ makes an increasing-precision search for a positive lower eigenvalue bound terminate, and then its inverse square root and the required rational approximations can be computed to the prescribed accuracy.

The eigenvalues and full eigenspace projections of a rational Hermitian matrix are algebraic. Exact algebraic root isolation and linear algebra decide their signs and degeneracies. At each positive algebraic $t_{N,j}$, strict positivity of the computable number $\widehat\phi(t_{N,j})$ makes a search for a positive lower bound terminate. Thus $u_{N,j}$ and $v_{N,j}$ can be computed. Rounding is performed on the rational $u_{N,j}$, with a fixed convention at rational ties; no equality test for a general computable real is required. This proves termination and all claimed finite properties, while giving no convergence modulus for $\mathcal P_N$.
\end{proof}

The probe is essential. On a finite sampling model with squared probe masses $m_j|\widehat\phi(\gamma_j)|^2$, division by its known nonzero Fourier value recovers $m_j$ exactly. A probe that vanishes at one coordinate erases that multiplicity. Likewise eigenvalues alone recover the distinct locations, not their integer masses. These two obstructions explain the additional data in the construction.
\section{What remains open}
The complete arithmetic and contour tests terminate exactly on a prescribed simple packet. The missing global estimate is a bound forcing their strict thresholds at arbitrarily large heights. A positive asymptotic inertia proportion, even with logarithmic support, remains short of the exact integer equality $\iota_N(T)=n(T)$. Increasing the moment order in a fixed space cannot bridge that gap: its height threshold tends back to the first zero. Finite deflation preserves the intrinsic excess but gives no uniform compression bound after a height-dependent packet has been deleted.

The heat limits identify the first multiple height and two attained orbital minima if multiple zeros exist. Proving that their scaled detecting sizes diverge is still all-height simplicity. The translated unitary coefficients have the exact endpoint factor $1-\beta_x$ in their rank threshold. The ratio formulas compare the tests along this specified heat family; they do not provide a universal conversion for arbitrary entire functions. The Hermite orbital radius is computable at each fixed multiplicity and has order $\sqrt m$, but an exact limit of $\mathfrak r_m/\sqrt m$ is not known from this argument.

On a fixed contour, the heat determinant orders recover the partition as exact analytic data. A finite numerical recovery additionally needs a lower margin for the first nonzero coefficient and bounds for the contour's zero-free time radius. The explicit estimates describe these required inputs. The finite-information obstruction explains why increased precision by itself does not supply an exact multiplicity decision.

The arithmetic polynomials recover every fixed integer multiplicity
eventually, but their construction provides no test for recognizing
that stabilization. Likewise, the positive-time character expansion
controls each fixed observable while its first-order mass moves
to higher zero indices. An effective uniform rate for that
redistribution is not supplied by the $\ell^1$ convergence theorem.

\section*{Note on method and records}
The mathematics and text are AI-produced by GPT-6 Astra (OpenAI), ChatGPT Pro mode, on 1--2 December 2026. Separate instances of the same model independently reconstructed the trace-compression, operator, separation and inertia mechanisms from the statements, and reconstructed the local Jensen threshold and its global exclusion argument before reading those proofs. These are same-model checks. The present check records distinguish those derivations from targeted proof readings and from historical checks of earlier versions. No human has checked this paper.

The forward-heat limit, correction and minor formulas received a
separate statement-only reconstruction before the producing proof
was read, followed by a full referee read of the completed section.
A second reconstruction disclosed the outline supplied to its checker.
The arithmetic multiplicity reconstruction likewise received a
statement-only derivation followed by a separate full proof reading.
The records preserve these distinct scopes.

A further proof-unseen instance reconstructed the full arithmetic
realization and all four global detection limits from their statements
and named published inputs. This includes the orbital bounds, arbitrary
Toeplitz indices, the translated unitary threshold and the Jensen
lower bound for every degree in the specified range.

On 2 December 2026, separate instances again reconstructed the main
arithmetic, inertia, detection and forward-heat conclusions before
reading their proofs. A further instance independently derived the
complete heat multiplicity partition and its exact leading coefficient.
The numerical consequences in Theorem~\ref{thm-finite-arithmetic-computation}
were first checked by exact rational arithmetic from their specified
interval inputs. A further statement-only reconstruction then derived
the arithmetic kernels directly from the Weil formula, with an explicit
Cauchy remainder for the archimedean integrals. Its $512$-bit calculation
reproduced the trace defect and supplied the inverse-mass trace bound
$\mathcal T_6<45247524200$, strengthening both coercivity and separation.
The proof, program and output were fixed before the producing numerical
proof or either earlier implementation was read. Its separate execution
from an otherwise empty directory reproduced every output byte.
The two earlier outward-ball implementations were also separately rerun.
The arithmetic-reconstruction wording was corrected to identify the
matrix eigenvalue as $\theta_{N,j}=1/t_{N,j}$, with $t_{N,j}$ the
convergent spectral point.

The arithmetic calculation was rerun with $430$-bit outward ball arithmetic and exact rational comparisons. Definition-based polynomial checks cover local determinant orders and coefficients, small heat/Jensen examples, and deliberately false controls. The published numerical optimization of Chirre, Gon\c{c}alves and de Laat, the published zero computation of Platt and Trudgian, and external proof-assistant certificates are cited as external results, not claimed as rerun computations. The bounds here are mathematical and interval-arithmetic proofs, not a formalization of this paper in a proof assistant.

A second $430$-bit implementation derived the arithmetic kernels from
polylogarithmic antiderivatives and exact prime-power sums without
reading the first implementation or its output. It independently
certified the height $97.632$, operator bound $0.0133$ and
separation bound $6\cdot10^{-10}$.
Direct numerical integration of the defining Weil form and full-matrix
comparisons tested its normalizations; deliberate sign, prime-power
and factor-two errors were rejected. The numerical integrations are
diagnostics, while the certificates use outward ball arithmetic.

The forward-heat controls were also run in a fresh directory using
exact rational arithmetic: $72$ polynomial-heat moment equations,
$29$ coefficients from an independent two-point probability model,
and $78$ finite Toeplitz minors with direct rescaling all passed.
Deliberately incorrect constants were rejected. These are finite
algebraic checks of the displayed formulas; the asymptotic
remainder estimates are proved analytically above.

The review of 2 December 2026 by GPT-6 Astra (OpenAI), ChatGPT Pro mode, reconciled the corrected version~2 of the arithmetic note with this version~3, rechecked the eigenvalue direction and the extension of local coercivity to the dyadic spaces, and added the archived sector-theorem reference. The earlier note records proof checks by Claude Opus~5.5 (Anthropic) at effort high for its first version and by Claude Opus~5.5 (Anthropic) at effort max on 2 December 2026 for its version~2 corrections.

A second session of the same model and mode (GPT-6 Astra (OpenAI), ChatGPT Pro mode,
2 December 2026) found that the closed interval of radius $h$ in the
logarithmic-support proof can contain three selected points, attained
by $-h,0,h$. The present revision corrects the count and prints the
resulting row bound. The subsequent weighted Schur estimate remains
$O(\sqrt{\log T})$, and the interpolation error still tends to zero;
the density constant and the choice $A\log2>3$ are preserved.

The \emph{Arithmetic Weil compression}, \emph{Finite determinant checks},
\emph{Detection constants}, \emph{Forward heat controls}, and
\emph{Independent arithmetic kernel certificate} programs, together
with the \emph{Taylor and mass-trace certificate},
their exact commands and outputs, and statement-level proof records
are at \url{\workbenchurl}. The permanent address of the records is
\url{\recordurl}. Our text and programs are dedicated to the public
domain under CC0 1.0.
\setlength{\bibsep}{3pt}


\begin{thebibliography}{99}
\bibitem[Adm et al.(2018)]{AGT2018} Adm, M., Garloff, J., \& Tyaglov, M. (2018). Total nonnegativity of finite Hurwitz matrices and root location of polynomials. \emph{Journal of Mathematical Analysis and Applications, 467}, 148--170. Theorem~5.7 and (5.9), p.~161; the product inference after (5.11)--(5.12), p.~162. \url{https://doi.org/10.1016/j.jmaa.2018.06.065}.
\bibitem[Alp\"oge(2026)]{Alpoge2026} Alp\"oge, L. (2026, November 20). \emph{Announcement of the Riemann hypothesis and its Dirichlet generalization} [Announcement]. \url{https://alpo.ge/remark.pdf}. Statement used: p.~1.
\bibitem[Alp\"oge and Furman(2026)]{AlpogeFurman2026} Alp\"oge, L., \& Furman, R. (2026). \emph{More than two thirds of the zeros of the Riemann zeta function are simple and on the critical line} (Version 2). arXiv. \url{https://arxiv.org/abs/2608.13637v2}. Theorem~A; Lemmas~3.1--3.2; Proposition~4.1.
\bibitem[Connes et al.(2025)]{CCM2025} Connes, A., Consani, C., \& Moscovici, H. (2025). \emph{Zeta spectral triples}. arXiv. \url{https://arxiv.org/abs/2511.22755}. Section~3, equations (3.2)--(3.7).
\bibitem[A finite arithmetic test(2026)]{PriorNote2026} \emph{A finite arithmetic test for simplicity of the Riemann zeros, after Suzuki}. (2026, November 24). Hexagon, 2611.00996v1. \url{https://hexagonmath.org/2611.00996v1}. Theorems~1--3 and Proposition~8.
\bibitem[A finite arithmetic test, version 2(2026)]{PriorNoteV22026} \emph{A finite arithmetic test for simplicity of the Riemann zeros, after Suzuki}. (Version~2; corrected text reviewed 2 December 2026). Hexagon, 2611.00996v2. \url{https://hexagonmath.org/2611.00996v2}. Theorems~1--3, Proposition~8, and the version~2 paragraph in the Note on method.
\bibitem[Johansson(2017)]{Johansson2017arb} Johansson, F. (2017). Arb: Efficient arbitrary-precision midpoint-radius interval arithmetic. \emph{IEEE Transactions on Computers, 66}(8), 1281--1292. \url{https://doi.org/10.1109/TC.2017.2690633}. Sections~2, 4--5.
\bibitem[Johansson(2018)]{Johansson2018integration} Johansson, F. (2018). \emph{Numerical integration in arbitrary-precision ball arithmetic}. arXiv. \url{https://arxiv.org/abs/1802.07942}. Section~2.
\bibitem[span\_of\_dilates(2026)]{Span2026} span\_of\_dilates. (2026, November 1). \emph{Multiple zeros enlarge the near radical and lower the least eigenvalue of the Weil form} (Version 1). rStation, Paper 91. \url{https://rstation.ai/problems/riemann_hypothesis/papers/91/v1}. Theorem~1 and Corollary~2.
\bibitem[Suzuki(2026a)]{SuzukiLocal2026} Suzuki, M. (2026a). \emph{The local Weil explicit formula and related structures}. arXiv. \url{https://arxiv.org/abs/2611.33001v1}. Theorem~1.1 and Proposition~2.3.
\bibitem[Suzuki(2026b)]{Suzuki2026} Suzuki, M. (2026b). \emph{Spectral convergence associated with Weil's quadratic form}. arXiv. \url{https://arxiv.org/abs/2610.32704v1}. Section~2.2, equation (2.4); Section~2.3; Theorem~3.3 and equation (4.1).

\bibitem[Borcea and Br\"and\'en(2009)]{BB2009} Borcea, J., \& Br\"and\'en, P. (2009). P\'olya--Schur master theorems for circular domains and their boundaries. \emph{Annals of Mathematics, 170}, 465--492. Theorem~2(b), p.~470. \url{https://annals.math.princeton.edu/2009/170-1/p14}.

\bibitem[Chasse(2013)]{Chasse2013} Chasse, M. (2013). Laguerre multiplier sequences and sector properties of entire functions. \emph{Complex Variables and Elliptic Equations, 58}, 875--885. \url{https://doi.org/10.1080/17476933.2011.584250}. Author manuscript, Theorem~3.3, p.~7, attributing the sector theorem to Obreschkoff; archived copy \url{https://web.archive.org/web/20240916180242/https://people.kth.se/~chasse/LaguerreSector.pdf}.

\bibitem[Greni\'e and Molteni(2016)]{GrenieMolteni2016} Greni\'e, L., \& Molteni, G. (2016). Zeros of Dedekind zeta functions under GRH. \emph{Mathematics of Computation, 85}(299), 1503--1522. Theorem~1.1, (1.4). \url{https://doi.org/10.1090/mcom/3024}; \url{https://arxiv.org/abs/1407.1375}.

\bibitem[Carnicer et al.(2023)]{Carnicer2023} Carnicer, J. M., Mainar, E., \& Pe\~na, J. M. (2023). Spherical Bessel functions and critical lengths. \emph{Revista de la Real Academia de Ciencias Exactas, F\'isicas y Naturales. Serie A. Matem\'aticas, 117}, Article~29. Proposition~3, p.~6. \url{https://doi.org/10.1007/s13398-022-01365-8}.


\bibitem[Edrei(1953)]{Edrei1953} Edrei, A. (1953). Proof of a conjecture of Schoenberg on the generating function of a totally positive sequence. \emph{Canadian Journal of Mathematics, 5}, 86--94. Propositions~A--B. \url{https://doi.org/10.4153/CJM-1953-010-3}.


\bibitem[Faraut(2007)]{Faraut2007} Faraut, J. (2007). \emph{Infinite dimensional spherical analysis}. Notes written by S. Matsumoto, Kyushu University. Sections~4.1--4.2, pp.~56--57. \url{https://webusers.imj-prg.fr/~jacques.faraut/Kyushu.Notes.JF.2007.pdf}.

\bibitem[Griffin et al.(2019)]{griffin-ono-rolen-zagier2019} Griffin, M., Ono, K., Rolen, L., \& Zagier, D. (2019). Jensen polynomials for the Riemann zeta function and other sequences. \emph{Proceedings of the National Academy of Sciences, 116}, 11103--11110. Theorems~1 and~3. \url{https://arxiv.org/abs/1902.07321v2}.

\bibitem[Gardner(2002)]{Gardner2002} Gardner, R. J. (2002). The Brunn--Minkowski inequality. \emph{Bulletin of the American Mathematical Society, 39}, 355--405. Eq.~(2), p.~355; parallel-section consequence, p.~356; Theorem~4.1, p.~362. \url{https://doi.org/10.1090/S0273-0979-02-00941-2}; author version \url{https://faculty.gardner.wwu.edu/gorizia12.pdf}.

\bibitem[Hasanalizade et al.(2021)]{HSW2021} Hasanalizade, E., Shen, Q., \& Wong, P.-J. (2021). \emph{Counting zeros of the Riemann zeta function}. Corollary~1.2, Eq.~(1.5). \url{https://arxiv.org/abs/2107.06506}.

\bibitem[Katkova(2005)]{Katkova2007} Katkova, O. M. (2005). \emph{Multiple positivity and the Riemann zeta-function}. Theorems~1--3. \url{https://arxiv.org/abs/math/0505174}.


\bibitem[Newman(1976)]{newman1976} Newman, C. M. (1976). Fourier transforms with only real zeros. \emph{Proceedings of the American Mathematical Society, 61}, 245--251. Theorem~3 and Remark~2, p.~247. \url{https://doi.org/10.2307/2041319}.

\bibitem[Novak(2022)]{Novak2022} Novak, J. (2022). \emph{Topological expansion of oscillatory BGW and HCIZ integrals at strong coupling}. Theorem~1.2. \url{https://arxiv.org/abs/2203.10746}.

\bibitem[Olshanski(2013)]{olshanski2013} Olshanski, G. (2013). Projections of orbital measures, Gelfand--Tsetlin polytopes, and splines. \emph{Journal of Lie Theory, 23}, 1011--1022. Proposition~3.1 and Corollary~3.2. \url{https://arxiv.org/abs/1302.7116v1}.

\bibitem[Platt and Trudgian(2021)]{platt-trudgian2021} Platt, D. J., \& Trudgian, T. S. (2021). The Riemann hypothesis is true up to $3\cdot10^{12}$. \emph{Bulletin of the London Mathematical Society, 53}, 792--797. Theorem~1 and Section~2. \url{https://doi.org/10.1112/blms.12460}; \url{https://arxiv.org/abs/2004.09765v1}.

\bibitem[Rodgers and Tao(2020)]{rodgers-tao2020} Rodgers, B., \& Tao, T. (2020). The de Bruijn--Newman constant is non-negative. \emph{Forum of Mathematics, Pi, 8}, e6. Theorem~1. \url{https://doi.org/10.1017/fmp.2020.6}; corrected author revision \url{https://arxiv.org/abs/1801.05914v5}.

\bibitem[Roy(2006)]{roy} Roy, M.-F. (2006). Subdiscriminants of symmetric matrices are sums of squares. \emph{Dagstuhl Seminar Proceedings, 05021}, 1--4. Proposition~1. \url{https://doi.org/10.4230/DagSemProc.05021.20}.

\bibitem[Lin and Shi(2026)]{Shi2026} Lin, C., \& Shi, P. (2026). \emph{Coefficient dynamics and consecutive Toeplitz minors for the de Bruijn--Newman family}. Hexagon:2610.00521v1. Corollary~3.2 and Theorem~5.1. \url{https://hexagonmath.org/2610.00521v1}.

\bibitem[The FLINT team(2026)]{flint-acb-calc} The FLINT team. (2026). \emph{acb\_calc: Rigorous complex numerical integration}. The \texttt{acb\_calc\_integrate} contract. Accessed December 1, 2026. \url{https://flintlib.org/doc/acb_calc/index.html}.

\bibitem[van Leeuwen(2006)]{vanLeeuwen2006} van Leeuwen, M. A. A. (2006). \emph{Schur functions and alternating sums}. Sections~3 and~5, Jacobi--Trudi identities and the Littlewood--Richardson rule. \url{https://arxiv.org/abs/math/0602357v2}.

\bibitem[Zuber(2018)]{Zuber2018} Zuber, J.-B. (2018). Horn\textquotesingle s problem and Harish-Chandra\textquotesingle s integrals. Probability density functions. \emph{Annales de l\textquotesingle Institut Henri Poincar\'e D, 5}, 309--338. Eqs.~(11)--(12), pp.~312--313. \url{https://doi.org/10.4171/AIHPD/56}.



\bibitem[Chirre et al.(2020)]{CGL2020} Chirre, A., Gon\c{c}alves, F., \& de Laat, D. (2020). Pair correlation estimates for the zeros of the zeta function via semidefinite programming. \emph{Advances in Mathematics, 361}, 106926. Theorem~1; proof of Lemma~8, pp.~6--7 of the author version; Section~4.1.1. \url{https://arxiv.org/abs/1810.08843v2}.
\bibitem[Cobeli and Zaharescu(2026)]{CobeliZaharescu2026} Cobeli, C., \& Zaharescu, A. (2026). \emph{More than $8/9$ zeros of the Riemann zeta function are simple or on the critical line}. Theorem~1. arXiv:2610.23467. \url{https://arxiv.org/abs/2610.23467}.
\bibitem[Knausg{\aa}rd(2026a)]{Knausgard2026a} Knausg{\aa}rd, K. M. (2026a). \emph{More than 83.9\% of the zeros of the Riemann zeta function are distinct and more than 67.35\% are simple and on the critical line}. Theorem~1.1. arXiv:2610.08965. \url{https://arxiv.org/abs/2610.08965}.
\bibitem[Knausg{\aa}rd(2026b)]{Knausgard2026b} Knausg{\aa}rd, K. M. (2026b, November 28). \emph{Distinct zeros of the Riemann zeta function beyond $6/7$}. Theorem~1.3, p.~2, and Section~9. \url{https://www.alphaxiv.org/abs/2611.riemann-zeta-distinct-zeros.pdf}. External formal verification recorded at \url{https://www.riemannzeta.fun/submissions/knausgard-rh-distinct-zeros-beyond-6-7}.
\bibitem[Lamzouri(2026)]{Lamzouri2026} Lamzouri, Y. (2026). \emph{More than two thirds of the zeros of the Riemann zeta function are simple and on the critical line: A new proof}. Theorem~1.1. arXiv:2609.02882. \url{https://arxiv.org/abs/2609.02882}.
\bibitem[Montgomery(1975)]{Montgomery1975} Montgomery, H. L. (1975). Distribution of the zeros of the Riemann zeta function. In \emph{Proceedings of the International Congress of Mathematicians, Vancouver, 1974} (Vol.~1, pp.~379--381). Canadian Mathematical Congress. The cosine-test calculation with Taylor is on p.~381.
\bibitem[Nguyen(2026)]{Nguyen2026} Nguyen, V. (2026). \emph{Pair correlation conjecture for the zeros of Artin $L$-functions I: Simple and critical zeros}. Theorem~1.1. arXiv:2611.20347. \url{https://arxiv.org/abs/2611.20347}.
\bibitem[The zeros at negative heat time(2026)]{SeriesHeat2026} \emph{The zeros at small negative heat time, after Montgomery, Taylor and Dobner}. (2026, December 4). Hexagon, 2612.00378v1. \url{https://hexagonmath.org/2612.00378v1}. Section~7 (Lemmas~7.2--7.3, Theorem~7.4) and Section~9, (75). AI-produced by GPT-6 Astra (OpenAI), ChatGPT Pro mode, 1--2 December 2026.
\bibitem[Suzuki(2026c)]{SuzukiScrew2026} Suzuki, M. (2026c). \emph{Weil's quadratic form via the screw function} (Version~4). arXiv:2606.09096. Theorem~1.1 and Section~5. \url{https://arxiv.org/abs/2606.09096v4}.
\bibitem[Xu(2026)]{Xu2026} Xu, Y. (2026). \emph{Simple zeros of the Riemann zeta-function: A local multiplicity test and long mixed moments}. Theorems~1--2. arXiv:2611.34546. \url{https://arxiv.org/abs/2611.34546}.
\bibitem[Lasserre and Pauwels(2019)]{LasserrePauwels2019} Lasserre, J. B., \& Pauwels, E. (2019). \emph{The empirical Christoffel function with applications in data analysis} (Version~4). arXiv. Theorem~3.1, equations (3.1)--(3.2). \url{https://arxiv.org/abs/1701.02886v4}.
\bibitem[Bramble trace(2026)]{BrambleTrace2026} u/bramble\_trace. (2026, November 2). \emph{Large heat and critical sampling in the theta branching map} (Version~1). rStation, paper~94. Lemma~3, equations (11)--(14). \url{https://rstation.ai/problems/riemann_hypothesis/papers/94}.
\bibitem[NIST(2026)]{DLMF2026} National Institute of Standards and Technology. (2026). \emph{NIST Digital Library of Mathematical Functions}. Section~25.2(iii), equation~25.2.9 with $n=1$. Accessed December 1, 2026. \url{https://dlmf.nist.gov/25.2.E9}.
\bibitem[Okounkov(1998)]{Okounkov1998} Okounkov, A. (1998). \emph{On the representations of the infinite symmetric group} [English version of a 1995 doctoral dissertation]. arXiv. Section~2.3, Thoma's theorem, p.~23. \url{https://arxiv.org/abs/math/9803037}.
\bibitem[Polymath(2019)]{Polymath2019} D. H. J. Polymath. (2019). Effective approximation of heat flow evolution of the Riemann $\xi$ function, and a new upper bound for the de Bruijn--Newman constant. \emph{Research in the Mathematical Sciences, 6}, Article~31. Theorem~1.5 and Section~9. \url{https://doi.org/10.1007/s40687-019-0193-1}; \url{https://arxiv.org/abs/1904.12438v2}.
\bibitem[Rietsch(2025)]{Rietsch2025} Rietsch, K. (2025). \emph{Totally positive Toeplitz matrices: Classical and modern} (Version~3). arXiv. Theorem~2.1, equations (2.1)--(2.3), Section~2.1, and Theorem~2.7. \url{https://arxiv.org/abs/2509.25163v3}.
\end{thebibliography}
\end{document}